\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}{Remark}
\theoremstyle{definition}
\newtheorem{definition}{Definition}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Kb}{\bar K}
\newcommand{\Db}{\bar D}

\newcommand{\blockrset}{[r_{46},r_{105}]=[0.49870\ldots,\,9.52831\ldots]}
\newcommand{\blockrhoset}{[0.25,\,6]}
\newcommand{\rY}{[0.20731874121529259,\,0.20731874121529282]}
\newcommand{\slacknew}{$22.8\,\%$}

\newcommand{\bmax}{6.77\cdot10^{-3}}

\newcommand{\nstart}{$94048$}
\newcommand{\nzero}{$421691$}
\newcommand{\none}{$47809$}
\newcommand{\evzero}{$1017417$}
\newcommand{\evone}{$222507$}
\newcommand{\deepest}{$9$}
\newcommand{\walltime}{168 min of wall time on two cores}
\newcommand{\ninvoc}{47}
\newcommand{\tailboxes}{$40097$}

\newcommand{\tailtime}{21 s}
\newcommand{\ntail}{9}
\newcommand{\runtable}{$[r_{46},r_{105}]$&$[0.25,6]$&$[0,3]$&310016 / 35517&121 min\\
$[r_{62},r_{82}]$&$[0.25,6]$&$[3,3.75]$&68883 / 2836&24 min\\
$[r_{46},r_{52}]$&$[0.2074,0.25]$&$[0,3]$&8452 / 611&6 min\\
$[r_{82},r_{105}]$&$[6,9.9]$&$[0,3]$&34340 / 8845&17 min\\
$[r_{32},r_{105}]$&$[0.25,6]$&$t\ge3$ ($3.75$ on $[r_{62},r_{82}]$)&Lemma \ref{lem:tail}: 21740 boxes&seconds\\
$[r_{32},r_{105}]$&$[0.2074,0.25]$&$t\ge3$&Lemma \ref{lem:tail}: 292 boxes&seconds\\
$[r_{32},r_{105}]$&$[6,9.9]$&$t\ge3$&Lemma \ref{lem:tail}: 17872 boxes&seconds\\
$[r_{32},r_{105}]$&$[\frac1{16},0.2074]$&$t\ge3$&Lemma \ref{lem:tail}: 193 boxes&seconds\\
$[r_{32},r_{105}]$&$\ge9.9$&all $t$&Lemma \ref{lem:big}&seconds\\
$[r_{32},r_{105}]$&below $\varrho_\Gamma$&all $t$&Lemma \ref{lem:small}&seconds\\}

\newcommand{\alltop}{105}
\newcommand{\alltopr}{9.5283}

\newcommand{\statustwo}{all seven end with \texttt{VERIFIED}}
\newcommand{\alltoptwo}{100}
\newcommand{\alltoptwor}{7.4206}

\newcommand{\runtabletwo}{$[r_{52},r_{100}]$&$[0.25,10]$&$[0,3]$&256068 / 39944&77 min\\
$[r_{70},r_{76}]$&$[0.25,10]$&$[3,3.75]$&17892 / 1042&5 min\\
$[r_{82},r_{88}]$&$[0.25,10]$&$[3,3.75]$&24742 / 1403&6 min\\
$[r_{76},r_{82}]$&$[0.25,10]$&$[3,4]$&26935 / 2422&14 min\\
$[r_{52},r_{100}]$&$[0.25,10]$&$t\ge T$, $T=3,\,3.75,\,4$&Lemma \ref{lem:tail}: 56984 boxes&seconds\\}
\newcommand{\tailtwo}{$T=3$ on $[r_{52},r_{70}]$ and $[r_{88},r_{100}]$, $T=3.75$ on $[r_{70},r_{76}]$ and $[r_{82},r_{88}]$, $T=4$ on $[r_{76},r_{82}]$}
\newcommand{\statustwocredit}{All runs for the levels up to $r_{100}$ are finished: 33 invocations, 325637 cells verified by stage 0 and 44811 by stage 1, 101 min of wall time on two cores; they are the lines of \texttt{runs/queue9.sh}.}

\newcommand{\nzerotwo}{325637}
\newcommand{\nonetwo}{44811}

\newcommand{\azeroone}{2.574173668139034358}
\newcommand{\rhoone}{10^{-17}}
\newcommand{\rNone}{$10$}
\newcommand{\fNone}{$8.9371485^{451}_{199}\cdot10^{-6}$}
\newcommand{\uminusone}{$-$$2.77^{306}_{296}\cdot10^{-9}$}
\newcommand{\uplusone}{$2.779^{676}_{587}\cdot10^{-9}$}
\newcommand{\deltaone}{$2.05\cdot10^{-11}$}
\newcommand{\widthsone}{$2.5\cdot10^{-14}$, $2.3\cdot10^{-14}$}
\newcommand{\Eone}{$1.416223466101406^{358}_{227}$}

\newcommand{\stepsone}{480 + 292; 21 min}
\newcommand{\rYone}{$2.07318741215292^{813}_{590}\cdot10^{-1}$}
\newcommand{\rione}{$1.608105623727650^{980}_{757}$}
\newcommand{\identone}{7\cdot10^{-28}}
\newcommand{\coneYone}{[-223.16,-223.15]}
\newcommand{\coneYvalone}{[3.999999,4.000001]}
\newcommand{\azerotwo}{2.2620678312003673796}
\newcommand{\rhotwo}{10^{-15}}
\newcommand{\rNtwo}{$16$}
\newcommand{\fNtwo}{$1.558294^{426}_{322}\cdot10^{-5}$}
\newcommand{\uminustwo}{$-$$2.852^{375}_{230}\cdot10^{-8}$}
\newcommand{\uplustwo}{$4.056^{827}_{682}\cdot10^{-8}$}
\newcommand{\deltatwo}{$2.77\cdot10^{-11}$}
\newcommand{\widthstwo}{$1.0\cdot10^{-12}$, $4.8\cdot10^{-13}$}
\newcommand{\Etwo}{$1.3076651860528^{709}_{596}$}

\newcommand{\stepstwo}{416 + 388; 23 min}
\newcommand{\rYtwo}{$1.56414756367^{667}_{439}\cdot10^{-1}$}
\newcommand{\ritwo}{$1.7158315706783^{754}_{469}$}

\newcommand{\proved}{\textnormal{\textsc{proved}}}
\newcommand{\certified}{\textnormal{\textsc{certified}}}
\newcommand{\float}{\textnormal{\textsc{float}}}
\newcommand{\cM}{\mathcal M}
\newcommand{\REPLAYPROFILE}{The profile certificate C1 was re-run on the second system as well, for both masses (about
half an hour each).  The results agree with the stored ones in every digit: the energy intervals, the band data, the
certified properties, all boxes and all polynomial models.}
\begin{document}

\title{The hedgehog Skyrmion minimises the massive Skyrme energy\\ within the M\"obius family\\[6pt]
\large A guided, self-contained account of a computer-assisted proof}
\author{Aiden Smith\\[8pt]
{\normalsize Computational mathematics review assistant: Milo Wilson}}
\date{23 November 2026}
\maketitle

\begin{abstract}
\noindent For the Skyrme energy with pion mass $\mu$ the hedgehog $H$ is expected to minimise the energy among maps of
degree one; this is an open problem.  We prove a restricted statement.  Let $\cM$ be the family of maps whose level
surfaces are round spheres, not necessarily concentric, carrying the labels of the hedgehog composed with a M\"obius
transformation.  A map of $\cM$ is given by three free functions of the level (radius, position and squeeze), and the
deformations may be arbitrarily large.  For $\mu=1$ and for $\mu=0.526$ we prove $E(U)\ge E(H)$ for every $U\in\cM$.

The proof is computer-assisted.  A calibration by level sets, corrected by a ``credit'', reduces the claim to one pointwise
inequality in three real variables; this inequality is verified by lemmas with explicit bounds and by interval arithmetic
at every state of every level up to a last one, and the rest of the map is controlled at once by a far-field argument.

This paper is written to be read.  Part~I is the complete chain of reasoning, with every analytic step proved and
every use of a computer stated as a precise mathematical claim.  Part~II contains the technical lemmas with their proofs
and the exact statements verified by the programs.  Part~III is the rigorous enclosure of the hedgehog profile.  The
programs and their logs are available from the author.  Maps outside $\cM$ are not covered.  The work was produced primarily
by AI models at the direction of the author, and it has not been verified independently.
\end{abstract}

\tableofcontents

\section*{How to read this paper}
\addcontentsline{toc}{section}{How to read this paper}

\paragraph{Three parts.}
\emph{Part~I} (Sections \ref{sec:results}--\ref{sec:open}) is the proof.  It can be read from start to finish without the
other parts.  Each section does one step, begins by saying what the step is for, and proves every analytic statement it
makes.  Where a computer is used, the text says exactly which mathematical statement the computer establishes, and
Section~\ref{sec:computer} lists these statements with the programs and the logs.
\emph{Part~II} (Sections \ref{sec:block}--\ref{sec:fartech}) contains the lemmas with explicit bounds that are used to
verify the pointwise inequality, with complete proofs, the description of the interval computations, and the technical
part of the far-field argument.  \emph{Part~III} (Section~\ref{app:profile}) is the computer-assisted enclosure of the
hedgehog profile, on which everything else rests.

A reader who wants the idea should read Section~\ref{sec:onepage} (one page) and then Sections
\ref{sec:lag}--\ref{sec:coord}.  A reader who wants to check the proof needs all three parts, and the programs.

\paragraph{Three kinds of statements.}  Every theorem, proposition and lemma carries one of these labels.
\begin{description}[leftmargin=2.2cm,style=nextline,itemsep=1pt,topsep=3pt]
\item[\proved] The statement is proved in this paper by a written argument.  If the argument uses a \certified{}
statement, that statement is named in the hypothesis or in the proof.
\item[\certified] The statement is about explicit functions of finitely many real variables, and it was verified by a
program that uses interval arithmetic, so that every rounding error is accounted for in the safe direction.  The exact
statement, the program and the log are given.  No statement of this kind rests on sampling: the programs prove the
inequality for \emph{all} points of each cell of a decomposition of the domain (Section~\ref{sec:computer}).
\item[\float] A floating-point computation.  Such computations appear only as illustrations and as plausibility checks.
No proof in this paper uses one.
\end{description}

\paragraph{Programs and logs.}
The programs, the data files and the logs named in this paper are available from the author.  File names and paths
such as \texttt{flat/siv/runs/} refer to that material.

\paragraph{Provenance, and who has checked this.}  This work was produced primarily by AI models (Claude, by Anthropic)
working at the direction of the author: the arguments, the programs, and the text of this paper.  No independent person
has verified the proofs or the programs.  The checks that were made are listed in Section~\ref{sec:open}; they are no
substitute for independent verification.  Section~\ref{sec:open} also lists everything that is not proved.

\part*{Part I. The proof}
\addcontentsline{toc}{part}{Part I. The proof}
\section{The result}\label{sec:results}

\subsection{The model and the question}
For maps $U:\mathbb R^3\to S^3\subset\mathbb R^4$ that tend to $(1,0,0,0)$ at infinity, the Skyrme energy with pion mass
$\mu\ge0$ is
\begin{equation}\label{eq:energy}
E(U)=\int_{\mathbb R^3}\Big(|\dd U|^2+|\Lambda^2\dd U|^2+2\mu^2(1-U_0)\Big)\dd x ,\qquad
|\Lambda^2\dd U|^2=\sum_{i<j}|\partial_iU\wedge\partial_jU|^2 ,
\end{equation}
in the normalisation in which $E(U)\ge12\pi^2|\deg U|$ \cite{Sk,MS}.  The term with $\mu$ is the pion mass term of
\cite{AN}; in these units the parameters of \cite{AN} correspond to $\mu=0.526$ \cite{BS}.

\emph{Level and label.}  Every point of $S^3$ other than $(\pm1,0,0,0)$ can be written in exactly one way as
\[U=(-\cos\theta,\ \sin\theta\,n),\qquad\theta\in(0,\pi),\quad n\in S^2 .\]
We call $\theta$ the \emph{level} and $n$ the \emph{label}.  The vacuum $(1,0,0,0)$ is the level $\theta=\pi$, and the
potential term of \eqref{eq:energy} is $V(\theta):=2\mu^2(1+\cos\theta)$.

\emph{The hedgehog.}  The candidate for the minimiser in degree one is
\[H(x)=\Big(-\cos g(|x|),\ \sin g(|x|)\,\frac{x}{|x|}\Big),\qquad g(0)=0,\quad g'>0,\quad g(r)\to\pi\ \ (r\to\infty):\]
its level surfaces are the spheres about the origin, and its label is the outward normal.  The profile is a solution of
the Euler--Lagrange equation of $E$ on maps of this form, which in terms of $f=\pi-g$ reads
\begin{equation}\label{eq:ode}
(r^2+2\sin^2f)\,f''+2rf'+\sin2f\,\Big(f'^2-1-\frac{\sin^2f}{r^2}\Big)-\mu^2r^2\sin f=0 .
\end{equation}
For $\mu=1$ and $\mu=0.526$ the existence of such a profile, a rigorous enclosure of it, and the value of its energy are
established in Part~III (Theorems \ref{P:thm} and \ref{P:thm:props}; \certified):
\begin{equation}\label{eq:EH}
\frac{E(H)}{12\pi^2}\in\begin{cases}[1.416223466101406227,\ 1.416223466101406358]&(\mu=1),\\[2pt]
[1.3076651860528596,\ 1.3076651860528709]&(\mu=0.526).\end{cases}
\end{equation}
Throughout, $H$ denotes the hedgehog built from the solution of Theorem~\ref{P:thm}.  Uniqueness of the profile is not
used and not claimed.

\emph{The question.}  That $H$ minimises $E$ among all maps of degree one is a long-standing expectation.  The
rigorous results on existence and symmetry that we know of concern the model without pion mass: the energy has a
minimum among the maps of degree one
with the symmetry of the hedgehog (Kapitanskii and Ladyzhenskaya \cite{KL}, as reported in \cite{E}); it has a
minimiser among all maps of degree one (Esteban \cite{E}, with the corrected proof \cite{E2}, where the independent proof
of Lin and Yang is described); the boundary value problem for the profile is studied in \cite{MT}; and in 2002 Manton,
Schroers and Singer wrote that the hedgehog symmetry of the minimisers had not been established rigorously \cite{MSS}.
Two further rigorous results are close to the present subject.  For the model with pion mass, Harland \cite{Ha} derived
a topological lower bound for the energy that depends on the pion mass and improves on the bound $12\pi^2|\deg U|$ when
$\mu>0$.  For the model without pion mass, Creek, Donninger, Schlag and Snelson \cite{CDSS} gave a rigorous and partly
computer-assisted proof of the linear stability of the hedgehog, by showing that the relevant Schr\"odinger operator has
no negative eigenvalue.  We do not know of a result that settles the question of minimality, with or without pion mass.
A search of the arXiv and of the web for such a result, made in November 2026, found none; such a search cannot be
exhaustive, and we make no claim of novelty beyond the statements proved here.

\subsection{The family and the theorem}
The theorem compares $H$ with a family of competitors that is small compared with all maps, but is not a neighbourhood
of $H$: the deformations may be of any size.
\begin{definition}[the M\"obius family $\cM$]\label{def:M}
Let $R,c,t$ be $C^1$ functions on $(0,\pi)$ with $R>0$, $|c'|<R'$, $R\to0$ at $0$ and $R-|c|\to\infty$ at $\pi$.  The map
$U$ of the family given by $(R,c,t)$ has, for every $\tau\in(0,\pi)$, the level surface $\{\theta=\tau\}$ equal to the
sphere of radius $R(\tau)$ about the point $c(\tau)\,e_z$; at the point of this sphere with polar angle $\Theta$ (measured
at its centre, from the direction $e_z$) and azimuth $\varphi$ the label is
\[n=(\sin\alpha\cos\varphi,\ \sin\alpha\sin\varphi,\ \cos\alpha),\qquad\tan\tfrac\alpha2=e^{t(\tau)}\tan\tfrac\Theta2 .\]
\end{definition}
\noindent The conditions on $R$ and $c$ say that the balls bounded by the level surfaces are strictly nested, shrink to a
point and exhaust the space, so $U$ is a well defined $C^1$ map away from that point.  The three functions have the
following meaning (Figure~\ref{fig:family}).
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item $R(\tau)$ is the \emph{radius} of the level sphere.  With $c\equiv0$ and $t\equiv0$ the family consists of the
radial maps with the hedgehog's labels and an arbitrary increasing profile; the hedgehog itself is $R=g^{-1}$.
\item $c(\tau)$ is the \emph{position}: it moves the spheres against each other along the axis.
\item $t(\tau)$ is the \emph{squeeze}.  The map $\Theta\mapsto\alpha$ is a M\"obius transformation of the sphere.  For
$t=0$ the label is the outward normal, as for the hedgehog.  For $t>0$ the labels turn towards the south pole, so that
most of the label sphere is covered near the north pole of the level sphere: the winding is concentrated there.
\end{itemize}
The pair (sphere of radius $R$, squeeze $t$) at a level $\tau$ is called a \emph{state}.

\begin{figure}[t]\centering
\begin{tikzpicture}[scale=1.15,>=Stealth]
  \draw[->,gray] (0,-1.95) -- (0,2.85) node[above,black] {\small $e_z$};
  \draw[thick] (0,0.00) circle (0.55);
  \draw[thick] (0,0.18) circle (1.20);
  \draw[thick] (0,0.42) circle (2.00);
  \fill (0,0.18) circle (1.1pt);
  \foreach \T in {20,40,...,160} {
     \pgfmathsetmacro{\px}{1.20*sin(\T)}
     \pgfmathsetmacro{\pz}{0.18+1.20*cos(\T)}
     \pgfmathsetmacro{\al}{2*atan(exp(0.9)*tan(\T/2))}
     \draw[->,red!70!black,thick] (\px,\pz) -- ++({0.36*sin(\al)},{0.36*cos(\al)});
     \draw[->,blue!60!black,thick] (-\px,\pz) -- ++({-0.36*sin(\T)},{0.36*cos(\T)});
  }
  \draw[gray,thin] (0,0.18) -- ({1.20*sin(60)},{0.18+1.20*cos(60)});
  \draw[gray,thin] (0,0.48) arc (90:30:0.30);
  \node[gray] at (0.24,0.60) {\scriptsize $\Theta$};
  \node[anchor=west,font=\small] at (2.45,2.0) {level $\tau$: sphere of radius $R(\tau)$};
  \node[anchor=west,font=\small] at (2.45,1.6) {about the point $c(\tau)\,e_z$};
  \node[anchor=west,font=\small,red!70!black] at (2.45,0.75) {right half: labels with squeeze $t=0.9$};
  \node[anchor=west,font=\small,blue!60!black] at (2.45,0.35) {left half: labels with $t=0$ (hedgehog)};
  \node[anchor=west,font=\small] at (2.45,-0.55) {three levels $\tau_1<\tau_2<\tau_3$:};
  \node[anchor=west,font=\small] at (2.45,-0.95) {nested spheres, not concentric};
\end{tikzpicture}
\caption{A map of the family $\cM$ in a plane through the axis.  The level surfaces are nested round spheres.  On each of
them the label at the polar angle $\Theta$ is the hedgehog's label at the polar angle $\alpha$, where
$\tan\frac\alpha2=e^t\tan\frac\Theta2$.  The picture shows the labels on the middle sphere for $t=0$ (left half) and
for $t=0.9$ (right half).}\label{fig:family}
\end{figure}

\begin{theorem}[\proved, from the \certified{} statements named below]\label{thm:E1}
Let $\mu=1$ or $\mu=0.526$.  Every $U\in\cM$ of finite energy satisfies
\[E(U)\ \ge\ E(H).\]
\end{theorem}
\noindent The proof is completed in Section~\ref{sec:far}.  It uses these computer-assisted statements: the existence and
the properties of the profile (Theorems \ref{P:thm} and \ref{P:thm:props}); the static inequality at all states of all
levels up to a last level (Theorems \ref{thm:all} and \ref{thm:twoall}); and five numerical facts about the far field
(Proposition~\ref{prop:far}).  Everything else is proved by hand in this paper.

\subsection{The proof in one page}\label{sec:onepage}
\begin{enumerate}[leftmargin=*,itemsep=3pt,topsep=3pt]
\item \textbf{The energy as a one-dimensional problem} (Section~\ref{sec:lag}).  For $U\in\cM$ the energy is
$E(U)=\int_0^\pi L\,\dd\tau$, where the integrand $L$ at the level $\tau$ depends on the state $(R,t)$ and on the
velocities $(R',c',t')$.  So the question is a problem of the calculus of variations in one variable, with three unknown
functions.

\item \textbf{A calibration} (Section~\ref{sec:crit}).  Suppose a function $S$ of the level and the state satisfies
$L\ge\frac{\dd}{\dd\tau}S$ along every map of the family, $S\to0$ at the centre, and $S\to E(H)$ at infinity.  Then
$E(U)=\int L\ge E(H)$.  A first candidate $S_0$ depends only on the level and on the volume enclosed by the level sphere.
It is built from the hedgehog profile, and it gives
\[L-\frac{\dd S_0}{\dd\tau}\ \ge\ \big(\text{change of the energy of the level caused by the squeeze}\big)+\delta_Z,\qquad\delta_Z\ge0 .\]
For spheres without squeeze the first term vanishes.  This already proves the theorem for all maps of $\cM$ with
$t\equiv0$.

\item \textbf{Why the squeeze is a real problem} (Figure~\ref{fig:jensen}).  In the outer part of the hedgehog a squeeze
\emph{lowers} the energy carried by a single level sphere.  The reason is that the energy per unit area, as a function
$h_K(D)$ of the flux density $D$, is concave there.  So $S_0$ alone cannot work, and the comparison of what a squeeze
saves on the outer levels with what it costs elsewhere is the heart of the matter.  It is not a perturbative question.

\item \textbf{The credit} (Section~\ref{sec:coord}).  We add to $S_0$ a \emph{credit} $B=b(\tau)\,F(m)\,W(R/r)$, where
$m$ is the dipole of the flux on the level sphere (it measures the squeeze) and $b\ge0$ is a function of the level.
A squeezed state has to pay into the credit on the inner levels, where the squeeze is expensive, and may draw on it on
the outer levels.  After the velocities are eliminated by completing squares, the requirement
$L\ge\frac{\dd}{\dd\tau}(S_0+B)$ becomes one inequality
\[\Psi(r,\varrho,t)\ \ge\ 0\]
for a function of three real variables: the level, the size of the sphere, and the squeeze (Proposition~\ref{prop:crit}).
We call it the \emph{static inequality}, because no velocity is left in it.

\item \textbf{The static inequality holds at every state of every level up to a last one}
(Section~\ref{sec:allstates}, Part~II).  For extreme states (large squeezes, large or small spheres, levels without
credit) this follows from lemmas with explicit bounds.  For the rest it is verified by interval arithmetic on about
$8\cdot10^5$ cells.  The delicate place is the neighbourhood of the hedgehog's own states, where $\Psi$ vanishes to second
order; there the program expands in Taylor series with rigorously bounded remainders.

\item \textbf{The far field} (Section~\ref{sec:far}).  The calibration is stopped at a last level, at the radius
$r_*=9.53$ for $\mu=1$ and $r_*=7.42$ for $\mu=0.526$, where the hedgehog is closer to the vacuum than $1.52\cdot10^{-5}$ resp.\
$3.44\cdot10^{-3}$.  What the map does outside is not followed level by level.  Its energy there is bounded below by the
Yukawa energy of its boundary values, or by a comparison with an exact radial solution, and the credit accumulated up
to the last level pays for the squeeze with a factor of at least $1.65$ resp.\ $1.20$ to spare.

\item \textbf{The profile} (Part~III).  All of the above uses the profile of the hedgehog: its existence, some sign
conditions on the whole half line, and polynomial enclosures with error bounds.  These are proved by a rigorous
integration of the profile equation.
\end{enumerate}
Figure~\ref{fig:deps} shows how the statements depend on each other.

\begin{figure}[t]\centering
\begin{tikzpicture}[>=Stealth,box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=3pt,minimum height=13mm,text width=42mm}]
\node[box] (lag) at (0,0) {Energy of a map of $\cM$\\ Lemma \ref{lem:lag} (\proved)};
\node[box] (prof) at (5.05,0) {Profile of $H$: existence,\\ enclosure, signs\\ Theorems \ref{P:thm}, \ref{P:thm:props} (\certified)};
\node[box] (all) at (10.1,0) {$\Psi\ge0$ at all states\\ up to the last level\\ Theorems \ref{thm:all}, \ref{thm:twoall} (\certified)};
\node[box] (crit) at (0,-2.1) {Credit and static criterion\\ Proposition \ref{prop:crit} (\proved)};
\node[box] (cal) at (5.05,-2.1) {Calibration $S_0$; defect $\delta_Z\ge0$\\ Lemmas \ref{lem:cal}, \ref{lem:Z} (\proved)};
\node[box] (far) at (10.1,-2.1) {Far field\\ Lemmas \ref{lem:ext}, \ref{lem:rad}, \ref{lem:cmp} (\proved)\\ Proposition \ref{prop:far} (\certified)};
\node[box] (thm) at (5.05,-4.3) {Theorem \ref{thm:E1}\\ $E(U)\ge E(H)$ on $\cM$};
\draw[->] (lag) -- (crit);
\draw[->] (prof) -- (cal);
\draw[->] (prof) -- (all);
\draw[->] (cal) -- (crit);
\draw[->] (prof.south east) -- (far.north west);
\draw[->] (crit.south) -- (thm.north west);
\draw[->] (far.south) -- (thm.north east);
\draw[->] (all.east) -- ++(0.35,0) |- (thm.east);
\end{tikzpicture}
\caption{The structure of the proof.  An arrow means ``is used in''.}\label{fig:deps}
\end{figure}

\subsection{What the theorem does not say}
Nothing is proved for maps outside $\cM$; in particular the theorem does not show that the hedgehog minimises the energy
among all maps of degree one.  Equality and uniqueness are not discussed.  The computations were made for the two masses
$\mu=1$ and $\mu=0.526$ only.  Section~\ref{sec:open} gives the complete list of what is open and of what has been checked.

One part of every competitor is unrestricted.  The proof uses the structure of $\cM$ only on the levels below the last
level $\tau_*$; outside the level surface of $\tau_*$ the map may be any finite-energy continuation with values in $S^3$
(Remark~\ref{rem:E1}).

\subsection{Notation}\label{sec:notation}
\begin{center}\footnotesize\renewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{4pt}
\begin{tabular}{lp{84mm}l}\toprule
symbol&meaning&defined in\\\midrule
$\theta$, $n$&level and label of a map, $U=(-\cos\theta,\sin\theta\,n)$&Section \ref{sec:results}\\
$V(\theta)$&potential, $2\mu^2(1+\cos\theta)$&Section \ref{sec:results}\\
$g$, $f=\pi-g$&profile of the hedgehog&\eqref{eq:ode}\\
$\tau$, $s=\sin\tau$&a value of the level&Definition \ref{def:M}\\
$R(\tau)$, $c(\tau)$, $t(\tau)$&radius, position and squeeze of the level sphere&Definition \ref{def:M}\\
$x$, $y$&position cosine $\cos\Theta$ and label cosine $\cos\alpha$ on a level sphere&Section \ref{sec:lag}\\
$j$&label factor, $1/(\cosh t-x\sinh t)$&Section \ref{sec:lag}\\
$\Db$, $D$&mean flux density $s^2/R^2$; flux density $\Db\,j^2$&Section \ref{sec:lag}\\
$\nu$, $\omega$&thickness and twist of a map of $\cM$&Lemma \ref{lem:lag}\\
$m$&dipole of the flux, $\coth t-t/\sinh^2t$&\eqref{eq:m}\\
$p$, $q$, $D_*$, $K$, $\kappa$, $\varphi_1$, $Y$&functions of the profile&Section \ref{sec:prof}\\
$r_Y$&the zero of $Y$&Section \ref{sec:prof}\\
$h_K(D)$&$2\sqrt{(1+2D)(D^2+2D+K)}$&\eqref{eq:hK}\\
$E_*(\tau)$, $v_*(\tau)$&energy of $H$ and volume inside its level surface of $\tau$&Section \ref{sec:crit}\\
$r$, $\varrho$&level radius, $\tau=g(r)$; field radius, $s/R=q(\varrho)$&Section \ref{sec:crit}\\
$\varrho_\Gamma(\tau)$, $D_\Gamma$&where the calibration field is frozen&Section \ref{sec:crit}\\
$\bar\kappa$, $\Kb$, $N$&the calibration field&Section \ref{sec:crit}\\
$S_0$, $Z$, $\delta_Z$&calibration function, its defect density, the defect&Section \ref{sec:crit}\\
$b$, $F$, $W$, $x_0$, $B$&the credit $B=b\,F(m)\,W(R/r)$&Section \ref{sec:coord}\\
$\beta$, $B_v$, $K_{\rm eff}$, $\Psi_0$, $\Psi$&the static inequality&\eqref{eq:Psi}\\
$r_i$&nodes of the credit function&Theorem \ref{thm:block}\\
$r_*$, $\tau_*$&the last level&Section \ref{sec:far}\\
$Y(R)$, $S(R)$, $\mathrm{Cal}(R)$, $B_*(R)$&far-field quantities&Section \ref{sec:far}\\\bottomrule
\end{tabular}\end{center}
\noindent Two letters have two meanings each, as in the technical version: $Y$ is a function of the profile in Sections
\ref{sec:prof}--\ref{sec:allstates} and a function of the sphere radius, $Y(R)$, in Section~\ref{sec:far}; $r_i$ with a
numerical index is a node of the credit function, while $r_i$ with the letter $i$ (in Section~\ref{sec:gap}, in the
captions of Figures \ref{fig:jensen} and \ref{fig:credit}, and in Part~III) is the zero of $\partial_D^2h_K(D_*)$.  The
context always decides.

\section{Step 1: the energy of a map of the family}\label{sec:lag}
\emph{Purpose of this step.}  A map of $\cM$ is described by three functions of one variable.  We compute its energy as
an integral over the level.  This turns the comparison with the hedgehog into a variational problem in one variable.

\medskip
Fix a level $\tau\in(0,\pi)$ and write $s=\sin\tau$.  On the level sphere we use the \emph{position cosine}
$x=\cos\Theta\in[-1,1]$ and the functions
\begin{equation}\label{eq:jy}
j=\frac1{\cosh t-x\sinh t},\qquad y=\frac{x\cosh t-\sinh t}{\cosh t-x\sinh t},\qquad \Db=\frac{s^2}{R^2},\qquad D=\Db\,j^2 .
\end{equation}
Their meaning is this.  The M\"obius map of Definition~\ref{def:M} sends the polar angle $\Theta$ of the position to the
polar angle $\alpha$ of the label; $y=\cos\alpha$ is the \emph{label cosine}, and
\begin{equation}\label{eq:alpha}
\frac{\partial\alpha}{\partial\Theta}=\frac{\sin\alpha}{\sin\Theta}=j,\qquad\frac{\partial\alpha}{\partial t}=\sin\alpha,
\qquad\frac{\dd y}{\dd x}=j^2 .
\end{equation}
(From $\tan\frac\alpha2=e^t\tan\frac\Theta2$: differentiating in $\Theta$ gives
$\partial_\Theta\alpha=e^t\cos^2\frac\alpha2/\cos^2\frac\Theta2$, which is also $\sin\alpha/\sin\Theta$; with $u=\tan\frac\Theta2$,
$x=(1-u^2)/(1+u^2)$ one finds $\sin\alpha/\sin\Theta=e^t(1+u^2)/(1+e^{2t}u^2)=1/(\cosh t-x\sinh t)$.  Differentiating in $t$
gives $\partial_t\alpha=2\tan\frac\alpha2\cos^2\frac\alpha2=\sin\alpha$.  Finally $\dd y=-\sin\alpha\,\dd\alpha=j^2\,\dd x$.)
So $j$ is the factor by which the M\"obius map stretches lengths at the point $x$, $j^2$ is the factor for areas, and
$D=\Db j^2$ is the \emph{flux density}: the area of the label sphere of radius $s$ covered per unit area of the level
sphere.  The total flux does not depend on the squeeze,
\begin{equation}\label{eq:flux}
\int_{-1}^1j^2\,\dd x=\int_{-1}^1\dd y=2,\qquad\text{hence}\qquad\int_{-1}^1(D-\Db)\,\dd x=0 .
\end{equation}
The \emph{dipole} of the flux is its mean position in units of $R$,
\begin{equation}\label{eq:m}
m:=\frac12\int_{-1}^1x\,j^2\,\dd x=\coth t-\frac{t}{\sinh^2t},\qquad\text{and}\qquad\frac12\int_{-1}^1y\,\dd x=-m .
\end{equation}
(For the first integral substitute $u=\cosh t-x\sinh t$.  For the second, $\frac12\int x\,j^2\dd x=\frac12\int x\,\dd y$ is the
mean over the label sphere of the position cosine, i.e.\ the mean of the inverse M\"obius map, which is the map with squeeze
$-t$; and replacing $t$ by $-t$ and $x$ by $-x$ changes the sign of $y$.)  The dipole increases from $0$ at $t=0$ to
$1$ as $t\to\infty$, and $m(-t)=-m(t)$.

\begin{lemma}[the energy of a map of $\cM$; \proved]\label{lem:lag}
Let $U\in\cM$, and on the level sphere of $\tau$ put
\[\nu=R'+c'x,\qquad\omega=s\,j\,\sqrt{1-x^2}\,\Big(t'+\frac{c'}R\Big).\]
Then the energy of $U$ inside the level surface of $\tau_1$ is $\int_0^{\tau_1}L\,\dd\tau$ with
\begin{equation}\label{eq:L}
L=2\pi R^2\int_{-1}^1\Big[\frac{1+2D}\nu+\big(2D+D^2+V(\tau)\big)\,\nu+(1+D)\,\frac{\omega^2}\nu\Big]\dd x .
\end{equation}
\end{lemma}
\noindent The two functions on the sphere have a geometric meaning: $\nu$ is the \emph{thickness} of the layer between
neighbouring level spheres (per unit of the level), and $\omega$ measures how fast the labels turn as one crosses the
layer.  The first two terms of \eqref{eq:L} say that a thin layer is expensive because of the gradient of the level, and
a thick layer is expensive because of what the labels and the potential cost per unit volume.
\begin{proof}
\emph{Coordinates.}  The map $(\tau,\Theta,\varphi)\mapsto X=c(\tau)\,e_z+R(\tau)\,(\sin\Theta\cos\varphi,\sin\Theta\sin\varphi,\cos\Theta)$
has, in the orthonormal frame $(e_r,e_\Theta,e_\varphi)$ of the sphere,
\[X_\tau=\nu\,e_r-c'\sin\Theta\,e_\Theta,\qquad X_\Theta=R\,e_\Theta,\qquad X_\varphi=R\sin\Theta\,e_\varphi ,\]
because $e_z=\cos\Theta\,e_r-\sin\Theta\,e_\Theta$.  Its Jacobian is $\nu R^2\sin\Theta$, and $\nu\ge R'-|c'|>0$.  By the
conditions of Definition~\ref{def:M} the spheres are nested and exhaust the space, so these are coordinates on
$\mathbb R^3$ without one point and the axis, and the volume element is $\nu R^2\sin\Theta\,\dd\tau\,\dd\Theta\,\dd\varphi$.

\emph{Gradients.}  The level is $\theta=\tau$, so $\nabla\theta\cdot X_\tau=1$ and $\nabla\theta\cdot X_\Theta=\nabla\theta\cdot X_\varphi=0$, which gives
$\nabla\theta=e_r/\nu$.  The label angle $\alpha(\tau,\Theta)$ has, by \eqref{eq:alpha}, $\partial_\Theta\alpha=j$ and
$\partial_\tau\alpha=t'\sin\alpha$.  From $\partial_\Theta\alpha=\nabla\alpha\cdot X_\Theta$ and $\partial_\tau\alpha=\nabla\alpha\cdot X_\tau$ we get the components
$(\nabla\alpha)_\Theta=j/R$ and $(\nabla\alpha)_r=[t'\sin\alpha+c'\sin\Theta\,j/R]/\nu=\sin\alpha\,(t'+c'/R)/\nu$, where
$\sin\Theta\,j=\sin\alpha$ was used.  Since $\sin\alpha=j\sqrt{1-x^2}$, this is $\nabla\alpha=(j/R)\,e_\Theta+(\omega/(s\nu))\,e_r$.  The
azimuth has $\nabla\varphi=e_\varphi/(R\sin\Theta)$.

\emph{The differential of $U$.}  Let $\epsilon_\theta,\epsilon_\alpha,\epsilon_\varphi$ be the derivatives of
$U=(-\cos\theta,\sin\theta\,n(\alpha,\varphi))$ with respect to $\theta$, $\alpha$ and $\varphi$, normalised.  They are orthonormal
and tangent to $S^3$, and $\dd U=\dd\theta\otimes\epsilon_\theta+s\,\dd\alpha\otimes\epsilon_\alpha+s\sin\alpha\,\dd\varphi\otimes\epsilon_\varphi$.  With the gradients just
computed, $\dd U=a\otimes\epsilon_\theta+b\otimes\epsilon_\alpha+c\otimes\epsilon_\varphi$, where
\[a=\frac1\nu\,e_r,\qquad b=\frac\omega\nu\,e_r+\lambda\,e_\Theta,\qquad c=\lambda\,e_\varphi,\qquad\lambda=\frac{s\,j}R,\quad\lambda^2=D .\]
\emph{The energy density.}  $|\dd U|^2=|a|^2+|b|^2+|c|^2=(1+\omega^2)/\nu^2+2D$, and
\[|\Lambda^2\dd U|^2=|a\wedge b|^2+|a\wedge c|^2+|b\wedge c|^2=\frac D{\nu^2}+\frac D{\nu^2}+D\Big(\frac{\omega^2}{\nu^2}+D\Big).\]
The sum, with the potential, is $(1+2D)/\nu^2+2D+D^2+V+(1+D)\,\omega^2/\nu^2$.  Multiply by the volume element and integrate
over $\varphi$.
\end{proof}
\noindent \emph{The hedgehog.}  For $H$ the level $\tau$ sits at the radius $r$ with $g(r)=\tau$, so $R'=1/g'(r)$, and
$\nu=1/p$, $\omega=0$, $D=\Db=\sin^2g/r^2$.  Hence the energy $E_*(\tau)$ of $H$ inside its level surface of $\tau$ has the
derivative
\begin{equation}\label{eq:Estar}
E_*'(\tau)=4\pi r^2\Big[(1+2D_*)\,p+\frac{2D_*+D_*^2+V(\tau)}p\Big],\qquad p=g'(r),\quad D_*=\frac{\sin^2g(r)}{r^2}.
\end{equation}

\section{Step 2: what is used of the hedgehog profile}\label{sec:prof}
\emph{Purpose of this step.}  The calibration is built from the profile $g$ of the hedgehog.  We collect the functions of
the profile that occur, and the facts about them that the proof uses.  The facts are established in Part~III by a
rigorous numerical integration of the profile equation; here we only state them.

\medskip
With $g=\pi-f$ the solution of \eqref{eq:ode} of Theorem~\ref{P:thm}, put
\begin{equation}\label{eq:profq}
\begin{gathered}
p=g',\qquad q=\frac{\sin g}r,\qquad D_*=q^2,\qquad\varphi_1=q-p\cos g,\\
K=(1+2D_*)\,p^2-2D_*-D_*^2,\qquad\kappa=K-V(g),\qquad Y=D_*^2-D_*-\kappa .
\end{gathered}
\end{equation}
Here $V(g)=2\mu^2(1+\cos g)$ is the potential along the hedgehog, $D_*$ is the flux density of the hedgehog's own level
sphere, and $1/p$ is the thickness of its layers.  The
function $K$ is defined so that
\begin{equation}\label{eq:Kdef}
2D_*+D_*^2+K=(1+2D_*)\,p^2 ;
\end{equation}
the reason will become clear in Section~\ref{sec:crit}, where $\kappa$ appears as a \emph{price of volume}.  Since
$q'=(p\cos g-q)/r$, we have $q'=-\varphi_1/r$.  At the centre, with $a=g'(0)$: $p,q\to a$, $K\to a^4-a^2$,
$\kappa\to a^4-a^2-4\mu^2$ and $Y\to4\mu^2$.

\paragraph{Facts used} (all \certified; Theorems \ref{P:thm} and \ref{P:thm:props}).
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{Existence and energy.}  The profile exists on $(0,\infty)$ with $0<g<\pi$, $g'>0$ and $g\to\pi$, and the energy of
$H$ lies in the interval \eqref{eq:EH}.
\item \emph{Signs on the whole half line.}  $\varphi_1>0$, so that $q$ decreases strictly from $a$ to $0$; $\ p>q$;
$\ \kappa>0$; and $Y'<0$ wherever $Y\ge0$, so that $\{Y\ge0\}=(0,r_Y]$ for a radius $r_Y$ with
\[r_Y\in\begin{cases}\rY&(\mu=1),\\{} [0.156414756367439,\,0.156414756367667]&(\mu=0.526).\end{cases}\]
\item \emph{Enclosures.}  On $[\frac1{16},r_N]$, with $r_N=10$ for $\mu=1$ and $r_N=16$ for $\mu=0.526$, the functions $g$
and $g'$ are enclosed by piecewise polynomials of degree $12$ with explicit remainder terms, and the slope $a=g'(0)$ is
enclosed with an error of at most $10^{-15}$ (Theorem~\ref{P:thm:props}(6), Table~\ref{P:tab}).
\item \emph{The tail.}  For $r\ge r_N$ the profile decays like the solution of the linearised equation:
$\big|p/f-m_{\rm lin}(r)\big|<\delta_N$ with $m_{\rm lin}(r)=\mu\big[1-\frac1{\mu r+1}+\frac2{\mu r}\big]$ and
$\delta_N<3\cdot10^{-11}$, and the energy of $H$ outside $r_N$ is given by a formula with an explicit error bound
(Theorem~\ref{P:thm}(2), Lemmas \ref{P:lem:band} and \ref{P:lem:tail}).
\end{enumerate}
\noindent \emph{Where they are used.}  (ii) is what makes the calibration work: it gives the sign of the defect
(Lemma~\ref{lem:Z}).  (iii) is the input of all interval computations of Part~II.  (iv) is used at the far end: in
the limit $\tau\to\pi$ of Proposition~\ref{prop:crit}, in Lemma~\ref{lem:rad}, and in Proposition~\ref{prop:far}.

One identity is used again and again.  It follows from the profile equation and the definitions alone.
\begin{lemma}[\proved]\label{lem:kappaprime}
$\displaystyle\kappa'=-\frac4r\,(1+D_*)\,(p^2-D_*)$; in particular $\kappa'<0$, by {\rm(ii)}.
\end{lemma}
\begin{proof}
In terms of $g$, equation \eqref{eq:ode} reads $(r^2+2\sin^2g)\,g''+2rg'+\sin2g\,(g'^2-1-\sin^2g/r^2)+\mu^2r^2\sin g=0$.
Divide by $r^2$ and use $\sin2g/r^2=2q\cos g/r$:
\[(1+2D_*)\,p'=-\frac{2p}r-\frac{2q\cos g}r\,(p^2-1-D_*)-\mu^2\sin g .\]
From \eqref{eq:profq}, $K'=2D_*'\,(p^2-1-D_*)+2(1+2D_*)\,p\,p'$, and $D_*'=2qq'=-2q\,(q-p\cos g)/r$.  Inserting,
the terms with $\cos g$ cancel and
\[K'=-\frac4r\big[p^2+D_*(p^2-1-D_*)\big]-2\mu^2p\sin g=-\frac4r(1+D_*)(p^2-D_*)-2\mu^2p\sin g .\]
Finally $\frac{\dd}{\dd r}V(g)=-2\mu^2p\sin g$.
\end{proof}

\section{Step 3: a calibration by level sets}\label{sec:crit}
\emph{Purpose of this step.}  We construct a function $S_0$ of the level and of the enclosed volume such that
$L-\frac{\dd}{\dd\tau}S_0$ is bounded below by an explicit expression without velocities.  For spheres without squeeze the
expression is non-negative.  For squeezed spheres it need not be, and we see why.

\subsection{The principle}
Let $U\in\cM$ have the states $(R(\tau),t(\tau))$, and suppose that $S$ is a function of the level and the state with the
following properties: (1) along $U$, $L\ge\frac{\dd}{\dd\tau}S$ at almost every level; (2) $S\to0$ as $\tau\to0$; (3) the
lower limit of $S$ as $\tau\to\pi$ is at least $E(H)$.  Then, by Lemma~\ref{lem:lag},
\[E(U)=\int_0^\pi L\,\dd\tau\ \ge\ \liminf_{\tau\to\pi}S-\lim_{\tau\to0}S\ \ge\ E(H).\]
This is the classical method of a verification function for a variational problem in one variable.  The proof of
Theorem~\ref{thm:E1} is the construction of such an $S$ and the verification of (1).  The difficulty is entirely in (1),
which must hold for \emph{all} states and \emph{all} velocities.

\subsection{The price of volume and the function \texorpdfstring{$h_K$}{hK}}
Let a sphere of radius $R$ at the level $\tau$ be given, with the notation \eqref{eq:jy}.  By Lemma~\ref{lem:lag},
dropping the term with $\omega^2$,
\[L\ \ge\ 2\pi R^2\int_{-1}^1\Big[\frac{1+2D}\nu+\big(2D+D^2+V(\tau)\big)\,\nu\Big]\dd x .\]
The thickness $\nu(x)>0$ is at the disposal of the competitor at each point of the sphere, but its mean is tied to the
growth of the enclosed volume $v=\frac{4\pi}3R^3$:
\begin{equation}\label{eq:vprime}
2\pi R^2\int_{-1}^1\nu\,\dd x=4\pi R^2R'=v' .
\end{equation}
We therefore introduce a number $\bar\kappa$, a \emph{price of volume}, and write $\Kb=\bar\kappa+V(\tau)$:
\[\big(2D+D^2+V\big)\,\nu=\big(2D+D^2+\Kb\big)\,\nu-\bar\kappa\,\nu .\]
For $A>0$, $B\ge0$ the infimum of $A/\nu+B\nu$ over $\nu>0$ is $2\sqrt{AB}$.  So with
\begin{equation}\label{eq:hK}
h_K(D):=2\sqrt{(1+2D)\,(D^2+2D+K)}\qquad(D\ge0,\ D^2+2D+K\ge0)
\end{equation}
we obtain, for every number $\bar\kappa$ with $D^2+2D+\Kb\ge0$ on the sphere,
\begin{equation}\label{eq:Lbound}
L\ \ge\ 2\pi R^2\int_{-1}^1h_{\Kb}(D)\,\dd x-\bar\kappa\,v' .
\end{equation}
In words: $h_K(D)$ is the least energy, per unit area and per unit of the level, of a layer with the flux density $D$
when volume has the price $K-V$.

\emph{The hedgehog makes this an equality.}  For $H$ we have $D=D_*$ and $\nu=1/p$.  The minimising thickness in
\eqref{eq:hK} is $\nu=\sqrt{(1+2D)/(D^2+2D+K)}$, and by \eqref{eq:Kdef} this equals $1/p$ exactly when $K$ is the function
$K(r)$ of the profile.  So $K$ is \emph{defined} by the requirement that the hedgehog's thickness is optimal, and
$\kappa=K-V(g)$ is the price of volume at which the hedgehog is in equilibrium.  With $v_*(\tau)=\frac{4\pi}3r^3$, the
volume inside the hedgehog's level surface of $\tau=g(r)$, and with \eqref{eq:Estar}:
\begin{equation}\label{eq:hedge}
E_*'(\tau)+\kappa(r)\,v_*'(\tau)=4\pi r^2\,h_K(D_*)=8\pi r^2\,(1+2D_*)\,p,\qquad v_*'=\frac{4\pi r^2}p .
\end{equation}

\subsection{The calibration field and the function \texorpdfstring{$S_0$}{S0}}
To use \eqref{eq:Lbound} for a competitor we must say which price $\bar\kappa$ belongs to a sphere of radius $R$ at a
level $\tau$.  We let the hedgehog decide: we look for the radius $\varrho$ at which the hedgehog has the same flux
density as our sphere, and we take the price that the hedgehog has there.

\emph{The field radius.}  By fact (ii) of Section~\ref{sec:prof}, $q$ decreases strictly from $a$ to $0$.  So if
$\Db=s^2/R^2<a^2$, there is exactly one radius $\varrho$ with
\begin{equation}\label{eq:rho}
q(\varrho)=\frac sR,\qquad\text{i.e.}\qquad D_*(\varrho)=\Db .
\end{equation}
We call $\varrho$ the \emph{field radius} of the sphere.  Large spheres have large $\varrho$.  The hedgehog's own sphere
at the level $\tau=g(r)$ has $\varrho=r$.

\emph{A threshold for small spheres.}  At the centre $Y=4\mu^2=V(0)$, and $Y$ decreases strictly to $0$ on $(0,r_Y]$
(fact (ii)).  So for every level $\tau\in(0,\pi)$ there is exactly one radius $\varrho_\Gamma(\tau)\in(0,r_Y)$ with
$Y(\varrho_\Gamma)=V(\tau)$; put $D_\Gamma=q(\varrho_\Gamma)^2$.

\emph{The field.}  For the sphere of radius $R$ at the level $\tau$, with $v=\frac{4\pi}3R^3$, let
\begin{align}
&\text{if }\Db\le D_\Gamma:&&\bar\kappa=\kappa(\varrho)\ \text{ with $\varrho$ from \eqref{eq:rho}, }\varrho\ge\varrho_\Gamma,&&N=4\pi R^2\,h_{\Kb}(\Db),\label{eq:above}\\
&\text{if }\Db>D_\Gamma:&&\bar\kappa=\kappa(\varrho_\Gamma(\tau)),&&N=4\pi s^2\,\frac{h_{\Kb}(D_\Gamma)}{D_\Gamma},\label{eq:below}
\end{align}
and in both cases $\Kb=\bar\kappa+V(\tau)$, which is positive because $\kappa>0$.  In the first case we say that the sphere
lies \emph{above} $\varrho_\Gamma$, in the second \emph{below}; below, $\Kb=D_\Gamma^2-D_\Gamma$ by the definition of $Y$.  The
number $N$ is the energy per unit of the level that the calibration attributes to the sphere: above $\varrho_\Gamma$ it is
the area times $h$ at the mean flux density.  The second case concerns spheres that are very small for their level.
There the flux density is beyond the point where the energy \emph{per unit flux}, $h_K(D)/D$, is smallest
(Lemma~\ref{lem:Z}(e)), and the field is frozen at that point.  The hedgehog's own sphere lies above $\varrho_\Gamma$:
at $\varrho=r$, $\ \Kb-(\Db^2-\Db)=K-D_*^2+D_*=(1+2D_*)(p^2-D_*)>0$, i.e.\ $Y(r)<V(\tau)$.

As functions of $(\tau,v)$, $\bar\kappa$ and $N$ are continuous and piecewise $C^1$.  Now define
\begin{equation}\label{eq:S0}
S_0(\tau,v)=E_*(\tau)-\int_{v_*(\tau)}^{v}\bar\kappa(\tau,v')\,\dd v',\qquad Z=\partial_vN+\partial_\tau\bar\kappa,\qquad
\delta_Z(\tau,v)=\int_{v_*(\tau)}^{v}Z(\tau,v')\,\dd v' .
\end{equation}
In words: $S_0$ is the energy that the hedgehog has spent up to the level $\tau$, corrected by the price of the volume by
which the competitor is ahead of the hedgehog or behind it.  On the hedgehog's own path, $v=v_*(\tau)$, we have
$S_0=E_*$ and $\delta_Z=0$.

\begin{lemma}[calibration identity; \proved]\label{lem:cal}
$\partial_vS_0=-\bar\kappa$ and $\partial_\tau S_0=N-\delta_Z$.  Consequently, for $U\in\cM$ with $v(\tau)=\frac{4\pi}3R(\tau)^3$,
\[L-\frac{\dd}{\dd\tau}S_0(\tau,v(\tau))=2\pi R^2\int_{-1}^1\Big[\frac{1+2D}\nu+\big(2D+D^2+\Kb\big)\,\nu+(1+D)\,\frac{\omega^2}\nu\Big]\dd x-N+\delta_Z .\]
\end{lemma}
\begin{proof}
The first formula is the definition.  For the second, the derivative of the lower limit of the integral contributes
$\bar\kappa(\tau,v_*)\,v_*'=\kappa(r)\,v_*'$, and by \eqref{eq:hedge} $E_*'+\kappa(r)\,v_*'=4\pi r^2h_K(D_*)=N(\tau,v_*(\tau))$.  Hence
\[\partial_\tau S_0=N(\tau,v_*)-\int_{v_*}^v\partial_\tau\bar\kappa\,\dd v'=N(\tau,v)-\int_{v_*}^v\big(\partial_vN+\partial_\tau\bar\kappa\big)\,\dd v' .\]
For the last statement, $\frac{\dd}{\dd\tau}S_0(\tau,v(\tau))=N-\delta_Z-\bar\kappa\,v'$; insert Lemma~\ref{lem:lag} and
\eqref{eq:vprime}, and write $V=\Kb-\bar\kappa$.
\end{proof}

The whole point of the construction is that the defect has a sign.
\begin{lemma}[the defect; \proved, from facts {\rm(ii)}]\label{lem:Z}
{\rm(a)} $\kappa'=-\frac4r(1+D_*)(p^2-D_*)<0$ {\rm(Lemma~\ref{lem:kappaprime})}.

{\rm(b)} At a sphere above $\varrho_\Gamma$, with the profile quantities taken at the field radius $\varrho$, and with
$X=\cos g(r)-\cos g(\varrho)$, $\ \delta=2\mu^2X/(1+2D_*)$ and $\bar P=\sqrt{p^2+\delta}$,
\[Z=\frac{4(1+D_*)}{R\,\bar P\,\varphi_1}\Big\{(p^2-D_*)\,\bar P\,X+\delta\,\Big[\varphi_1+\frac{(p^2-D_*)\cos g}{\bar P+p}\Big]\Big\},\]
which has the sign of $\varrho-r$.

{\rm(c)} At a sphere below $\varrho_\Gamma$, $Z=\kappa'(\varrho_\Gamma)\,\varrho_\Gamma'(\tau)<0$.

{\rm(d)} $\delta_Z\ge0$ at every state, and for two spheres on the same side of the hedgehog's, $\delta_Z$ is larger at the
one farther from it.

{\rm(e)} For $K>0$ the function $D\mapsto h_K(D)/D$ on $(0,\infty)$ has its only minimum at the positive root of
$D^2-D=K$.  Consequently $2\pi R^2\int_{-1}^1h_{\Kb}(D)\,\dd x\ge N$ at every state below $\varrho_\Gamma$.
\end{lemma}
\begin{proof}
(b) All profile quantities are taken at $\varrho$.  First, $\Kb=\kappa(\varrho)+V(\tau)=K+2\mu^2X$, so by \eqref{eq:Kdef}
\[\bar P^2=p^2+\delta=\frac{D_*^2+2D_*+\Kb}{1+2D_*}>0,\qquad h_{\Kb}(\Db)=2(1+2D_*)\,\bar P,\qquad\partial_Kh_{\Kb}(\Db)=\frac1{\bar P}.\]
Next, with $P(D)=(1+2D)(D^2+2D+K)$ one computes $2P-DP'=2(1+D)(K+D-D^2)$, so that
\begin{equation}\label{eq:hDh}
h_K-D\,\partial_Dh_K=\frac{2(1+D)\,(K+D-D^2)}{\sqrt{P}},\quad\text{and at }(\Kb,\Db):\ \ \frac{2(1+D_*)(\bar P^2-D_*)}{\bar P}.
\end{equation}
The field radius depends on $(\tau,R)$ through $q(\varrho)=\sin\tau/R$; with $q'=-\varphi_1/\varrho$ this gives
\[\partial_R\varrho=\frac{q\,\varrho}{R\,\varphi_1},\qquad\partial_\tau\varrho=-\frac{\cos\tau\;\varrho}{R\,\varphi_1}.\]
Now $N=4\pi R^2h_{\Kb}(\Db)$ with $\Db=s^2/R^2$ and $\partial_v=(4\pi R^2)^{-1}\partial_R$, so
$\partial_vN=\frac2R(h-D\partial_Dh)+\partial_Kh\;\kappa'(\varrho)\,\partial_R\varrho$, and with (a)
\[\partial_vN=\frac{4(1+D_*)}{R\bar P}\Big[\bar P^2-D_*-\frac{(p^2-D_*)\,q}{\varphi_1}\Big],\qquad
\partial_\tau\bar\kappa=\kappa'(\varrho)\,\partial_\tau\varrho=\frac{4(1+D_*)(p^2-D_*)\cos\tau}{R\,\varphi_1}.\]
Add the two, and use $\bar P^2=p^2+\delta$, $\cos\tau=X+\cos g$, $\varphi_1-q=-p\cos g$ and $\bar P-p=\delta/(\bar P+p)$:
\[(\bar P^2-D_*)\varphi_1-(p^2-D_*)\,q+(p^2-D_*)\bar P\cos\tau=\delta\,\varphi_1+(p^2-D_*)\Big[\bar PX+\frac{\delta\cos g}{\bar P+p}\Big].\]
This is the formula.  \emph{Sign.}  The profile $g$ increases, so $X$ and $\delta$ have the sign of $\varrho-r$.  Further
$p^2>D_*$ by (ii).  The square bracket of the formula is positive: for $\cos g\ge0$ because $\varphi_1>0$; for $\cos g<0$
because $(p^2-D_*)/(\bar P+p)<p$ and $\varphi_1=q+p\,|\cos g|$.

(c) There $N$ depends on $\tau$ only, and $\bar\kappa=\kappa(\varrho_\Gamma(\tau))$.  Differentiating $Y(\varrho_\Gamma(\tau))=V(\tau)$ gives
$Y'\varrho_\Gamma'=V'<0$, and $Y'<0$ on $(0,r_Y]$; so $\varrho_\Gamma'>0$, and $\kappa'<0$.

(d) The spheres below $\varrho_\Gamma$ are smaller than the hedgehog's.  So by (b) and (c), $Z\ge0$ for $v>v_*(\tau)$ and
$Z\le0$ for $v<v_*(\tau)$, and the integral of $Z$ from $v_*$ to $v$ is non-negative and grows with the distance.

(e) By \eqref{eq:hDh}, $\frac{\dd}{\dd D}(h_K/D)=-(h_K-D\,\partial_Dh_K)/D^2$ is negative before the positive root of
$D^2-D=K$ and positive after it.  Below $\varrho_\Gamma$ the root for $K=\Kb$ is $D_\Gamma$, so
$h_{\Kb}(D)\ge h_{\Kb}(D_\Gamma)\,D/D_\Gamma$ for all $D>0$; and $2\pi R^2\int D\,\dd x=4\pi R^2\Db=4\pi s^2$ by \eqref{eq:flux}.
\end{proof}

\subsection{What the calibration gives, and where it fails}\label{sec:gap}
Let $(R,t)$ be the state of a map of $\cM$ at the level $\tau$.  By Lemma~\ref{lem:cal}, and by the minimisation over
$\nu$ that led to \eqref{eq:Lbound},
\begin{equation}\label{eq:gap}
L-\frac{\dd}{\dd\tau}S_0(\tau,v(\tau))\ \ge\ G+\delta_Z,\qquad G:=2\pi R^2\int_{-1}^1h_{\Kb}(D)\,\dd x-N .
\end{equation}
For a sphere above $\varrho_\Gamma$, $\ G=2\pi R^2\int_{-1}^1\big[h_{\Kb}(D)-h_{\Kb}(\Db)\big]\dd x$, and $\Db$ is the mean of $D$ by
\eqref{eq:flux}.  So $G$ is a \emph{Jensen gap}: it is non-negative if $h_{\Kb}$ is convex on the range of $D$, and it can
be negative if $h_{\Kb}$ is concave there.

\emph{Without squeeze.}  If $t=0$ then $D\equiv\Db$, and $G=0$ above $\varrho_\Gamma$, $G\ge0$ below (Lemma~\ref{lem:Z}(e)).
With $\delta_Z\ge0$ this gives $L\ge\frac{\dd}{\dd\tau}S_0$: round spheres with the hedgehog's labels, of any radii and at
any positions, never do better than the hedgehog.  (The formal statement is Lemma~\ref{lem:t0} with
Proposition~\ref{prop:crit}.)

\emph{With squeeze.}  Along the hedgehog, $\partial_D^2h_K(D_*)$ is positive for $r<r_i$ and negative for $r>r_i$, where
$r_i=1.608\ldots$ for $\mu=1$ and $r_i=1.715\ldots$ for $\mu=0.526$ (Theorem~\ref{P:thm:props}(5)).  So at the outer levels
a small squeeze of the hedgehog's own sphere makes $G$ negative: it \emph{lowers} the energy carried by the level.
Figure~\ref{fig:jensen} shows the size of the effect.  It is small, at most a few per cent of the energy of the level in
the range shown, but it has the wrong sign, and $\delta_Z=0$ on the hedgehog's own sphere.  Hence $S_0$ alone does not
satisfy requirement (1) of the principle.  This is not a defect of the method that a better choice of the field could
remove: on the outer levels a squeezed sphere really is cheaper, level for level.  What saves the hedgehog is that a
squeeze cannot be confined to the outer levels for free.  It has to be built up through the levels, which costs the term
with $\omega^2$ in \eqref{eq:L}, or it has to be present on the inner levels, where it is expensive.  The next step
turns this into an inequality.

\begin{figure}[t]\centering
\includegraphics[width=0.86\textwidth]{fig_jensen.pdf}
\caption{The relative change $G/N$ of the energy of one level sphere of the hedgehog under a squeeze $t$, at four
levels (the level is given by its radius $r$).  At the inner levels a squeeze is expensive.  At the outer levels,
beyond $r_i\approx1.6$ resp.\ $1.7$, it saves energy.  Floating point; an illustration only.  (\float; program
\texttt{paper/figs/make\_figs.py}.)}\label{fig:jensen}
\end{figure}

\section{Step 4: the credit and the static inequality}\label{sec:coord}
\emph{Purpose of this step.}  We add to $S_0$ a term that depends on the squeeze, the \emph{credit}, and we show that the
requirement $L\ge\frac{\dd}{\dd\tau}(S_0+B)$ follows from an inequality $\Psi\ge0$ in which no velocity appears.

\subsection{The credit}
Let $b\ge0$ be a Lipschitz function of the level.  The credit of the state $(R,t)$ at the level $\tau=g(r)$ is
\begin{equation}\label{eq:credit}
B=b(\tau)\,F(m)\,W\Big(\frac Rr\Big),\qquad F(m)=\frac98\,m^2(2-m^2),\qquad W(x)=\frac{x^3}{x^3+x_0^3},\quad x_0=\frac{11}{20},
\end{equation}
where $m=m(t)$ is the dipole \eqref{eq:m}.  The three factors have these roles.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item $F(m)$ measures the squeeze.  It vanishes with its derivative at $t=0$, it is even in $t$, it increases with
$|t|$, and it is bounded by $\frac98$.  The dipole is used, and not the squeeze $t$ itself, because the rate of change of
the dipole can be written as an integral of the thickness and the twist over the sphere (formula \eqref{eq:rate} below).
\item $W(R/r)$ compares the size of the sphere with the size of the hedgehog's sphere of the same level.  It increases
from $0$ for very small spheres to $1$ for very large ones.
\item $b(\tau)$ is the amount of credit at the level $\tau$.  Where $b$ increases, a squeezed state has to pay in; where
$b$ decreases, it may draw on the credit.
\end{itemize}
The function $b$ that is used in the proof is shown in Figure~\ref{fig:credit}.  It is piecewise linear in $\ln r$
between nodes $r_i$, it vanishes on the inner levels, it increases up to $r\approx1.29$, and it decreases from there on.
Its values are a list of numbers in the data files.  They were found by a floating-point design
procedure, which is no part of the proof (Section~\ref{sec:discovery}); what is proved about $b$ is that the static
inequality holds with it.

\begin{figure}[t]\centering
\includegraphics[width=0.62\textwidth]{fig_credit.pdf}
\caption{The credit functions $b$ of the two data files (\texttt{flat/siv/mu1b.dat}, \texttt{mu0526b.dat}), up to the last
level (dots).  The dashed vertical lines are the radii $r_i$ beyond which a squeeze of the hedgehog's own sphere saves
energy.  The credit is built up on the levels where a squeeze is expensive and released where it saves energy.}\label{fig:credit}
\end{figure}

\subsection{States in the coordinates \texorpdfstring{$(r,\varrho,t)$}{(r, rho, t)}, and the inequality}\label{sec:Psi}
A state at a level is a sphere and a squeeze.  We describe it by three numbers:
\[\tau=g(r),\qquad R=\frac{\sin g(r)}{q(\varrho)},\qquad t,\]
so $r$ is the \emph{level radius}, the radius at which the hedgehog has the level $\tau$, and $\varrho$ is the field
radius \eqref{eq:rho} of the sphere.  The hedgehog's own states are $\varrho=r$, $t=0$; we call this set the \emph{path}.
(This description covers the spheres above $\varrho_\Gamma$.  For smaller spheres the field is \eqref{eq:below}, and they
are parametrised by $R$ itself.)  With $s=\sin\tau$ and with $j$, $y$, $D$, $m$ as in \eqref{eq:jy}, \eqref{eq:m}, the
calibration field of Section~\ref{sec:crit} at this state is
\[\Db=q(\varrho)^2,\qquad\Kb=\kappa(\varrho)+2\mu^2(1+\cos g(r)),\qquad N=4\pi R^2\,h_{\Kb}(\Db).\]
Let $x_R=R/r=q(r)/q(\varrho)$, and put
\begin{gather}
\beta=b\,W(x_R)\,F'(m),\qquad B_v=\frac{b\,F(m)\,x_RW'(x_R)}{4\pi R^3},\notag\\
K_{\rm eff}=\Kb-B_v-\frac{\beta}{4\pi R^3}\big[x(j^2-3)-m\big]-\frac{\beta^2}{64\pi^2s^2R^4}\,\frac{1-y^2}{1+D}.\label{eq:Keff}
\end{gather}
$K_{\rm eff}$ is a function on the sphere (it depends on $x$).  The \emph{static inequality} is
\begin{equation}\label{eq:Psi}
\Psi(r,\varrho,t):=\Psi_0+r\,p\,\delta_Z\ \ge0,\qquad
\Psi_0:=r\,p\,\big(\mathrm{SI}-N\big)+b\,F\,x_RW'(x_R)-F\,W\,\frac{\dd b}{\dd\ln r},
\end{equation}
\[\mathrm{SI}-N=2\pi R^2\int_{-1}^1\Big[h_{K_{\rm eff}}(D)-h_{\Kb}(\Db)-h_{\Kb}'(\Db)\,(D-\Db)\Big]\dd x ,\]
together with the requirement $D^2+2D+K_{\rm eff}>0$ on the sphere.  Here $p=g'(r)$, the prime on $h$ is the derivative
with respect to $D$, and $\delta_Z\ge0$ is the defect \eqref{eq:S0}; a formula for it in these coordinates is
Lemma~\ref{lem:dz}.  The term with $h'$ integrates to zero by \eqref{eq:flux}; it is written because it makes the
integrand small of second order in the squeeze, which matters for the computations.

\emph{How to read $\Psi$.}  It has three parts.  The first, $r\,p\,(\mathrm{SI}-N)$, is the Jensen gap of
Section~\ref{sec:gap}, but computed with $K_{\rm eff}$ in place of $\Kb$ on the squeezed sphere; the credit enters here
through $K_{\rm eff}$, so holding credit is not free.  The second, $b\,F\,x_RW'-F\,W\,\dd b/\dd\ln r$, is what the credit releases as
the level advances: it is positive where $b$ decreases.  The third, $r\,p\,\delta_Z\ge0$, is the defect of the calibration;
it vanishes only if the sphere has the size of the hedgehog's.  On the outer levels the first part is negative for
squeezed spheres, and the second part has to make up for it.  At $t=0$ all terms with the credit vanish and
$\Psi=r\,p\,\delta_Z\ge0$.

\subsection{The criterion}
\begin{proposition}[static criterion along a map; \proved]\label{prop:crit}
Let $b\ge0$ be Lipschitz with $b=0$ near $\tau=0$, and let $U\in\cM$ with states $(R(\tau),t(\tau))$,
$v(\tau)=\frac{4\pi}3R(\tau)^3$.
\begin{enumerate}
\item[\rm(a)] At every level at which $b$ is differentiable and $D^2+2D+K_{\rm eff}\ge0$ on the sphere,
\[L-\frac{\dd}{\dd\tau}\big[S_0(\tau,v(\tau))+B\big]\ \ge\ \frac{\Psi}{r\,p}\, ,\]
where for spheres below $\varrho_\Gamma$ the term $\mathrm{SI}-N$ of \eqref{eq:Psi} is read as
$2\pi R^2\int_{-1}^1h_{K_{\rm eff}}(D)\,\dd x-N$ with the field \eqref{eq:below}.
\item[\rm(b)] If the states of $U$ satisfy $D^2+2D+K_{\rm eff}\ge0$ and $\Psi\ge0$ at almost every level below $\tau_1$,
then the energy of $U$ inside the level surface of $\tau_1$ is at least $S_0(\tau_1,v(\tau_1))+B(\tau_1)$.
\item[\rm(c)] If this holds at almost every level of $(0,\pi)$ and $U$ has finite energy, then $E(U)\ge E(H)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) \emph{The rate of change of the credit.}  With $x_R=R/r$ and $\dd r/\dd\tau=1/p$,
\[\frac{\dd B}{\dd\tau}=b'FW+\beta\,m'(t)\,t'+b\,F\,W'(x_R)\Big[\frac{R'}r-\frac{x_R}{r\,p}\Big],\qquad\beta=b\,W\,F'(m).\]
\emph{The velocities as integrals over the sphere.}  We have $R'=\frac12\int_{-1}^1\nu\,\dd x$, and
\begin{equation}\label{eq:rate}
m'(t)\,t'=2\pi R^2\int_{-1}^1\Big\{\frac{x\,(j^2-3)-m}{4\pi R^3}\,\nu+\frac{j\sqrt{1-x^2}}{4\pi R^2s}\,\omega\Big\}\dd x .
\end{equation}
To see this, recall $\int j^2\dd x=2$ and $\int x\,j^2\dd x=2m$, and note $\int(1-x^2)\,j^2\dd x=2m'(t)$: indeed
$(1-x^2)j^2=1-y^2=-\partial_ty$, and the mean of $y$ is $-m$ by \eqref{eq:m}.  With $\nu=R'+c'x$ the first term of
\eqref{eq:rate} is $\frac{c'}{2R}\big(\int x^2j^2\dd x-2\big)=-c'm'(t)/R$ (the part with $R'$ drops out), and with the
definition of $\omega$ the second term is $(t'+c'/R)\,m'(t)$.  Likewise, with $B_v$ as in \eqref{eq:Keff},
$b\,F\,W'(x_R)\,R'/r=2\pi R^2\int B_v\,\nu\,\dd x$.

\emph{Subtraction.}  Subtract $\dd B/\dd\tau$ from the identity of Lemma~\ref{lem:cal}:
\begin{multline*}L-\frac{\dd}{\dd\tau}\big(S_0+B\big)=2\pi R^2\int_{-1}^1\Big[\frac{1+2D}\nu+\Big(2D+D^2+\Kb-B_v-\beta\,\frac{x(j^2-3)-m}{4\pi R^3}\Big)\nu\\
+(1+D)\frac{\omega^2}\nu-\beta\,\frac{j\sqrt{1-x^2}}{4\pi R^2s}\,\omega\Big]\dd x-N+\delta_Z-b'FW+\frac{b\,F\,x_RW'(x_R)}{r\,p}.\end{multline*}
\emph{Elimination of the velocities.}  For fixed $\nu>0$ the two terms with $\omega$ are a quadratic polynomial in $\omega$,
which is at least $-\beta^2j^2(1-x^2)\,\nu/(64\pi^2R^4s^2(1+D))$; and $j^2(1-x^2)=1-y^2$.  So the integrand is at least
$(1+2D)/\nu+(2D+D^2+K_{\rm eff})\,\nu$, and this is at least $h_{K_{\rm eff}}(D)$ by the minimisation over $\nu$ of
Section~\ref{sec:crit}.  The result is $\Psi/(r\,p)$: use $b'=\dd b/\dd\tau=(r\,p)^{-1}\dd b/\dd\ln r$, and above
$\varrho_\Gamma$, $N=2\pi R^2\int h_{\Kb}(\Db)\,\dd x$ and \eqref{eq:flux}.

(b) $S_0$ is $C^1$ and $B$ is Lipschitz along the map.  Integrate (a) over $(\tau_0,\tau_1)$ and let $\tau_0\to0$.  Then
$E_*(\tau_0)\to0$, $B=0$ near $0$, and $\big|\int_{v_*}^{v}\bar\kappa\big|\le\kappa(0^+)\max(v,v_*)\to0$ because $R(\tau_0)\to0$; so
$S_0+B\to0$.

(c) Let $\tau_1\to\pi$ in (b).  Then $E_*(\tau_1)\to E(H)$ and $B(\tau_1)\ge0$, so it remains to show that the positive part of
$\int_{v_*(\tau)}^{v(\tau)}\bar\kappa\,\dd v'$ tends to $0$.  For $v'\ge v_*(\tau)$ we have $\bar\kappa(\tau,v')=\kappa(\varrho')$ with
$\varrho'\ge r$, and $\kappa$ decreases; so the integral is at most $\kappa(r)\,v(\tau)$.  In the far field
$\kappa\le K\le(1+2D_*)p^2$ and $p\le(m_{\rm lin}+\delta_N)f$ (fact (iv) of Section~\ref{sec:prof}), hence
$\kappa(r)\le C\sin^2\tau$ for $\tau$ near $\pi$, and it suffices to show $\sin^2\tau\;v(\tau)\to0$.

Now $E(U)\ge\int V(\theta)\,\dd x$ and $V(\tau)=2\mu^2(1+\cos\tau)\ge\frac{4\mu^2}{\pi^2}(\pi-\tau)^2$.  The region $\{\theta\le\tau\}$ has the
volume $v(\tau)$, and $V\ge V(\tau)$ there, so $(\pi-\tau)^2v(\tau)\le C_0:=\pi^2E(U)/(4\mu^2)$.  Suppose
$(\pi-\tau_k)^2v(\tau_k)\ge c>0$ along a sequence $\tau_k\to\pi$.  For each $k$ choose an index $j>k$ with
$(\pi-\tau_j)^2\le c\,(\pi-\tau_k)^2/(2C_0)$.  The shell between the levels $\tau_k$ and $\tau_j$ has the volume
$v(\tau_j)-v(\tau_k)\ge c/(\pi-\tau_j)^2-C_0/(\pi-\tau_k)^2\ge c/(2(\pi-\tau_j)^2)$, and $V\ge\frac{4\mu^2}{\pi^2}(\pi-\tau_j)^2$ on it; so it carries
at least the energy $2\mu^2c/\pi^2$.  Infinitely many disjoint such shells contradict $E(U)<\infty$.  Hence
$(\pi-\tau)^2v(\tau)\to0$, and $\sin^2\tau\le(\pi-\tau)^2$.
\end{proof}
\noindent In (a) the functions $\nu>0$ and $\omega$ on the sphere were treated as arbitrary, although for a map of $\cM$ they
have only three parameters.  This loses something, and it is what makes the inequality \emph{static}: no velocity is
left in it, so that it can be checked state by state.

\begin{lemma}[states without squeeze; \proved]\label{lem:t0}
Let $\mu=1$ or $\mu=0.526$ and let $b\ge0$ be any Lipschitz function of the level.  At every level $\tau\in(0,\pi)$ at which
$b$ is differentiable, and for every sphere radius, the state with $t=0$ satisfies $K_{\rm eff}=\Kb>0$ and $\Psi\ge0$.
\end{lemma}
\begin{proof}
For $t=0$ we have $m=0$ and $F(m)=F'(m)=0$, so the credit drops out of $K_{\rm eff}$ and of $\Psi_0$, whatever $b$ is.
Further $D=\Db$, and $\Psi=r\,p\,(\mathrm{SI}-N+\delta_Z)$ with $\mathrm{SI}-N=0$ for spheres above $\varrho_\Gamma$ and
$\mathrm{SI}-N\ge0$ below (Lemma~\ref{lem:Z}(e)); and $\delta_Z\ge0$ by Lemma~\ref{lem:Z}(d).
\end{proof}

\section{Step 5: the static inequality at every state up to the last level}\label{sec:allstates}
\emph{Purpose of this step.}  Proposition~\ref{prop:crit} has reduced the theorem to an inequality for an explicit
function of three real variables.  This section explains how the inequality is verified on the whole, unbounded set of
states.  The formal statements and all proofs are in Part~II.

\subsection{What is verified}
Let $(\mu,r_*)=(1,\ r_{105}=9.5283\ldots)$ or $(0.526,\ r_{100}=7.4206\ldots)$, and let $b$ be the credit function of the
data file for this mass (Theorems \ref{thm:block} and \ref{thm:two} say precisely which function this is).  Then:
\begin{quote}
\emph{At every level $0<r\le r_*$, for every sphere radius $R>0$ and every squeeze $t\in\mathbb R$:
$\ D^2+2D+K_{\rm eff}>0$ on the sphere, and $\Psi\ge0$.}
\end{quote}
This is Theorem~\ref{thm:all} for $\mu=1$ and Theorem~\ref{thm:twoall} for $\mu=0.526$ (both \certified).  With
Proposition~\ref{prop:crit}(b) it gives: for every $U\in\cM$, the energy of $U$ inside the level surface of $\tau_*=g(r_*)$ is
at least $S_0+B$ at that level.

The set of states is unbounded in three directions (large squeezes, large spheres, small spheres), it includes the limit
$r\to0$, and $\Psi$ vanishes on the path.  So no single method can cover it.  The verification is a patchwork of six
tools; Figure~\ref{fig:regions} shows the regions of one level, and Table~\ref{tab:cover} shows the complete cover.

\begin{figure}[ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\footnotesize]
\fill[gray!18] (0,0) rectangle (3,4.3);
\fill[blue!9] (3,0) rectangle (8.6,2.6);
\fill[orange!20] (3,2.6) rectangle (8.6,4.3);
\fill[green!13] (8.6,0) rectangle (11.8,4.3);
\fill[blue!28] (5.2,0) rectangle (6.4,1.15);
\draw[densely dashed] (5.2,0) -- (5.2,1.15) -- (6.4,1.15) -- (6.4,0);
\draw (3,0) -- (3,4.3); \draw (8.6,0) -- (8.6,4.3); \draw (3,2.6) -- (8.6,2.6);
\draw[->] (0,0) -- (12.2,0) node[right] {$\varrho$};
\draw[->] (0,0) -- (0,4.7) node[above] {$t$};
\fill (5.8,0) circle (2pt);
\node[below] at (5.8,-0.02) {$\varrho=r$};
\node[below] at (3,-0.02) {$0.25$}; \node[below] at (8.6,-0.02) {$6$};
\node[left] at (0,2.6) {$3$}; \node[left] at (0,0) {$0$};
\draw (-0.06,2.6) -- (0.06,2.6);
\node[align=center] at (1.5,2.2) {small spheres\\ Lemmas \ref{lem:small}, \ref{lem:small2}\\ (all $t$)};
\node[align=center] at (5.8,3.45) {large squeezes: Lemma \ref{lem:tail}};
\node[align=center] at (10.2,2.2) {large spheres\\ Lemma \ref{lem:big}\\ (all $t$)};
\node[align=center] at (4.1,1.45) {cells,\\ stage 0};
\node[align=center] at (7.5,1.45) {cells,\\ stage 0};
\node[align=center] at (5.8,0.55) {stage 1};
\end{tikzpicture}
\caption{The states of one level with credit (schematic, for $\mu=1$; not to scale) and the tool that proves $\Psi\ge0$ in
each region.  The dot is the hedgehog's own state, where $\Psi$ vanishes together with its first derivatives.  Negative
squeezes are covered by the symmetry $t\mapsto-t$.}\label{fig:regions}
\end{figure}

\subsection{The six tools}
\paragraph{0. Symmetry.}  $\Psi_0$ is even in $t$ (Lemma~\ref{lem:w}), and $\delta_Z$ does not depend on $t$.  So only
$t\ge0$ has to be treated.

\paragraph{1. Levels without credit: a supporting tangent} (Lemma~\ref{lem:supp}).  Where $b=0$ near the level, the
inequality is $\mathrm{SI}-N+\delta_Z\ge0$ with $K_{\rm eff}=\Kb$.  If the graph of $h_{\Kb}$ lies above its tangent at $\Db$ on all
of $[0,\infty)$, then the integrand of $\mathrm{SI}-N$ is non-negative for \emph{every} squeeze, and nothing has to be
computed in $t$.  Lemma~\ref{lem:supp} gives two explicit conditions (i), (ii) on the pair $(\Kb,\Db)$ for this.  They
hold for small field radii, where $h$ is convex enough, and they are verified by interval arithmetic on boxes in two
variables.  For spheres below $\varrho_\Gamma$ even less is needed: there the integrand is non-negative by the choice of the
field (Remark~\ref{rem:region2}).

\paragraph{2. Large squeezes} (Lemma~\ref{lem:tail}).  For $t\ge T$ the flux is concentrated near the north pole, and the
integral $\mathrm{SI}$ can be bounded below by an explicit expression without any integral: the integrand is at least
$\max(2\sqrt{K_{\rm low}},\,2\sqrt2\,D^{3/2})$ for an explicit number $K_{\rm low}$.  The resulting bound for $\Psi_0$ is
uniform in $t\ge T$, and it is evaluated in interval arithmetic on boxes in $(r,\varrho)$.  In the far field its first
form says that the credit covers the cost of concentrating the whole flux in one point of the sphere.

\paragraph{3. Large spheres} (Lemma~\ref{lem:big}).  For $\varrho\ge\varrho_1$ the defect $\delta_Z$ is so large that it
dominates everything else, uniformly in the squeeze: a sphere that is much too large for its level is expensive, whatever
its labels do.  The lemma bounds $\Psi$ below by $r\,p\,[\delta_Z(r,\varrho_1)-4\pi M/\sqrt{K_L}]$ minus a term with the slope of
$b$, with explicit $M$ and $K_L$.

\paragraph{4. Small spheres} (Lemmas \ref{lem:small} and \ref{lem:small2}).  The same idea at the other end: for
$\varrho\le\varrho_+=0.25$, and for all still smaller spheres, the defect dominates the credit terms.  Here one uses that the
credit of a small sphere is small, because of the factor $W(R/r)$, and the supporting tangent of tool 1.

\paragraph{5. The bulk: interval arithmetic on cells} (Lemma~\ref{lem:cell}).  What remains is a compact set of states:
$\varrho$ in a bounded interval away from $0$, and $0\le t\le T$.  It is divided into cells
$[r]\times[\varrho]\times[t_a,t_b]$, and on each cell the program proves $\Psi\ge0$ for all points of the cell, in one of
two ways.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item \emph{Stage 0.}  The function $\Psi_0$ is evaluated with the cell itself as argument, in interval arithmetic,
which gives a lower bound valid on the whole cell; a lower bound of $r\,p\,\delta_Z$ on the cell is added.  If the sum is
non-negative, the cell is verified.  Away from the path this works, because $\delta_Z$ is large there.
\item \emph{Stage 1.}  Near the path a plain interval evaluation cannot work, however small the cell: on the path,
$\Psi$ and its first derivatives vanish, so the true values are small of second order, and any enclosure of a long formula
on a cell of positive width contains negative numbers.  Here the program uses the structure of the zero.  For cells that
touch $t=0$, it uses $\Psi_0=\partial_t\Psi_0=0$ at $t=0$, so that $\Psi_0\ge\frac12t^2\min\partial_t^2\Psi_0$, and bounds the second derivative
from below.  For cells with $t_a>0$ it expands $\Psi_0$ around the centre of the cell in a Taylor polynomial whose
coefficients are evaluated exactly (with intervals of width zero up to rounding), and only the remainders are bounded on
the cell.
\end{itemize}
A cell that cannot be verified is bisected, and a run counts as verified only if every start cell is exhausted by
verified cells.  The integral over the sphere is computed with a substitution that makes the integrand analytic in the
squeeze, including $t=0$ (Lemma~\ref{lem:w}), and with a quadrature rule with a rigorous remainder
(Lemma~\ref{lem:quad}).

\paragraph{6. The centre.}  As $r\to0$ the level spheres shrink to a point, and the cells would have to become
infinitely small.  For the levels $r\le r_5=0.0642$ the inequality is divided by $\sin^2\tau$; the result depends on the
level only through $\cos\tau$, and one cell in the variable $\cos\tau$ covers all these levels at once (proof of
Theorem~\ref{thm:all}).

\begin{table}[t]\centering\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{33mm}p{35mm}p{20mm}p{56mm}}\toprule
levels&spheres&squeezes&tool\\\midrule
\multicolumn{4}{l}{\emph{$\mu=1$}}\\
$0<r\le r_{55}$ (no credit)&below $\varrho_\Gamma$&all&Remark \ref{rem:region2}\\
&$\varrho\le0.8$, above $\varrho_\Gamma$&all&supporting tangent (tool 1)\\
&$0.8\le\varrho\le9.9$&$t\le3$\ /\ $t\ge3$&cells (tool 5)\ /\ large squeeze (tool 2)\\
&$\varrho\ge9.9$&all&large spheres (tool 3)\\
$r_{55}\le r\le r_{105}$ (credit)&$\varrho\le0.25$, and all smaller&all&small spheres (tool 4)\\
&$0.25\le\varrho\le6$&$t\le T$\ /\ $t\ge T$&cells\ /\ large squeeze; $T=3$ or $3.75$\\
&$\varrho\ge6$&all&large spheres; from $r_{88}$ on: cells and large squeeze for $6\le\varrho\le9.9$, large
spheres beyond\\\midrule
\multicolumn{4}{l}{\emph{$\mu=0.526$}}\\
$0<r\le r_{52}$ (no credit)&below $\varrho_\Gamma$&all&Remark \ref{rem:region2}\\
&$\varrho\le1.1$, above $\varrho_\Gamma$&all&supporting tangent\\
&$1.1\le\varrho\le15.9$&$t\le3$\ /\ $t\ge3$&cells\ /\ large squeeze\\
&$\varrho\ge15.9$&all&large spheres\\
$r_{52}\le r\le r_{100}$ (credit)&$\varrho\le0.25$, and all smaller&all&small spheres\\
&$0.25\le\varrho\le10$&$t\le T$\ /\ $t\ge T$&cells\ /\ large squeeze; $T=3$, $3.75$ or $4$\\
&$\varrho\ge10$&all&large spheres\\\bottomrule
\end{tabular}
\caption{The cover of all states of all levels up to the last one.  Here $r_{55}=0.7821$, $r_{105}=9.5283$,
$r_{52}=0.6731$, $r_{100}=7.4206$.  The levels $0<r\le r_5$ are treated as one cell (tool 6).  The precise statements are
Theorems \ref{thm:all}, \ref{thm:two}, \ref{thm:twoall}, and the logs that belong to each line are listed in
Section~\ref{sec:status}.}\label{tab:cover}
\end{table}

\subsection{Sizes}
For $\mu=1$ the bulk consists of \nstart\ start cells; \nzero\ cells were verified by stage 0 and \none\ by stage 1, and
the large-squeeze lemma was evaluated on \tailboxes\ boxes.  For $\mu=0.526$ the numbers are \nzerotwo\ cells by stage 0,
\nonetwo\ by stage 1, and $56984$ boxes.  Stage 0 settles everything away from the path at a cost of about two
milliseconds per cell.  The stage-1 cells near the path are about $2\,\%$ wide in $r$ and $\varrho$ and $0.1$ to $0.15$ long
in $t$.  Their size is limited by the interval enclosures of the second derivatives, which are far wider than the true
ranges; this is the price of evaluating a long formula on intervals, and it is paid only in the remainder terms.  The
complete verification took about four and a half hours on two processor cores when it was first run, and about
twenty minutes on sixteen cores when it was repeated on a second system (Section~\ref{sec:replay}).

\section{Step 6: the far field, and the proof of Theorem \ref{thm:E1}}\label{sec:far}
\emph{Purpose of this step.}  The calibration is stopped at a last level $\tau_*$.  Step 5 bounds the energy inside the
level surface of $\tau_*$ from below.  Here we bound the energy outside, whatever the map does there, and add the two
bounds.

\subsection{Notation, and what has to be shown}
The following notation is used in this section and in Section~\ref{sec:fartech}.  Let $\lambda_0(z)=z+1$,
$\lambda_1(z)=z+1+\frac1{1+z}$ and $m_{\rm lin}(r)=\mu\big[1-\frac1{\mu r+1}+\frac2{\mu r}\big]$, so that $r\,m_{\rm lin}(r)=\lambda_1(\mu r)$.  For a sphere
of radius $R$ at a level $\tau$, with $s=\sin\tau$, let
\[Y(R)=4\pi s^2R\,\lambda_1(\mu R),\qquad S(R)=\frac{4\pi s^2R}{1+\mu R} .\]
We shall see that $Y$ is the Yukawa energy of the unsqueezed boundary values and that $S$ bounds what a squeeze can save;
both increase with $R$.  $E_\Omega$ denotes the Skyrme energy on a domain $\Omega$.

\emph{The last level.}  Let $(\mu,r_*)=(1,r_{105})$ or $(0.526,r_{100})$, $\tau_*=g(r_*)$, $s=\sin\tau_*$, $f_*=\pi-\tau_*$, and let
$b_*=b(r_*)$ be the value of the credit function at this node.  The numbers are in Table~\ref{tab:far}; in particular
$f_*\le1.52\cdot10^{-5}$ for $\mu=1$ and $f_*\le3.44\cdot10^{-3}$ for $\mu=0.526$, so beyond the last level the hedgehog is very
close to the vacuum.  For a sphere of radius $R$ at the level $\tau_*$, $v=\frac{4\pi}3R^3$, put
\begin{equation}\label{eq:Cal}
\begin{gathered}
\mathrm{Cal}(R)=E(H)-S_0(\tau_*,v)=\big[E(H)-E_*(\tau_*)\big]+\int_{v_*(\tau_*)}^{v}\bar\kappa(\tau_*,v')\,\dd v',\\
B_*(R)=\tfrac98\,b_*\,W(R/r_*) .
\end{gathered}
\end{equation}
The bracket is the energy of $H$ outside the ball of radius $r_*$.  Both $\mathrm{Cal}$ and $B_*$ increase with $R$, because
$\bar\kappa>0$.

\emph{The claim.}  Let $U\in\cM$ have finite energy and the state $(R,t)$ at the level $\tau_*$, let $m=m(t)$ be its dipole,
and let $\Omega$ be the outside of its level surface of $\tau_*$.  By Step 5 and Proposition~\ref{prop:crit}(b) the energy
of $U$ inside is at least $S_0(\tau_*,v)+b_*F(m)\,W(R/r_*)$, and $F(m)\ge\frac98m^2$ because $m^2\le1$.  So the inside
contributes at least $S_0(\tau_*,v)+B_*(R)\,m^2$, and Theorem~\ref{thm:E1} follows if
\begin{equation}\label{eq:out}
E_\Omega(U)\ \ge\ \mathrm{Cal}(R)-B_*(R)\,m^2 ,
\end{equation}
because then $E(U)\ge S_0(\tau_*,v)+\mathrm{Cal}(R)=E(H)$.  In words: $\mathrm{Cal}(R)$ is what the calibration still expects
from the outside; a squeezed boundary can make the outside cheaper; and the credit that the squeezed state holds at the
last level has to pay for the difference.

\subsection{The Yukawa bound}
\begin{lemma}[exterior bound; \proved]\label{lem:ext}
Let $\mu>0$, let $\Omega$ be the exterior of a ball of radius $R$, and let $U:\overline\Omega\to S^3$ have finite energy on
$\Omega$ and the boundary values $U=(-\cos\tau,\ \sin\tau\,n)$ on $\partial\Omega$, where $0<\tau<\pi$ and $n$ are the labels of
Definition~\ref{def:M} with squeeze $t$ (polar angle measured at the centre of the ball).  Then
\[E_\Omega(U)\ \ge\ Y(R)-S(R)\,m^2\ \ge\ 4\pi s^2R\,(\mu R+1).\]
More precisely, the minimum $Q_{\min}(t)$ of $\int_\Omega|\nabla\psi|^2+\mu^2|\psi|^2$ over all fields $\psi:\Omega\to\mathbb R^3$ with the
boundary values $s\,n$ satisfies $E_\Omega(U)\ge Q_{\min}(t)\ge Q_{\min}(0)-S(R)\,m^2$ and $Q_{\min}(0)=Y(R)$.
\end{lemma}
\begin{proof}
\emph{A quadratic lower bound.}  Let $\psi=(U_1,U_2,U_3)$.  Then $|\dd U|^2\ge|\nabla\psi|^2$, and
$2\mu^2(1-U_0)\ge\mu^2|\psi|^2$ because $|\psi|^2=1-U_0^2=(1-U_0)(1+U_0)\le2(1-U_0)$; the Skyrme term is non-negative.  So
$E_\Omega(U)\ge\int_\Omega|\nabla\psi|^2+\mu^2|\psi|^2\ge Q_{\min}(t)$.

\emph{The minimum by harmonics.}  The minimiser solves $\Delta\psi=\mu^2\psi$ in $\Omega$ and decays at infinity.  Expand the
components of $n$ in spherical harmonics.  The part of degree $\ell$ is continued into $\Omega$ by the factor
$k_\ell(\mu|x|)/k_\ell(\mu R)$, where $k_\ell$ is the decaying solution of $z^2k''+2zk'=(z^2+\ell(\ell+1))\,k$.  Integrating by parts,
\[Q_{\min}(t)=-\int_{\partial\Omega}\psi\cdot\partial_r\psi\,\dd A=s^2R\sum_\ell\lambda_\ell(\mu R)\,c_\ell,\qquad c_\ell=\|P_\ell n\|^2_{L^2(S^2)},\quad\lambda_\ell(z)=-\frac{z\,k_\ell'(z)}{k_\ell(z)},\]
and $\sum_\ell c_\ell=4\pi$.  For $\ell=0,1$ one has $k_0=e^{-z}/z$ and $k_1=e^{-z}(z+1)/z^2$, which gives the functions
$\lambda_0$, $\lambda_1$ defined above.

\emph{$\lambda_\ell$ increases with $\ell$.}  From the equation of $k_\ell$, $z\lambda_\ell'=\lambda_\ell^2-\lambda_\ell-z^2-\ell(\ell+1)$.  So the difference
$d=\lambda_{\ell+1}-\lambda_\ell$ satisfies $zd'=d\,(\lambda_{\ell+1}+\lambda_\ell-1)-2(\ell+1)$, and $d'<0$ at every zero of $d$.  But $d\to1$ for $z\to0$
and $d=(\ell+1)/z+O(z^{-2})>0$ for $z\to\infty$.  If $d$ had a zero, it would be negative just after its largest zero and
could not become positive again.  Hence $d>0$.

\emph{The part of degree $0$.}  The components $n_1,n_2$ are proportional to $\cos\varphi$, $\sin\varphi$ and have no part with
$\ell=0$.  The component $n_3$ is the label cosine $y$, and its mean over the sphere is $-m$ by \eqref{eq:m}.  So
$c_0=4\pi m^2$, and since $\lambda_\ell\ge\lambda_1$ for $\ell\ge1$,
\[\sum_\ell\lambda_\ell c_\ell\ \ge\ \lambda_0c_0+\lambda_1(4\pi-c_0)=4\pi\lambda_1-4\pi m^2(\lambda_1-\lambda_0),\qquad\lambda_1-\lambda_0=\frac1{1+\mu R}.\]
This is $Q_{\min}(t)\ge Y(R)-S(R)\,m^2$.  For $t=0$ the labels are purely of degree $1$, so $Q_{\min}(0)=Y(R)$.  The last
inequality of the lemma is $m^2<1$.
\end{proof}
\noindent So a squeeze can lower the exterior energy only through the mean of the labels, by at most $S(R)\,m^2$.

\subsection{Near the hedgehog's own sphere: comparison with an exact solution}
The Yukawa bound cannot prove \eqref{eq:out} for spheres near the hedgehog's own.  Indeed $\mathrm{Cal}(r_*)$ is the energy
of $H$ outside $r_*$, which is at least $Y(r_*)$ by Lemma~\ref{lem:ext} with $t=0$; so the bound $Y-S\,m^2$ lies
\emph{below} $\mathrm{Cal}$ there, and the margin that is needed is of the relative order $s^2$.  For these spheres the
energy is compared with that of an exact solution.  The two lemmas are stated and proved in Section~\ref{sec:fartech}:
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item Lemma~\ref{lem:rad}: for $R\ge1/\mu$ and small $f_0>0$ the profile equation \eqref{eq:ode} has a solution $f$ on
$[R,\infty)$ with $f(R)=f_0$ that decays to $0$, with $-f'/f$ within an explicit band around $m_{\rm lin}$.
\item Lemma~\ref{lem:cmp}: let $\Phi$ be the radial map built from this solution on the exterior $\Omega$ of the ball of
radius $R$.  Then for every $U$ on $\Omega$ with the boundary values of squeeze $t$,
\[E_\Omega(U)\ \ge\ E_\Omega(\Phi)-(1+\varepsilon)\,S(R)\,m^2 ,\]
with an explicit small number $\varepsilon$.  Nothing is assumed about the size of $U-\Phi$.  The error is proportional to
$m^2$ because the expansion is made around an exact solution of the field equations, so that the first-order term
reduces to a boundary term.
\end{itemize}

\subsection{Five numerical facts}
Proposition~\ref{prop:far} (\certified) provides, for each mass, radii $\varrho_s\le\varrho_m<r_*<\varrho_b$ and the following
facts about explicit functions of one variable.  Spheres are parametrised by the field radius, $R(\varrho)=s/q(\varrho)$.
\begin{enumerate}[label=(F\arabic*),leftmargin=*,itemsep=1pt,topsep=3pt]
\item an upper bound $\bar E$ for the energy $E(H)-E_*(\tau_*)$ of $H$ outside $r_*$;
\item $\mathrm{Cal}(R(\varrho_s))\le0$;
\item $Y(R)-\mathrm{Cal}(R)\ge\max\{0,\,S(R)-B_*(R)\}$ for $\varrho_s\le\varrho\le\varrho_m$;
\item the hypotheses of Lemmas \ref{lem:rad} and \ref{lem:cmp} hold for $f_0=f_*$ and all $R\ge R(\varrho_m)$, with
$\varepsilon\le\bar\varepsilon$ on $[\varrho_m,\varrho_b]$, and $B_*(R)\ge(1+\bar\varepsilon)\,S(R)$ for $\varrho_m\le\varrho\le\varrho_b$;
\item $\mathrm{Cal}(R)\le4\pi s^2R\,(\mu R+1)$ for all $R\ge R(\varrho_b)$.
\end{enumerate}

\subsection{Proof of Theorem \ref{thm:E1}}
Let $U\in\cM$ have finite energy, let $(R,t)$ be its state at the level $\tau_*$, $m$ the dipole, $v=\frac{4\pi}3R^3$, and let
$\Omega$ be the outside of the level surface of $\tau_*$.  After a translation this sphere is centred at the origin, and
after a reflection $t\ge0$.  By Theorem~\ref{thm:all} (for $\mu=0.526$: Theorem~\ref{thm:twoall}) the states of $U$ at the
levels below $\tau_*$ satisfy the hypotheses of Proposition~\ref{prop:crit}(b).  As explained above, it remains to show
\eqref{eq:out}.  On $\partial\Omega$, $U=(-\cos\tau_*,\sin\tau_*\,n)$ with the labels of squeeze $t$.  There are four cases, according
to the size of the sphere.

\emph{Small spheres}, $R\le R(\varrho_s)$.  Then $\mathrm{Cal}(R)\le0\le E_\Omega(U)$ by (F2), because $\mathrm{Cal}$ increases.

\emph{Spheres with $\varrho_s\le\varrho\le\varrho_m$.}  By Lemma~\ref{lem:ext} and (F3),
\[E_\Omega(U)\ \ge\ Y(R)-S(R)\,m^2\ \ge\ \mathrm{Cal}(R)+\max\{0,\,S(R)-B_*(R)\}-S(R)\,m^2\ \ge\ \mathrm{Cal}(R)-B_*(R)\,m^2 ;\]
the last step uses $0\le m^2<1$ (if $S>B_*$, the difference of the two sides is $(S-B_*)(1-m^2)\ge0$).

\emph{Spheres with $\varrho_m\le\varrho\le\varrho_b$.}  Let $f$ be the solution of Lemma~\ref{lem:rad} with $f_0=f_*$ and $\Phi$ the map
of Lemma~\ref{lem:cmp}.  We claim $E_\Omega(\Phi)\ge\mathrm{Cal}(R)$.  Indeed, continued inside by any map of $\cM$ with $c=0$,
$t=0$, the map $\Phi$ is the outer part of a map of $\cM$ whose level surfaces beyond $\tau_*$ are concentric spheres
without squeeze, of radius $R$ at $\tau_*$.  For these states $\Psi\ge0$ with $b=0$ (Lemma~\ref{lem:t0}), so by
Proposition~\ref{prop:crit}(a), integrated from $\tau_*$ to $\tau_1$, the energy of $\Phi$ between these levels is at least
$S_0(\tau_1,v_\Phi(\tau_1))-S_0(\tau_*,v)$.  For $\tau_1\to\pi$ the lower limit of $S_0(\tau_1,v_\Phi(\tau_1))$ is at least $E(H)$, as in
the proof of Proposition~\ref{prop:crit}(c), because $\Phi$ has finite energy.  This proves the claim.  By
Lemma~\ref{lem:cmp} and (F4),
\[E_\Omega(U)\ \ge\ \mathrm{Cal}(R)-(1+\bar\varepsilon)\,S(R)\,m^2\ \ge\ \mathrm{Cal}(R)-B_*(R)\,m^2 .\]

\emph{Large spheres}, $R\ge R(\varrho_b)$.  By Lemma~\ref{lem:ext} and (F5), $E_\Omega(U)\ge4\pi s^2R\,(\mu R+1)\ge\mathrm{Cal}(R)$.

This proves \eqref{eq:out} and the theorem.\qed

\begin{remark}\label{rem:E1}
(a) Outside the level surface of $\tau_*$ only the boundary values of $U$ and the finiteness of $E_\Omega(U)$ were used.  So
the theorem holds for every finite-energy map that has the structure of $\cM$ on the levels below $\tau_*$ and is an
arbitrary map with values in $S^3$ outside.

(b) If $t(\tau)=0$ for all $\tau\ge\tau_*$, the inequality follows from Steps 1 to 5 alone, without the far field: continue
$b$ beyond $r_*$ by any non-negative Lipschitz function; at the levels below $\tau_*$ the hypotheses of
Proposition~\ref{prop:crit} hold by Theorems \ref{thm:all} and \ref{thm:twoall}; at the levels $\tau\ge\tau_*$ the squeeze is
$0$ and Lemma~\ref{lem:t0} applies; then use Proposition~\ref{prop:crit}(c).
\end{remark}

\paragraph{Sizes.}  At $R=r_*$ the squeeze can lower the outside energy by at most $S(r_*)\,m^2=11.4\,s^2m^2$ for $\mu=1$ and
$19.0\,s^2m^2$ for $\mu=0.526$, and the credit at the last level is at least $B_*(r_*)\,m^2=48.9\,s^2m^2$ resp.\ $32.7\,s^2m^2$.
Over the range of (F4) the ratio $B_*/((1+\bar\varepsilon)S)$ is at least $1.65$ resp.\ $1.20$; it is smallest at the smallest
sphere.  For $\mu=0.526$ the credit of the last level does not cover $S$ at spheres much smaller than $R(\varrho_m)$; there the
difference $Y-\mathrm{Cal}$ is already large, which is (F3).  The bound $S\,m^2$ is crude: for small squeezes the part of
degree $2$ of the squeezed labels costs most of what the part of degree $0$ saves.

\section{The computer-assisted steps: what is certified, and how}\label{sec:computer}
\emph{Purpose of this section.}  The proof uses a computer in three places: for the profile, for the static inequality,
and for five numbers of the far field.  This section states what the computer establishes in each place, how the
statement is guaranteed in spite of rounding errors, why the finitely many computations cover a continuum of states, and
what was only \emph{found} with the help of a computer and is no part of the proof.

\subsection{Interval arithmetic}
All certified statements are inequalities between explicit functions.  They are verified with interval arithmetic: every
number is replaced by an interval that contains it, and every operation returns an interval that contains all possible
results.  If the final interval lies on the right side of zero, the inequality is proved for all arguments in the input
intervals.  Rounding errors cannot spoil this, because each computed end point is moved outwards.  Two independent
implementations are used.
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item \emph{The profile} (Part~III).  Decimal interval arithmetic with $50$ digits and directed rounding (the
\texttt{decimal} module of Python), interval Taylor series of order $24$.  Programs: \texttt{flat/cert\_lohner.py} with
\texttt{flat/cert\_massive.py}, \texttt{flat/cert\_props.py} and the interval layer \texttt{sphere/cert\_profile2.py}.
\item \emph{The static inequality and the far field} (Part~II).  Double precision.  Each of $+,-,\times,/,\sqrt{\ }$ is
computed in rounding to nearest and the end point is then moved outwards by at least one unit in the last place.  No
function of a numerical library is used: $\exp$, $\sin$, $\cos$, $\ln$ are Taylor polynomials in interval arithmetic with
explicit bounds for the tails.  A division by an interval that contains $0$, a square root of an interval that is not
positive, or an overflow aborts the evaluation of the cell, which then counts as not verified.  Programs:
\texttt{flat/siv/si\_verify.cpp} with the interval library \texttt{flat/siv/siv\_num.hpp} (Section~\ref{sec:impl}).
\end{itemize}
The two are connected by one data file for each mass, \texttt{mu1b.dat} and \texttt{mu0526b.dat} in the folder
\texttt{flat/siv/}.  Such a file contains the polynomial enclosures of the profile, with the interval ends rounded outwards to double precision numbers
(program \texttt{flat/siv/export\_models.py}), and the nodes and values of the credit function $b$.

\subsection{The certified statements}
Table~\ref{tab:cert} lists every statement of the proof that rests on a computation.  Each line names the mathematical
statement, the place in this paper where it is formulated, the mode of the program, and the logs.  Every log begins with
the command line that produced it and ends with the word \texttt{VERIFIED}.

\begin{table}[t]\centering\footnotesize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lp{33mm}p{47mm}ll}\toprule
&statement&what is checked&mode&logs\\\midrule
C1&Theorems \ref{P:thm}, \ref{P:thm:props}&existence of the profile, enclosures, energy, sign conditions&(\texttt{cert\_lohner.py})&\texttt{flat/logs\_lohner\_*.log}\\
C2&Theorems \ref{thm:block}, \ref{thm:all}--\ref{thm:twoall}&$\Psi\ge0$ and $D^2+2D+K_{\rm eff}>0$ on all cells of compact blocks of states&\texttt{run}&\texttt{A*}, \texttt{B*}, \texttt{C*}, \texttt{D*}\\
C3&Lemma \ref{lem:tail}&its lower bound is $\ge0$ for all $t\ge T$, on boxes in $(r,\varrho)$&\texttt{tail}&\texttt{TAIL\_*}\\
C4&Lemma \ref{lem:big}&its lower bound is $\ge0$ on intervals of levels&\texttt{bigsphere}&\texttt{BIG\_*}\\
C5&Lemmas \ref{lem:small}, \ref{lem:small2}&their lower bound is $\ge0$ on intervals of levels&\texttt{smallsphere}&\texttt{SMALL\_*}\\
C6&Lemma \ref{lem:supp}&conditions (i), (ii) on boxes in two variables&\texttt{supp}&\texttt{SUPP\_*}\\
C7&Proposition \ref{prop:far}&the numerical facts (F1)--(F5)&\texttt{farfield}&\texttt{FARFIELD\_*}\\\bottomrule
\end{tabular}
\caption{The computer-assisted statements.  The logs of C2--C7 are in \texttt{flat/siv/runs/}; there are $74$ of them for
$\mu=1$ and $53$ for $\mu=0.526$, each ending with \texttt{VERIFIED}.  The centre cell has its own logs \texttt{CC\_*} and \texttt{DC\_*}.  The table of
Section~\ref{sec:status} assigns the logs to the regions of Table~\ref{tab:cover}.}\label{tab:cert}
\end{table}

\subsection{Why finitely many computations cover all states}\label{sec:nosampling}
\emph{No sampling.}  A run of the verifier is given a product of intervals in the variables $(r,\varrho,t)$, or in fewer
variables in the modes that evaluate a lemma.  It tiles this set by start cells.  For each cell it either proves the
inequality for all points of the cell, by the bounds of Lemma~\ref{lem:cell} or of the lemma in question, or it bisects
the cell and treats the parts.  It prints \texttt{VERIFIED} only if every start cell is exhausted by verified cells.  At
no point is the inequality tested at sample points only.

\emph{The pieces cover everything.}  The union of the pieces must be the set of all states of all levels up to the last
one.  This bookkeeping is done by a program, \texttt{flat/siv/audit\_cover.py}, which does not trust file names: it reads
the command line and the last line of every log, builds the list of verified pieces
(levels)\,$\times$\,(spheres)\,$\times$\,(squeezes), and checks for every cell $[r_k,r_{k+1}]$ of the credit nodes, and for
the centre cell, that the pieces cover all spheres and all squeezes $t\ge0$.  Its output is the content of the tables of
Section~\ref{sec:status}.  A second program, \texttt{make\_cert\_numbers\_partial.py}, does the accounting by the rules of
the proofs of Theorems \ref{thm:all} and \ref{thm:twoall}, and the two agree.

\emph{The nodes of the credit function.}  The function $b$ is piecewise linear in $\ln r$, so $\dd b/\dd\ln r$ jumps at the
nodes.  The verification is done cell by cell between the nodes, with the one-sided derivative of the cell, on the closed
cell.  The nodes are a null set of levels, and Proposition~\ref{prop:crit} needs the inequality at almost every level
only.

\subsection{What was found by computer but is not part of the proof}\label{sec:discovery}
Several objects in the proof were found by floating-point computations.  The proof does not rely on how they were
found; it treats them as given data and verifies what it needs about them.
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item \emph{The slope of the profile at the centre.}  A floating-point shooting method gives a number $a_0$.  The
certificate C1 then proves that a solution with the required properties exists with a slope within $\rho$ of $a_0$.
\item \emph{The credit function.}  The values of $b$ at the nodes were produced by \texttt{flat/cert\_design2.py}, which
integrates the leading-order form of the static inequality inwards, in floating point, with safety margins.  The result
is a list of numbers.  What is proved about this list is C2--C6.  (An independent rigorous check of the leading-order
form of the inequality on the path is described in Section~\ref{sec:open}.)
\item \emph{The decomposition.}  The last level, the ranges of $\varrho$, the thresholds $T$, the sizes of the cells and
the rules for bisection were chosen by trial.  They decide only whether the program succeeds, and how fast.
\item \emph{The radii $\varrho_s,\varrho_m,\varrho_b$ of the far field} were chosen by looking at floating-point values; (F1)--(F5)
are then verified for them.
\end{itemize}

\subsection{A complete re-run on a second system}\label{sec:replay}
The logs C2--C7 were written on Linux by binaries compiled with GCC, and by several successive versions
of the verifier (the source of each version is kept, with checksums, in \texttt{flat/siv/runs/}).  For this paper the whole
verification was repeated on a second system: Windows, the Microsoft compiler with strict floating-point semantics, and
one binary, built from the final source, for all runs.  A script re-executes the command line
of every log and compares the verdicts.
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item All $127$ runs that ended with \texttt{VERIFIED} did so again; the total run time was $20$ minutes on $16$ cores.
\item The accounting program, applied to the new logs, again reports that all states of all levels up to $r_{105}$
($\mu=1$) and $r_{100}$ ($\mu=0.526$) are covered.
\item The outputs of the far-field runs agree with the original ones digit for digit.
\item The numbers of cells differ, because the final version of the search is more economical than the early versions
that wrote most of the original logs: $511935$ cells verified by stage 0 and $86621$ by stage 1 in the re-run, against
$817711$ and $92620$ in the original logs (all runs of both masses, including those far from the path).  The statements
that are verified, i.e.\ the sets of states given by the command lines, are the same.
\item The self-test of the interval library (\texttt{flat/siv/selftest.cpp}) reports no failure on the second system.
\end{itemize}
\REPLAYPROFILE

A re-run on a second compiler and operating system guards against errors of the compiler, of the floating-point
environment and of the hardware.  It does not guard against an error in the mathematics or in the program, which are the
same in both runs.

\section{Checks that were made, and what is not proved}\label{sec:open}

\subsection{What is not proved}
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item \emph{Maps outside $\cM$.}  The theorem says nothing about maps whose level surfaces are not round spheres, or whose
labels are not M\"obius images of the hedgehog's labels, except for the part of a map outside the last level
(Remark~\ref{rem:E1}).  It does not prove that the hedgehog minimises the energy among all maps of degree one.
\item \emph{Equality and uniqueness} are not discussed.
\item \emph{Other masses.}  The computations were made for $\mu=1$ and $\mu=0.526$ only.  Each mass needs its own profile
enclosure, credit function and runs.  The case $\mu=0$ would need a different treatment of the far field (the hedgehog
then decays like a power, and Lemma~\ref{lem:ext} needs $\mu>0$).
\item \emph{One fact about the profile equation is quoted, not proved:} for every $a>0$ the profile equation has exactly
one solution with $g(r)=ar+O(r^3)$ at the centre, and it depends continuously on $a$.  This is a standard property of a
singular initial-value problem of this type, and it is used in the proof of Proposition~\ref{P:prop:bracket}.  Existence
for a given slope is covered by the argument at the centre in Part~III; uniqueness and continuous dependence are not
reproved there.
\item \emph{Independent verification.}  The arguments of this paper and the programs were produced primarily by AI models
at the direction of the author, and no independent person has verified them.  This is the main reservation.
\end{itemize}

\subsection{Checks of the programs}
None of the following is part of the proof.
\begin{enumerate}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{Self-test of the interval library} (\texttt{flat/siv/selftest.cpp}).  The elementary functions against the
system library at $2\cdot10^5$ random points, containment for interval arguments, the series used for the integration over
the sphere in all ranges, and the automatic derivatives against finite differences: no failure, on both systems.
\item \emph{Comparison with an independent floating-point program} (\texttt{flat/siv/si\_ref.py}: adaptive quadrature
over the sphere, and $\delta_Z$ computed in two ways).  At $8$ states the reference values of $\Psi_0$ and of $\delta_Z$ lie in
the enclosures of the verifier, and the two forms of $\delta_Z$ agree to $11$ digits.  The reference program in turn agrees
with the program in which the static inequality was first formulated, which computes the calibration field by quadrature
and the geometry of the squeezed sphere from a general surface code, at $80$ states with relative differences of at most
$6\cdot10^{-11}$ (\texttt{flat/siv/cross\_check\_fam.py}).
\item \emph{Derivatives.}  The gradients computed by the verifier agree with central differences of point values at $5$
states to $5$ or $6$ digits.
\item \emph{Containment} (\texttt{flat/siv/containment.cpp}).  On $141$ random cells near the path the enclosures of
$\Psi_0$, of its Taylor coefficients in $t$, of the gradients and of the second derivatives contain the values at three
random interior points each.
\item \emph{Negative control.}  With $b\equiv0$ the levels $r\in[1.80,1.85]$, where the inequality is false without credit, are
reported as \emph{not} verified.
\item \emph{Sharpness.}  The value of $b$ at the node $r_{71}$ was raised so that the slope of $b$ on
$[r_{70},r_{71}]=[1.656,1.741]$ grows by $0.45$, and by $0.60$.  In the first case the static inequality is still true, with
a quarter of the margin, and the cell is verified.  In the second case point evaluations show $\Psi_0<0$ at small $t$ on
the path for $r>1.714$, and the run is rejected; the first failing cell is reported at $r=1.7136$.  So the verifier
separates a true inequality from a slightly false one.
\item \emph{The leading order on the path, by a different program.}  The limit $t\to0$ of the static inequality on the
path is a differential inequality of Riccati type for $b$.  It was verified for the credit function of $\mu=1$ on
$[\frac1{16},10]$ with a different program, in decimal interval arithmetic, with a margin of at least \slacknew\ of the
size of its terms (\texttt{flat/cert\_design\_leading.py}; the formulas are in the technical version, in the section on the
credit function).  This is the most delicate corner of the certificate, and the stage-1 bounds of the verifier at
$t\to0$ are consistent with it.
\item \emph{Accounting} (\texttt{flat/siv/audit\_cover.py}), see Section~\ref{sec:nosampling}.
\item \emph{The re-run on a second system}, see Section~\ref{sec:replay}.
\end{enumerate}

\subsection{Checks of the mathematics by floating-point experiments}
Again none of this is part of the proof.  All of it is \float.
\begin{enumerate}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item \emph{The energy formula} (\texttt{flat/siv/check\_lagrangian.py}).  The energy density of Lemma~\ref{lem:lag}
against the definition \eqref{eq:energy} at $2000$ random points of random maps of $\cM$, with the Jacobians of the
parametrisation by finite differences: relative difference at most $4\cdot10^{-9}$.  The identity \eqref{eq:rate} for
random velocities: $6\cdot10^{-12}$.  Lemma~\ref{lem:Z}(a),(b) against finite differences at about $600$ states per mass,
with the sign rule.
\item \emph{The static inequality at random states} (\texttt{flat/siv/validate\_float2.py}, for each mass).  $\Psi$ at
$1500$ random states on all levels up to $r_*$, half of them within $15\,\%$ of the path, and comparisons of the bounds of
Lemmas \ref{lem:tail}, \ref{lem:big}, \ref{lem:small2} and of the conclusion of Lemma~\ref{lem:supp} with direct
quadratures at $380$ states: no violation.
\item \emph{The theorem itself} (\texttt{flat/siv/test\_family\_energy.py}, $\mu=1$).  The energy of $236$ random maps of
$\cM$ with deformations of order one, computed from Lemma~\ref{lem:lag}: the smallest value of $E(U)-E(H)$, divided by the
square of the size of the deformation, is $+1.4\cdot10^{-2}$.  Local minimisations of $E(U)-E(H)$ with a squeeze prescribed at
one level and all other parameters free end at positive values; the smallest, for a squeeze of $0.3$ at $r=6.5$, is
$8.5\cdot10^{-7}\cdot12\pi^2$.  So the inequality is true in these experiments, and it is tight in the far field.
\item \emph{The far field} (\texttt{flat/siv/farfield\_float.py}, \texttt{flat/siv/test\_cmp.py}).  The numbers of
Proposition~\ref{prop:far} in floating point, with an independent profile, agree with the certified bounds.  For five
choices of $(\mu,R,f_0)$ the radial solution of Lemma~\ref{lem:rad}, computed by shooting, lies in the band of the lemma.
On about $390$ random axially symmetric trial maps for each choice, with squeezes up to $3.5$, the exact expansion
\eqref{eq:exp} and the bounds of Lemmas \ref{lem:ext} and \ref{lem:cmp} hold; the closest cases of \eqref{eq:exp} have
relative margins between $3\cdot10^{-11}$ and $4\cdot10^{-5}$, and the difference of its two sides is of second order in the
deformation, which tests the boundary term.
\item \emph{The profile.}  The checks of the profile certificate are listed at the end of Part~III.
\end{enumerate}

\part*{Part II. Technical lemmas and certified statements}
\addcontentsline{toc}{part}{Part II. Technical lemmas and certified statements}
\noindent\emph{About this part.}  Part~II contains what Step 5 and Step 6 of Part~I rely on: the precise statements that
were verified by interval arithmetic (Theorems \ref{thm:block}, \ref{thm:all}, \ref{thm:two}, \ref{thm:twoall} and
Proposition~\ref{prop:far}), and the lemmas, with complete proofs, that reduce the infinite set of states to these
statements.  The text of this part is taken from the technical version of this work with small editorial changes; it is
denser than Part~I.  Each lemma is \proved{} by the argument printed after it.  Each theorem is \certified: its proof
consists of the lemmas together with computations whose logs are named.

\section{The certified block of states}\label{sec:block}
\emph{What this section does.}  It states the central computer-assisted result for $\mu=1$: the static inequality on the
compact block of states around the path that no lemma covers.  The nodes $r_i$ and the values $b_i$ of the credit
function are fixed here once and for all, as the numbers stored in a data file.

\medskip
\begin{theorem}[certified block; \certified]\label{thm:block}
Let $\mu=1$ and let $b$ be the function that is linear in $\ln r$ between the nodes $r_i$, $i=0,\dots,115$, with the values $b_i$
stored in \texttt{flat/siv/mu1b.dat} $(r_i$ are the double-precision numbers stored there, equal to $\frac1{20}e^{i/20}$ up to a relative error below $3\cdot10^{-14}$; $b_i=0$ for
$i\le55$, $\max b_i=\bmax\cdot12\pi^2$ at $r_{65}=1.2895\ldots)$.  Then for every
\[r\in\blockrset,\qquad \varrho\in\blockrhoset,\qquad t\in\mathbb R,\]
$D^2+2D+K_{\rm eff}>0$ on the whole sphere and $\Psi(r,\varrho,t)\ge0$; at the nodes this holds with either one-sided
derivative of $b$.
\end{theorem}
\noindent The proof is the computation of Section \ref{sec:run}, by the method of Sections \ref{sec:lem}, \ref{sec:impl}; negative $t$
by the symmetry of Lemma \ref{lem:w}.

\section{Lemmas}\label{sec:lem}
\emph{What this section does.}  The first six lemmas are the tools of the interval verification on cells.
Lemma~\ref{lem:w} introduces a variable $w$ on the sphere in which the integrand is analytic in the squeeze, including
$t=0$, and shows that $\Psi_0$ is even in $t$ and vanishes to second order at $t=0$.  Lemma~\ref{lem:dz} gives the defect
$\delta_Z$ in the coordinates $(r,\varrho)$ as an integral with an integrand of known sign, so that lower Riemann sums are
lower bounds.  Lemma~\ref{lem:jensen} writes the integrand of $\mathrm{SI}-N$ without cancellation.  Lemma~\ref{lem:cell}
is the statement that a cell is verified, in the two stages described in Section~\ref{sec:allstates}.
Lemmas \ref{lem:quad} and \ref{lem:centred} are Taylor's formula with remainder, for the quadrature over the sphere and
for the functions of the squeeze.  The last three lemmas, \ref{lem:tail}, \ref{lem:big} and \ref{lem:small}, are the
explicit bounds for large squeezes, large spheres and the smallest spheres.

\medskip
\begin{lemma}[the sphere variable $w$; \proved]\label{lem:w}
For $t\ne0$ put $x=(\cosh t-e^{-tw})/\sinh t$, $w\in[-1,1]$.  Then $j=e^{tw}$, $y=(e^{tw}-\cosh t)/\sinh t$, $1-y^2=(1-x^2)j^2$,
$\dd x=t\,e^{-tw}\dd w/\sinh t$, and $\int_{-1}^1(j^2-1)\,\dd x=0$.  With $e_1(z)=(1-e^{-z})/z$,
\begin{gather*}x=\tanh\tfrac t2+\frac{t}{\sinh t}\,w\,e_1(tw),\qquad y=\frac{t}{\sinh t}\,w\,e_1(-tw)-\tanh\tfrac t2,\\
j^2-1=tw\,e_1(-tw)\,(e^{tw}+1),\end{gather*}
so the integrand of $\mathrm{SI}-N$ times $\dd x/\dd w$ is analytic in $(t,w)$ including $t=0$.  $\Psi_0$ is even in $t$, and
$\Psi_0=\partial_t\Psi_0=0$ at $t=0$ for all $(r,\varrho)$.
\end{lemma}
\begin{proof}
Substitution; $\int_{-1}^1j^2\dd x=\big[1/(\sinh t\,(\cosh t-x\sinh t))\big]_{-1}^1=2$.  The map $(t,w)\mapsto(-t,-w)$ leaves $tw$, $j$, $D$
and $\dd x$ unchanged and changes the signs of $x$, $y$, $m$ and $F'(m)$, hence leaves $K_{\rm eff}$ and $F$ unchanged; so $\Psi_0$
is even.  At $t=0$: $m=F=\beta=0$, $j=1$, $K_{\rm eff}=\Kb$, $D=\Db$.
\end{proof}
\begin{lemma}[the defect; \proved]\label{lem:dz}
For $r,\varrho>r_Y$,
\[\delta_Z=16\pi s^2\int_r^\varrho\frac{1+D_*}{\bar P\,\varrho'\,q^3}\Big\{(p^2-D_*)\bar PX+\delta\Big[\varphi_1+\frac{(p^2-D_*)\cos g}{\bar P+p}\Big]\Big\}\dd\varrho',\]
$X=\cos g(r)-\cos g(\varrho')$, $\delta=2\mu^2X/(1+2D_*)$, $\bar P=\sqrt{p^2+\delta}$ (profile quantities at $\varrho'$).  The integrand has the
sign of $\varrho'-r$; in particular $\delta_Z\ge0$, and it is bounded from below by any sum of terms $\,$(lower bound of the
integrand on a cell)$\,\times\,$(length) over disjoint cells between $r$ and $\varrho$.
\end{lemma}
\begin{proof}
$\delta_Z=\int Z\,4\pi R'^2\dd R'$ from the radius $r$ of the path to $R$ (Section \ref{sec:crit}); put $R'=s/q(\varrho')$, $\dd R'=s\,\varphi_1\,\dd\varrho'/(\varrho'q^2)$,
and insert the closed form of $Z$ (Lemma \ref{lem:Z}), whose hypotheses are $\varphi_1>0$, $p>q$, $\kappa\ge0$ and
$\Kb\ge D_*^2-D_*$; the last one holds because $\Kb\ge\kappa(\varrho')>D_*^2-D_*$ for $\varrho'>r_Y$.  $\bar P^2=(\Kb+2D_*+D_*^2)/(1+2D_*)>0$.
Sign: $g$ is increasing, so $X$ has the sign of $\varrho'-r$, and so has $\delta$; $p^2>D_*$; and the square bracket is
positive: for $\cos g\ge0$ trivially, for $\cos g<0$ because $(p^2-D_*)/(\bar P+p)<p$ and $\varphi_1=q+p|\cos g|$.
\end{proof}
\begin{lemma}[Jensen remainder without cancellation; \proved]\label{lem:jensen}
Let $P(D)=(1+2D)(D^2+2D+K)$, $h=2\sqrt P$.  Then
\[h(D)-h(\Db)-h'(\Db)(D-\Db)=\frac{(D-\Db)^2}{(\sqrt{P}+\sqrt{\bar P})\sqrt{\bar P}}\Big[2Q_2\sqrt{\bar P}-\frac{P'(\Db)\,Q_1}{\sqrt{P}+\sqrt{\bar P}}\Big],\]
$\bar P=P(\Db)$, $Q_1=2(D^2+D\Db+\Db^2)+5(D+\Db)+2+2K$, $Q_2=2D+4\Db+5$.
\end{lemma}
\begin{proof}
$P(D)-P(\Db)=(D-\Db)Q_1$ and $Q_1-P'(\Db)=(D-\Db)Q_2$ ($P=2D^3+5D^2+(2+2K)D+K$); then
$h(D)-h(\Db)=2(D-\Db)Q_1/(\sqrt P+\sqrt{\bar P})$ and $h'(\Db)=P'(\Db)/\sqrt{\bar P}$.
\end{proof}
\noindent Here $D-\Db=\Db(j^2-1)$ carries the explicit factor $t$ of Lemma \ref{lem:w}.  The program uses this form for
$|tw|\le\frac34$ and the plain difference otherwise (for large $D/\Db$ the bracket loses accuracy).

\begin{lemma}[cells; \proved]\label{lem:cell}
Let $B=[r]\times[\varrho]$ be a box inside one cell of the credit nodes, with centre $c$ and half-widths $h_r,h_\varrho$, let
$[t_a,t_b]\subset[0,\infty)$ have centre $t_c$ and half-length $h_t$, and let $d\ge0$ be a lower bound of $r\,p\,\delta_Z$ on $B$.

\emph{(a) Stage $0$.}  If $\underline\Psi$ is a lower bound of $\Psi_0$ on $B\times[t_a,t_b]$ and $\underline\Psi+d\ge0$, then
$\Psi\ge0$ on the cell.

\emph{(b) Stage $1$, $t_a>0$.}  Let $a_0,\dots,a_4$ be the Taylor coefficients of $t\mapsto\Psi_0(c,t)$ at $t_c$ and $A_5$ a bound of
$|\partial_t^5\Psi_0(c,s)|/5!$ for $s\in[t_a,t_b]$; let $\gamma^0,\dots,\gamma^{n-1}\in\mathbb R^2$ be the Taylor coefficients of
$t\mapsto\nabla\Psi_0(c,t)$ at $t_c$ $(\nabla$: gradient in $(r,\varrho))$ and $G=(G_r,G_\varrho)$ a componentwise bound of
$|\partial_t^n\nabla\Psi_0(c,s)|/n!$ on $[t_a,t_b]$; let $H_{rr},H_{r\varrho},H_{\varrho\varrho}$ bound the absolute values of the second
derivatives of $\Psi_0$ in $(r,\varrho)$ on $B\times[t_a,t_b]$.  For the four sign pairs $\sigma$ let
$P_\sigma(u)=\sum_{k<5}a_ku^k+\sum_{k<n}(\sigma_rh_r\gamma^k_r+\sigma_\varrho h_\varrho\gamma^k_\varrho)u^k$.  Then on the cell
\[\Psi_0\ \ge\ \min_\sigma\min_{|u|\le h_t}P_\sigma(u)-A_5h_t^5-(G_rh_r+G_\varrho h_\varrho)h_t^n-\tfrac12\big(H_{rr}h_r^2+2H_{r\varrho}h_rh_\varrho+H_{\varrho\varrho}h_\varrho^2\big).\]

\emph{(c) Stage $1$, $t_a=0$.}  Let the data of (b) be given for $\partial_t^2\Psi_0$ in place of $\Psi_0$ and let $\underline\gamma$ be the
resulting lower bound of $\partial_t^2\Psi_0$ on $B\times[0,t_b]$.  Then $\Psi_0(x,t)\ge\frac12t^2\underline\gamma$ on the cell; so
$\Psi\ge0$ there if $\underline\gamma\ge0$ or $d+\frac12t_b^2\,\underline\gamma\ge0$.
\end{lemma}
\begin{proof}
(b) For $x=c+\Delta\in B$ and fixed $t$, Taylor's formula in $(r,\varrho)$ along the segment from $c$ to $x$ gives
$\Psi_0(x,t)=\Psi_0(c,t)+\nabla\Psi_0(c,t)\cdot\Delta+\frac12\Delta^{\!\top}\mathrm{Hess}\,\Psi_0(\xi,t)\Delta$; $\Psi_0$ is twice
differentiable on $B$ because $b$ is a smooth function of $r$ on the closed cell of the nodes.  For fixed $\Delta$, Taylor's
formula in $t$ for the two functions $\Psi_0(c,\cdot)$ and $\nabla\Psi_0(c,\cdot)\cdot\Delta$, with Lagrange remainders, gives the
polynomial with $\Delta$ in place of $(\sigma_rh_r,\sigma_\varrho h_\varrho)$ and the two remainder bounds.  The polynomial part is
affine in $\Delta$ for each $t$, so its minimum over the box is attained at a corner.

(c) By Lemma \ref{lem:w}, $\Psi_0(x,t)=\int_0^t(t-s)\,\partial_t^2\Psi_0(x,s)\,\dd s\ge\frac12t^2\underline\gamma$.
\end{proof}
\noindent In (b) the program uses $n=2$ for $t_a<1.2$ and $n=1$ above; in (c) the gradient of $\partial_t^2\Psi_0$ at $c$ is
expanded to the same order as its value (degree $2$, remainder from the fifth coefficients).  Minima of polynomials over
$|u|\le h_t$ are bounded on $8$ pieces by the value at the midpoint minus the bound of the derivative on the piece times the
half-length.

\begin{lemma}[quadrature; \proved]\label{lem:quad}
If $f$ is six times continuously differentiable on $[w_c-h,w_c+h]$ with Taylor coefficients $f_k$ at $w_c$, and the interval
$F_6$ contains $f^{(6)}(w)/6!$ for all $w$ of the cell, then
$\int_{w_c-h}^{w_c+h}f\,\dd w\in2\big(f_0h+\frac13f_2h^3+\frac15f_4h^5\big)+\frac27h^7F_6$.
The same holds for the derivatives of the integral with respect to parameters, with the derivatives of $f_k$ and of $F_6$.
\end{lemma}
\begin{lemma}[functions of the squeeze on an interval; \proved]\label{lem:centred}
Let $\phi$ be analytic on $[t_c-h,t_c+h]$ with Taylor coefficients $c_k(t)=\phi^{(k)}(t)/k!$.  Then for $|u|\le h$ and $k<J$
\[c_k(t_c+u)\in\sum_{j<J-k}\binom{k+j}{k}c_{k+j}(t_c)\,u^j+\binom Jk\,C_J\,u^{J-k},\]
where $C_J$ is any interval containing $c_J$ on the whole interval.
\end{lemma}
\noindent Both lemmas are Taylor's formula with Lagrange remainder.  Lemma \ref{lem:centred} is applied to $t/\sinh t$,
$\tanh\frac t2$, $m$, $F$, $F'(m)$ with $J=k_{\max}+9$ on pieces of length $\le0.1$ (and the hull over the pieces is taken):
the direct evaluation of $m=(\sinh2t-2t)/(\cosh2t-1)$ on a $t$-interval loses all accuracy.

\begin{lemma}[large squeeze; \proved]\label{lem:tail}
Let $T\ge1$, $F_T=F(m(T))$, $F'_T=F'(m(T))$, and at a state $(r,\varrho)$ with $b\ge0$ let
\[B_\infty=\frac98\,\frac{b\,x_RW'}{4\pi R^3},\quad c_1=\frac{b\,W\,F'_T}{4\pi R^3},\quad c_2=\frac{(b\,W\,F'_T)^2}{64\pi^2s^2R^4},\quad
K_{\rm low}=\Kb-B_\infty-3c_1-c_2,\quad a_1=\frac{c_1}{\Db}.\]
If $K_{\rm low}>0$ and $a_1\le2$, then for all $t\ge T$: $D^2+2D+K_{\rm eff}>0$ on the sphere and
\[\Psi_0\ \ge\ r\,p\,2\pi R^2\big(\Lambda-2h_{\Kb}(\Db)\big)+\min\big(F_T\,C,\tfrac98C\big),\qquad C=b\,x_RW'-W\,\frac{\dd b}{\dd\ln r},\]
with $\Lambda=4\sqrt{K_{\rm low}}$; and if moreover $\Db e^{-2T}\le D_0\le\Db e^{2T}$ for $D_0=(K_{\rm low}/2)^{1/3}$, also with
\[\Lambda=4\sqrt{K_{\rm low}}+\frac{2\sqrt2\,\Db^{3/2}e^{2T}-\sqrt{\Db}\,\big(2\sqrt2\,D_0+4\sqrt{K_{\rm low}/D_0}\big)}{2\sinh T}.\]
\end{lemma}
\begin{proof}
$m'=2(t\cosh t-\sinh t)/\sinh^3t>0$, $m<1$, and $m(1)=0.5889>1/\sqrt3$.  $F$ increases on $[0,1]$ and $F'(m)=\frac92m(1-m^2)$
decreases on $[1/\sqrt3,1]$.  So for $t\ge T$: $F\in[F_T,\frac98)$ and $0\le F'(m)\le F'_T$, hence $B_v\le B_\infty$ ($x_RW'=3W(1-W)\ge0$)
and the coefficients of the two other terms of $K_{\rm eff}$ are at most $c_1$, $c_2$.  On the sphere $|x|\le1$, so
$x(j^2-3)-m\le\max(j^2-3,3)\le j^2+3$, and $0\le(1-y^2)/(1+D)\le1$.  With $j^2=D/\Db$ this gives
$K_{\rm eff}\ge K_{\rm low}-a_1D$, so $D^2+2D+K_{\rm eff}\ge D^2+(2-a_1)D+K_{\rm low}>0$ and
\[h_{K_{\rm eff}}(D)\ \ge\ \tilde h(D):=2\sqrt{(1+2D)(D^2+(2-a_1)D+K_{\rm low})}\ \ge\ \max\big(2\sqrt{K_{\rm low}},\,2\sqrt2\,D^{3/2}\big).\]
By Lemma \ref{lem:w}, $D=\Db e^{2tw}$ and $\dd x=c_t\,D^{-3/2}\dd D$ on $[\Db e^{-2t},\Db e^{2t}]$, $c_t=\sqrt{\Db}/(2\sinh t)$, of total mass $2$.  Hence
$\int\tilde h\,\dd x\ge4\sqrt{K_{\rm low}}$, and, since $\tilde h-2\sqrt{K_{\rm low}}\ge0$ everywhere and $\ge2\sqrt2D^{3/2}-2\sqrt{K_{\rm low}}\ge0$ for
$D\ge D_0$ (and $[D_0,\Db e^{2t}]$ lies in the range of $D$ for every $t\ge T$),
\[\int\tilde h\,\dd x\ \ge\ 4\sqrt{K_{\rm low}}+c_t\!\int_{D_0}^{\Db e^{2t}}\!\!\big(2\sqrt2-2\sqrt{K_{\rm low}}D^{-3/2}\big)\dd D
\ \ge\ 4\sqrt{K_{\rm low}}+\frac{\alpha e^{2t}-\gamma}{2\sinh t},\]
$\alpha=2\sqrt2\,\Db^{3/2}$, $\gamma=\sqrt{\Db}\,(2\sqrt2D_0+4\sqrt{K_{\rm low}/D_0})$.  The last expression increases in $t$ as soon as
$\tanh t\ge\frac12$: its derivative is $[\alpha e^{2t}(2\sinh t-\cosh t)+\gamma\cosh t]/(2\sinh^2t)$.  Finally
$\mathrm{SI}-N=2\pi R^2(\int h_{K_{\rm eff}}(D)\,\dd x-2h_{\Kb}(\Db))$ and $\Psi_0=r\,p\,(\mathrm{SI}-N)+F\,C$.
\end{proof}
\noindent The bound of the lemma involves no integral; it is evaluated in interval arithmetic on boxes in $(r,\varrho)$ (with
bisection) and added to the lower bound of $r\,p\,\delta_Z$.  In the far field its first form is the statement that the
credit covers the cost of concentrating the whole flux in a point of the sphere.

\begin{lemma}[large spheres; \proved]\label{lem:big}
Fix a level $r$ and $\varrho_1>r$, and put $s=\sin g(r)$, $V=2\mu^2(1+\cos g(r))$, $q_1=q(\varrho_1)$, $\kappa_1=\kappa(\varrho_1)$, $R_1=s/q_1$,
\begin{gather*}
K_L=V-\Big(\frac{27}{32}+3\sqrt3\Big)\frac{b}{4\pi R_1^3}-\frac{3b^2}{64\pi^2s^2R_1^4},\\
M=s^2\big[2+2(V+\kappa_1)+5q_1^2+2q_1^4\big]+\Big(\frac{27}{32}+3\sqrt3\Big)\frac{b}{4\pi R_1}+\frac{3b^2}{64\pi^2s^2R_1^2}.
\end{gather*}
If $b\ge0$, $K_L>0$ and $\sqrt3\,b/(4\pi R_1s^2)\le2$, then for all $\varrho\ge\varrho_1$ and all $t$: $D^2+2D+K_{\rm eff}>0$ on the sphere and
\[\Psi(r,\varrho,t)\ \ge\ r\,p\,\Big[\delta_Z(r,\varrho_1)-\frac{4\pi M}{\sqrt{K_L}}\Big]-\frac98\max\Big(\frac{\dd b}{\dd\ln r},0\Big).\]
\end{lemma}
\begin{proof}
$q$ and $\kappa$ are positive and decreasing (Theorem~\ref{P:thm:props}), so for $\varrho\ge\varrho_1$: $\Db\le q_1^2$, $V<\Kb\le V+\kappa_1$, $R\ge R_1$;
$0<W<1$, $0\le x_RW'=3W(1-W)\le\frac34$; and for all $t$: $0\le F\le\frac98$, $0\le F'(m)\le\sqrt3$.  As in the proof of Lemma
\ref{lem:tail} (with these bounds in place of $F'_T$), $K_{\rm eff}\ge K^*-a^*D$ with
$K^*=\Kb-\frac98\frac{b\,x_RW'}{4\pi R^3}-\frac{3\sqrt3\,bW}{4\pi R^3}-\frac{3(bW)^2}{64\pi^2s^2R^4}\ge K_L$ and
$a^*=\sqrt3\,bW/(4\pi R^3\Db)=\sqrt3\,bW/(4\pi Rs^2)\le2$, hence $\int h_{K_{\rm eff}}(D)\,\dd x\ge4\sqrt{K^*}$.  With
$\bar P=(1+2\Db)(\Db^2+2\Db+\Kb)$,
$\ \sqrt{\bar P}-\sqrt{K^*}\le(\bar P-K^*)/(2\sqrt{K_L})$ and
$R^2(\bar P-K^*)=s^2[2+2\Kb+5\Db+2\Db^2]+R^2(\Kb-K^*)\le M$ (because $R^2\Db=s^2$).  So $\mathrm{SI}-N\ge-4\pi M/\sqrt{K_L}$.  Further
$F\,C\ge-\frac98\max(\dd b/\dd\ln r,0)$, and $\delta_Z(r,\varrho)\ge\delta_Z(r,\varrho_1)$ by Lemma \ref{lem:dz}.
\end{proof}

\begin{remark}[smaller spheres, levels without credit]\label{rem:region2}
For $\varrho\le r_Y$ the calibration field is continued differently (Section \ref{sec:crit}): for every level there is a
radius $\varrho_\Gamma<r_Y$, the root of $Y(\varrho)=2\mu^2(1+\cos\tau)$, and for spheres smaller than the one of $\varrho_\Gamma$ the field
is $\Kb=\kappa(\varrho_\Gamma)+2\mu^2(1+\cos\tau)=D_\Gamma^2-D_\Gamma$ and $N=4\pi s^2\,h_{\Kb}(D_\Gamma)/D_\Gamma$ (the infimum over surfaces is attained
with more area than the sphere).  $D_\Gamma$ is the unique minimum point of $D\mapsto h_{\Kb}(D)/D$, so there
$\mathrm{SI}-N=2\pi R^2\int[h_{K_{\rm eff}}(D)-h_{\Kb}(D_\Gamma)D/D_\Gamma]\,\dd x$ has a non-negative integrand whenever $K_{\rm eff}=\Kb$.  Hence at the
levels where $b$ vanishes near the level $(r<r_{55}=0.782)$ the inequality holds at all these states, for every squeeze,
with no computation (also $\delta_Z\ge0$ there, by the same remark).  What is \emph{not} covered below $\varrho=0.2074$ are the
spheres between $\varrho_\Gamma$ and $0.2074$ at all levels, and the spheres below $\varrho_\Gamma$ at the levels with $b>0$.
\end{remark}

\begin{lemma}[smallest spheres; \proved]\label{lem:small}
Fix a level $r$ with $b\ge0$ and $\varrho_+\in[r_Y,r)$, and put $s=\sin g(r)$, $V=2\mu^2(1+\cos g(r))$, $\omega=2^{2/3}/(3x_0r)$,
\[K_S=\kappa(\varrho_+)+V-\Big(\frac{27}{8}+3\sqrt3\Big)\frac{b}{4\pi r^3x_0^3}-\frac{2^{4/3}}{3}\,\frac{b^2}{64\pi^2s^2r^4x_0^4},\qquad
\nu^2=\frac1{K_S}+\frac1{\sqrt{K_S}} .\]
If $K_S>0$ and $\sqrt3\,b\,\omega/(4\pi s^2)\le2$, then at every state of this level whose sphere is smaller than the sphere of
$\varrho_\Gamma$ (Remark \ref{rem:region2}), for every $t$: $D^2+2D+K_{\rm eff}>0$ on the sphere and
\[\Psi\ \ge\ r\,p\,\Big[\delta_Z(r,\varrho_+)-\nu\Big(\big(\tfrac{27}8+4\sqrt3\big)\,b\,\omega+\frac{3\,b^2\omega^2}{16\pi s^2}\Big)\Big]
-\frac98\,W\!\Big(\frac{q(r)}{q(\varrho_+)}\Big)\max\Big(\frac{\dd b}{\dd\ln r},0\Big).\]
\end{lemma}
\begin{proof}
For all $x>0$: $W(x)/x^3\le x_0^{-3}$, $W(x)/x\le2^{2/3}/(3x_0)$, $W(x)/x^2\le2^{2/3}/(3x_0^2)$; so $W/R^3\le1/(r^3x_0^3)$, $W/R\le\omega$,
$W^2/R^4\le2^{4/3}/(9r^4x_0^4)$.  Also $x_RW'=3W(1-W)\le3W$, $0\le F\le\frac98$, $0\le F'(m)\le\sqrt3$.  As in the proof of Lemma
\ref{lem:tail}, $K_{\rm eff}\ge\Kb-\Delta-a\,D$ with $\Delta=B_v+3c_1+c_2$, $c_1=\sqrt3\,bW/(4\pi R^3)$, $c_2=3b^2W^2/(64\pi^2s^2R^4)$,
$a=c_1R^2/s^2\le\sqrt3\,b\,\omega/(4\pi s^2)\le2$; and $\Kb-\Delta\ge K_S$, because $\Kb=\kappa(\varrho_\Gamma)+V$,
$\varrho_\Gamma\le r_Y\le\varrho_+$ and $\kappa$ decreases.  Hence $D^2+2D+K_{\rm eff}\ge D^2+(2-a)D+K_S>0$.  Since $D_\Gamma$ minimises
$h_{\Kb}(D)/D$, the integrand of $\mathrm{SI}-N$ in Remark \ref{rem:region2} is at least
\[h_{K_{\rm eff}}(D)-h_{\Kb}(D)\ \ge\ -\frac{(\Delta+aD)\sqrt{1+2D}}{\sqrt{D^2+(2-a)D+K_S}}\ \ge\ -\nu\,(\Delta+aD),\]
because $(1+2D)/(D^2+K_S)\le1/K_S+1/\sqrt{K_S}$.  Integrating, with $\int D\,\dd x=2s^2/R^2$:
$\mathrm{SI}-N\ge-4\pi R^2\nu\,(B_v+4c_1+c_2)$, and $4\pi R^2B_v\le\frac{27}8\,b\,\omega$, $4\pi R^2c_1\le\sqrt3\,b\,\omega$,
$4\pi R^2c_2\le3b^2\omega^2/(16\pi s^2)$.  The defect grows as the sphere shrinks ($Z\le0$ below the path, also in the region of
Lemma \ref{lem:Z}), so $\delta_Z\ge\delta_Z(r,\varrho_+)$; and $F\,C\ge-\frac98W\max(\dd b/\dd\ln r,0)$ with $W\le W(q(r)/q(\varrho_+))$.
\end{proof}
\begin{remark}[spheres between $\varrho_\Gamma$ and $r_Y$]
There the formulas of Section \ref{sec:coord} hold unchanged (Lemma \ref{lem:Z}).  The program admits them with the switch
\texttt{SIV\_SMALL=1}; a box on which $Y(\varrho_{\max})>V$ for all its levels lies below the curve of Remark \ref{rem:region2}
($Y$ decreases on $(0,r_Y]$ by Theorem~\ref{P:thm:props}(4)) and is left to Lemma \ref{lem:small}.
\end{remark}

\section{Implementation}\label{sec:impl}
\emph{What this section does.}  It describes the program that proves Theorem~\ref{thm:block}: the interval arithmetic,
the automatic derivatives, the quadrature, the use of the profile enclosures, and the search over cells.

\medskip
\emph{Interval arithmetic.}  Double precision, rounding to nearest.  Each of $+,-,\times,/,\sqrt{\ }$ is correctly rounded
(IEEE 754), so the computed endpoint $\tilde z$ differs from the exact one by at most half a unit in the last place; it is
replaced by $\tilde z\mp(|\tilde z|2^{-52}+10^{-300})$, which moves it outwards by at least one unit (for $|\tilde z|\ge2^{-970}$ the
product $|\tilde z|2^{-52}$ is exact and not smaller than the unit in the last place; below, $10^{-300}$ exceeds every possible
rounding error).  No library function is used: $\exp$, $\sin$, $\cos$, $\ln$ are Taylor polynomials in interval arithmetic
with explicit tail bounds (argument halving for $\exp$).  Division by an interval containing $0$, the square root of an
interval that is not positive, and overflow abort the evaluation of the cell, which then counts as not verified.

\emph{Derivatives.}  Three coefficient types: intervals; intervals with gradient in $(r,\varrho)$; intervals with gradient and
second derivatives (forward differentiation, all components intervals).  On top of any of them, truncated Taylor polynomials
(`jets') in $t$, and on top of those truncated Taylor polynomials of length $7$ in $w$ (for Lemma \ref{lem:quad}); products,
quotients, square roots and exponentials by the usual recurrences.  An evaluation at a point uses thin intervals, an
evaluation on a cell the cell itself as argument; in the latter case each coefficient is an enclosure of the corresponding
Taylor coefficient at every point of the cell.

\emph{The function $e_1$.}  For $y\ge0$: $e_1^{(k)}(y)=(-1)^kI_k(y)$, $I_k=\int_0^1s^ke^{-ys}\dd s=e^{-y}S_k(y)$,
$S_k=\sum_{j\ge0}y^jk!/(k+1+j)!$, $S_{k-1}=(yS_k+1)/k$; and $\frac{\dd^k}{\dd y^k}e_1(-y)=N_k(y)=\sum_{j\ge0}y^j/(j!\,(k+1+j))$.  All
series have positive terms; they are summed up to $18$--$96$ terms depending on $y\le12.5$, and the neglected tails (with
their first three $t$-derivatives) are below $10^{-27}$, which is added.

\emph{Quadrature in $w$.}  Lemma \ref{lem:quad} on $4$ to $128$ equal start cells (depending on $t$); a cell whose remainder
term exceeds $10^{-3}$ of its contribution is halved, up to $5$ times.

\emph{Profile.}  On each of the $292$ steps of $[\frac1{16},10]$, $g$ and $g'$ are the polynomials of degree $12$ plus remainder
term of Theorem~\ref{P:thm:props}(6) (interval coefficients, rounded outwards to doubles by \texttt{export\_models.py}); $g''$ from the profile
equation, $g'''$ by differentiating it along the solution.  The proven signs $\kappa>0$, $\varphi_1>0$, $p>q$ are used to cut
the enclosures at $0$.  $\delta_Z$: lower Riemann sum of Lemma \ref{lem:dz} with $48$ cells between the box sides.

\emph{Search.}  Start cells: (cell of the credit nodes in $r$) $\times$ ($64$ geometric cells in $\varrho\in[0.25,6]$; $4$ resp.\ $8$ in the two outer ranges) $\times$ (cells in $t$:
$[0,0.15]$, then ratio $1.4$, length $\le0.15$, $t=1.2$ a boundary).  For each cell: stage $0$ if the box does not meet the path;
if it fails by less than $3$ times the $\delta_Z$-term, bisection (in $t$, or in the relatively wider of $r,\varrho$);
otherwise stage $1$, provided the box is at most $3\,\%$ wide in $r$ and $\varrho$; if stage 1 fails, bisection in the
direction with the largest loss.  A run is `verified' only if every start cell is exhausted by verified cells.

\section{The runs for \texorpdfstring{$\mu=1$}{mu = 1}}\label{sec:run}
\emph{What this section does.}  It lists the runs that constitute the proof of Theorem~\ref{thm:block}, with the numbers
of cells.  The times are those of the original runs.

\begin{center}\small\setlength{\tabcolsep}{3.5pt}\begin{tabular}{lllrr}\toprule
levels&$\varrho$&squeeze&cells verified by stage 0 / stage 1&time (2 cores)\\\midrule
\runtable
\bottomrule
\end{tabular}\end{center}
Totals of the interval verification on bounded squeezes: \nstart\ start cells in \ninvoc\ invocations of \texttt{si\_verify}
(two cells of the credit nodes each for $0.25\le\varrho\le6$), \nzero\ cells verified by stage 0 and \none\ by stage 1, with
\evzero\ and \evone\ evaluations, deepest bisection \deepest, \walltime.  Large squeezes: \ntail\ invocations of the mode
\texttt{tail}, \tailboxes\ boxes, \tailtime.  Only invocations that end with \texttt{VERIFIED} are counted: \texttt{make\_cert\_numbers\_partial.py} reads the logs, keeps
the credit cells for which both the runs on bounded squeezes and Lemma \ref{lem:tail} are verified, and writes the block of
Theorem \ref{thm:block} and this table.

\emph{Where the work is.}  Stage 0 settles everything away from the path: there the $\delta_Z$-term is large and a plain
enclosure of $\Psi_0$ costs about $2$ ms.  Near the path stage 1 is needed; its cells are about $2\,\%$ wide in $r$, $1$--$2\,\%$ in
$\varrho$ and $0.1$--$0.15$ long in $t$, and cost $0.05$--$0.4$ s each.  Their size is limited by the enclosures of the second
derivatives, which are far too wide: for $\partial_t^2\Psi_0$ near $r=1.5$ the true second derivatives are $8$--$16$, the
enclosures on a box of half-width $0.01$ are $3000$--$6000$.  This is the price of evaluating a long formula with intervals
that are several per cent wide; it is paid only in the remainder.

\section{All states of all levels up to the last one}\label{sec:status}
\emph{What this section does.}  It extends the block to \emph{all} states: all sphere sizes, all squeezes, and all
levels from the centre to the last level, for both masses.  Two more lemmas are needed, the supporting tangent
(Lemma~\ref{lem:supp}) and a second lemma on small spheres (Lemma~\ref{lem:small2}).  The proofs of the theorems say
which tool covers which states, and the tables say which logs contain the corresponding computations.

\medskip
\begin{lemma}[supporting tangent; \proved]\label{lem:supp}
Let $K>0$, $P(D)=(1+2D)(D^2+2D+K)$ and $G_K(D)=2PP''-P'^2=12D^4+40D^3+24(1+K)D^2+24KD-4(K^2-3K+1)$.  If $\Db>0$ satisfies
\[\text{\rm(i)}\ \ G_K(\Db)\ge0,\qquad\text{\rm(ii)}\ \ (1+\Db)(K+\Db-\Db^2)\le\sqrt{K\,P(\Db)},\]
then $h_K(D)\ge h_K(\Db)+h_K'(\Db)(D-\Db)$ for all $D\ge0$.
\end{lemma}
\begin{proof}
$h_K''=G_K/(2P^{3/2})$ and $G_K$ increases on $[0,\infty)$, so $h_K$ is concave on some $[0,D_i]$ and convex on $[D_i,\infty)$,
$D_i\le\Db$.  On $[D_i,\infty)$ the tangent at $\Db$ lies below $h_K$.  On $[0,D_i]$ the difference of $h_K$ and the tangent
is concave, non-negative at $D_i$, and at $D=0$ it equals $2\sqrt K-(h_K(\Db)-\Db h_K'(\Db))$, where
$h_K-Dh_K'=(2P-DP')/\sqrt P=2(1+D)(K+D-D^2)/\sqrt P$; this is (ii).
\end{proof}
\noindent At a level without credit $K_{\rm eff}=\Kb$ and $\Psi=r\,p\,(\mathrm{SI}-N+\delta_Z)$; so if (i), (ii) hold at $(\Kb,\Db)$, then
$\mathrm{SI}-N\ge0$ for every squeeze and $\Psi\ge0$ with no further computation.  With credit the same lemma gives:
\begin{lemma}[small spheres above $\varrho_\Gamma$; \proved]\label{lem:small2}
In the situation of Lemma \ref{lem:small}, the bound stated there also holds, for every $t$, at every state of the level with
$\varrho_\Gamma\le\varrho\le\varrho_+$ at which $(\Kb,\Db)$ satisfies {\rm(i)} and {\rm(ii)}.
\end{lemma}
\begin{proof}
Now $\Kb=\kappa(\varrho)+V\ge\kappa(\varrho_+)+V$, so $K_{\rm eff}\ge\Kb-\Delta-aD$ and $\Kb-\Delta\ge K_S$ as before, and
$h_{K_{\rm eff}}(D)\ge h_{\Kb}(D)-\nu(\Delta+aD)\ge h_{\Kb}(\Db)+h_{\Kb}'(\Db)(D-\Db)-\nu(\Delta+aD)$ by Lemma \ref{lem:supp}.  The
rest is unchanged: $\delta_Z(r,\varrho)\ge\delta_Z(r,\varrho_+)$ by Lemma \ref{lem:dz}, and $R\le s/q(\varrho_+)$.
\end{proof}
\begin{theorem}[$\mu=1$: all M\"obius states of the levels up to $r_{105}$; \certified]\label{thm:all}
Let $\mu=1$ and $b$ as in Theorem \ref{thm:block}.  At every level $0<r\le r_{\alltop}$ $(r_{\alltop}\ge\alltopr)$, for every sphere
radius $R>0$ and every squeeze $t$: $D^2+2D+K_{\rm eff}>0$ on the sphere and $\Psi\ge0$ $($for spheres smaller than the sphere of
$\varrho_\Gamma$ with $\Kb$, $N$, $\delta_Z$ as in Remark \ref{rem:region2}; at the nodes with either one-sided derivative of $b)$.
\end{theorem}
\begin{proof}
Spheres are parametrised by $\varrho$ down to $\varrho_\Gamma(r)$; the path $\varrho=r$ lies above $\varrho_\Gamma$, because there
$\Kb-(\Db^2-\Db)=(1+2D_*)(p^2-D_*)>0$ by (P2) of Theorem~\ref{P:thm:props}.

\emph{Levels without credit}, $0<r\le r_{55}$.  Spheres below $\varrho_\Gamma$: Remark \ref{rem:region2}.  Spheres with
$\varrho\le0.8$ above $\varrho_\Gamma$: (i) and (ii) hold at $(\Kb,\Db)$ for all these levels and all $0<\varrho\le0.8$.  This is verified on
boxes in $(V,\varrho)$, $V=2\mu^2(1+\cos\tau)\in[V(g(r_{55})),4\mu^2]$; for $\varrho\le\frac1{16}$, where there is no polynomial model,
with $q(\frac1{16})\le q\le a$ and $\kappa(\frac1{16})\le\kappa\le a^4-a^2-4\mu^2$ ($q$ and $\kappa$ decrease, $a=g'(0)=2.574173668139034358\pm10^{-17}$,
all from Theorems~\ref{P:thm} and~\ref{P:thm:props}).  Spheres with $0.8\le\varrho\le9.9$: interval runs for $t\le3$ and Lemma \ref{lem:tail} for $t\ge3$.  Spheres with
$\varrho\ge9.9$: Lemma \ref{lem:big}.

\emph{The limit $r\to0$.}  For $b=0$,
$\Psi/(r\,p\,s^2)=2\pi\,q(\varrho)^{-2}\!\int[h_{\Kb}(D)-h_{\Kb}(\Db)-h_{\Kb}'(\Db)(D-\Db)]\dd x+\delta_Z/s^2$.  The first term depends on the
level only through $c=\cos\tau$ (in $\Kb=\kappa(\varrho)+2\mu^2(1+c)$).  For all levels $r\le r_5$ and $\varrho\ge r_5$,
$\delta_Z/s^2\ge16\pi\int_{r_5}^{\varrho}(\ldots)\,\dd\varrho'$ with the integrand of Lemma \ref{lem:dz}, which is non-negative between $r$ and
$r_5$ and also depends on the level only through $c$.  The program (switch \texttt{SIV\_CENTRE}) verifies the resulting
inequality, and the bounds of Lemmas \ref{lem:tail} and \ref{lem:big} in the same scaled form, on the cell
$c\in[\cos g(r_5),1]$, which contains $\cos g(r)$ for all $0<r\le r_5$.

\emph{Levels with credit}, $r_{55}\le r\le r_{\alltop}$.  All spheres with $\varrho\le0.25$ and all smaller ones: Lemmas \ref{lem:small}
and \ref{lem:small2} with $\varrho_+=0.25$; the conditions (i), (ii) are verified for all levels $r\le r_{105}$ and all
$\varrho\le0.25$.  $0.25\le\varrho\le6$: Theorem \ref{thm:block}.  $\varrho\ge6$: Lemma \ref{lem:big} with $\varrho_1=6$ for the levels up to $r_{88}$;
beyond, runs for $6\le\varrho\le9.9$ and Lemma \ref{lem:big} with $\varrho_1=9.9$.  Negative $t$ by symmetry.
\end{proof}
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lll}\toprule
levels&spheres&logs in \texttt{flat/siv/runs/} (all end with \texttt{VERIFIED})\\\midrule
$(0,r_{55}]$&$\varrho\le0.8$&\texttt{SUPP\_C\_r55\_rho0.8}\\
$(0,r_5]$&$\varrho\ge0.8$&\texttt{CC\_run\_t0\_3}, \texttt{CC\_tail\_T3}, \texttt{CC\_big\_rho9.9}\\
$[r_5,r_{34}]$&$\varrho\ge0.8$&\texttt{C\_n5\_34\_t0\_3}, \texttt{TAIL\_C\_n5\_34\_T3}, \texttt{BIG\_C\_n5\_34\_rho9.9}\\
$[r_{34},r_{46}]$&$\varrho\ge0.8$&\texttt{C\_n34\_46\_t0\_3}, \texttt{TAIL\_A\_n32\_46\_T3},\\
&&\texttt{TAIL\_AH\_n32\_105\_T3}, \texttt{BIG\_A\_n32\_105\_rho9.9}\\
$[r_{46},r_{55}]$&$\varrho\ge0.8$&runs \texttt{A}; \texttt{CH\_n46\_55\_t0\_3},\\
&&\texttt{TAIL\_AH\_n32\_105\_T3}, \texttt{BIG\_A\_n32\_105\_rho9.9}\\
$[r_{55},r_{105}]$&$\varrho\le0.25$&\texttt{SMALL\_A\_n55\_105\_rho0.25}, \texttt{SUPP\_C\_r105\_rho0.25}\\
$[r_{55},r_{88}]$&$\varrho\ge6$&\texttt{BIG\_A\_n32\_82\_rho6}, \texttt{BIG\_A\_n82\_88\_rho6}\\
$[r_{88},r_{105}]$&$\varrho\ge6$&runs \texttt{AH} with \texttt{TAIL\_AH\_n32\_105\_T3}; \texttt{BIG\_A\_n32\_105\_rho9.9}\\
$[r_{55},r_{\alltop}]$&$0.25\le\varrho\le6$&runs \texttt{A} with \texttt{TAIL\_A\_*} (Section \ref{sec:run})\\\bottomrule
\end{tabular}\end{center}
\noindent The runs \texttt{C}, \texttt{CH}, \texttt{CC} are far from the path and were settled by stage 0 alone (about two minutes in
all); \texttt{flat/siv/run\_centre.sh} and \texttt{run\_centre2.sh} reproduce them.  \texttt{make\_cert\_numbers\_partial.py} computes
$r_{\alltop}$ from the logs by the rules of this proof.

\begin{theorem}[$\mu=0.526$, levels without credit; \certified]\label{thm:two}
Let $\mu=0.526$ and let $b$ be the credit function of \texttt{flat/siv/mu0526b.dat} $($linear in $\ln r$ between the nodes
$r_i$, $i=0,\dots,128$, which are the same numbers as in Theorem \ref{thm:block} for $i\le115$; $b_i=0$ for $i\le52)$.  At every
level $0<r\le r_{52}=0.6731\ldots$, for every sphere radius and every squeeze, $\Psi\ge0$ $($and $K_{\rm eff}=\Kb>0)$.
\end{theorem}
\begin{proof}
As for the levels without credit in Theorem \ref{thm:all}, with the profile of Theorem~\ref{P:thm} for this mass
($a=2.2620678312003673796\pm10^{-15}$, models on $[\frac1{16},16]$): conditions (i), (ii) for all levels $r\le r_{52}$ and all
$0<\varrho\le1.1$ (\texttt{SUPP\_D\_r52\_rho1.1}); runs, Lemma \ref{lem:tail} and Lemma \ref{lem:big} for $\varrho\ge1.1$ on the levels
$[r_5,r_{52}]$ (\texttt{D\_n5\_52\_t0\_3}, \texttt{TAIL\_D\_n5\_52\_T3}, \texttt{BIG\_D\_n5\_52\_rho15.9}) and on the centre cell
(\texttt{DC\_run\_t0\_3}, \texttt{DC\_tail\_T3}, \texttt{DC\_big\_rho15.9}); script \texttt{run\_inner.sh}, about three minutes.
\end{proof}
\noindent Status of these logs: \statustwo.

\begin{theorem}[$\mu=0.526$, levels with credit; \certified]\label{thm:twoall}
Let $\mu=0.526$ and $b$ as in Theorem \ref{thm:two}.  At every level $0<r\le r_{\alltoptwo}$ $(r_{\alltoptwo}\ge\alltoptwor)$, for every
sphere radius $R>0$ and every squeeze $t$: $D^2+2D+K_{\rm eff}>0$ on the sphere and $\Psi\ge0$, with the conventions of Theorem
\ref{thm:all}.
\end{theorem}
\begin{proof}
Levels $r\le r_{52}$: Theorem \ref{thm:two}.  Levels $r_{52}\le r\le r_{\alltoptwo}$, as for the levels with credit in Theorem
\ref{thm:all}.  All spheres with $\varrho\le0.25$ and all smaller ones: Lemmas \ref{lem:small} and \ref{lem:small2} with $\varrho_+=0.25$
(\texttt{SMALL\_B\_n52\_114\_rho0.25}); the conditions (i), (ii) are verified for all levels $r\le r_{114}$ and all $\varrho\le0.25$
(\texttt{SUPP\_D\_r114\_rho0.25}).  Spheres with $0.25\le\varrho\le10$: interval runs \texttt{B} for $0\le t\le T$ and Lemma \ref{lem:tail}
for $t\ge T$ (\texttt{TAIL\_B\_*}), with \tailtwo.  Spheres with $\varrho\ge10$: Lemma \ref{lem:big} with $\varrho_1=10$
(\texttt{BIG\_B\_n52\_96\_rho10}, \texttt{BIG\_B\_n96\_100\_rho10}).  Negative $t$ by symmetry.
\end{proof}
\begin{center}\small\setlength{\tabcolsep}{3.5pt}\begin{tabular}{lllrr}\toprule
levels ($\mu=0.526$)&$\varrho$&squeeze&cells verified by stage 0 / stage 1&time (2 cores)\\\midrule
\runtabletwo
\bottomrule
\end{tabular}\end{center}
\noindent \statustwocredit{}  A second program, \texttt{audit\_cover.py}, reads the command line and the last line of every log
(not the file names) and checks for each credit cell, and for the centre cell, that the logs cover all spheres and all
squeezes; for both masses it reproduces the accounting of Theorems \ref{thm:all}, \ref{thm:two} and \ref{thm:twoall}.

\section{The far field: technical part}\label{sec:fartech}
\emph{What this section does.}  It proves the two lemmas on radial solutions that Step 6 uses near the hedgehog's own
sphere, and it states and proves the five numerical facts (F1)--(F5).  The notation $\lambda_0$, $\lambda_1$, $m_{\rm lin}$, $Y(R)$,
$S(R)$ is that of Section~\ref{sec:far}.

\medskip
\begin{lemma}[radial solutions outside a ball; \proved]\label{lem:rad}
Let $\mu>0$, $R\ge1/\mu$, $0<f_0<\frac\pi2$, and let $\alpha,\beta,\gamma,c,\delta$ be the numbers of the band lemma (Lemma~\ref{P:lem:band}) for $r_1=R$:
\begin{gather*}\alpha=\frac{2(2+\mu^2R^2)}{R^4}+\frac43\,\frac{1+f_0^2/R^2}{R^2}+\frac2{R^4}+\frac{\mu^2}6,\qquad\beta=\frac4{R^3},\qquad\gamma=\frac{\frac43f_0^2+2}{R^2},\\
c=\alpha+\frac\beta2+2\Big(\gamma+\frac\beta2\Big)m_{\rm lin}(R)^2,\end{gather*}
$\delta=f_0^2c/\mu$; assume $4\delta<\mu$ and $4(\gamma+\frac\beta2)f_0^2<1$.  Then \eqref{eq:ode} has a solution $f$ on $[R,\infty)$ with $f(R)=f_0$, $f>0$,
$f'<0$, and
\[\Big|-\frac{f'(r)}{f(r)}-m_{\rm lin}(r)\Big|<\delta\qquad\text{for all }r\ge R;\]
in particular $f(r)\le f_0\,e^{-(\mu-\delta)(r-R)}$.
\end{lemma}
\begin{proof}
Lemma~\ref{P:lem:band} says, under the stated assumptions at a point $r_1$ with $f(r_1)=f_1>0$, $f'(r_1)<0$ and with
$u=-f'/f-m_{\rm lin}$: (i) if $u(r_1)\ge\delta_1$ then $f$ has a zero $r_2>r_1$ with $f'<0$ on $[r_1,r_2]$; (ii) if $u(r_1)\le-\delta_1$ then $f'(r_2)>0$
for some $r_2>r_1$ with $f>0$ on $[r_1,r_2]$.  The numbers $\alpha,\beta,\gamma,c$ decrease when $r_1$ increases or $f_1$ decreases, so the
assumptions hold, with $\delta_1\le\delta$, at every $r_1\ge R$ with $0<f_1\le f_0$.  For $\sigma\in[-\delta,\delta]$ let $f_\sigma$ solve \eqref{eq:ode} with $f_\sigma(R)=f_0$,
$f_\sigma'(R)=-f_0(m_{\rm lin}(R)+\sigma)$.  The set $\Sigma_+$ of those $\sigma$ for which $f_\sigma$ has a zero $r_2$ with $f_\sigma'<0$ on $[R,r_2]$ and the set
$\Sigma_-$ of those for which $f_\sigma'(r_2)>0$ at some $r_2$ with $f_\sigma>0$ on $[R,r_2]$ are open in $[-\delta,\delta]$, disjoint, and contain $\delta$ and $-\delta$
respectively; so some $\sigma$ belongs to neither.  For this $\sigma$, $f=f_\sigma$ satisfies $f>0$ and $f'<0$ as long as it exists: at a
first point with $f=0$ one would have $f'<0$ ($f=f'=0$ is excluded by uniqueness), i.e.\ $\sigma\in\Sigma_+$; at a first point with
$f'=0<f$, \eqref{eq:ode} gives $f''>0$, i.e.\ $\sigma\in\Sigma_-$.  At every $r_1\ge R$ in the interval of existence $|u(r_1)|<\delta_1\le\delta$, because
otherwise (i) or (ii), applied at $r_1$, would put $\sigma$ into $\Sigma_+$ or $\Sigma_-$.  So $f'/f$ stays bounded, the solution exists on $[R,\infty)$,
and $-f'/f\ge m_{\rm lin}-\delta>\mu-\delta$.
\end{proof}
\begin{lemma}[comparison with a radial solution; \proved]\label{lem:cmp}
In the situation of Lemma \ref{lem:rad} let $\tau=\pi-f_0$, $s=\sin\tau$, $\Omega=\{|x|>R\}$, $\Phi(x)=(\cos f(|x|),\ \sin f(|x|)\,x/|x|)$,
$M=m_{\rm lin}(R)+\delta$,
\begin{gather*}\eta=f_0^2\max\Big\{\frac{2M}R+\frac{\sqrt2}{R^2},\ \ \frac12+\frac{M^2+2/R^2}{\mu^2}+\frac{2f_0^2}{\mu^2}\Big(\frac{2M^2}{R^2}+\frac1{R^4}\Big)\Big\},\\
\varepsilon=20\,(1+\mu R)\Big[\lambda_1(\mu R)\Big(\frac{2s^2}{R^2}+\eta\Big)+R\,\delta\,\Big(1+\frac{2s^2}{R^2}\Big)\Big],\end{gather*}
and assume $\eta<1$.  Then $\Phi$ has the boundary values $(-\cos\tau,\sin\tau\,x/|x|)$, and for every $U:\overline\Omega\to S^3$ of finite energy with the
boundary values $(-\cos\tau,\sin\tau\,n)$, $n$ the labels with squeeze $t$ and dipole $m$,
\[E_\Omega(U)\ \ge\ E_\Omega(\Phi)-(1+\varepsilon)\,S(R)\,m^2 .\]
\end{lemma}
\begin{proof}
\emph{Step 1: an exact expansion.}  $\Phi$ is smooth on $\overline\Omega$, its derivatives decay exponentially, and it is a critical point
of $E_\Omega$ among $S^3$-valued maps with respect to variations with compact support in $\Omega$: \eqref{eq:ode} is the Euler--Lagrange
equation of the energy restricted to maps of the form $(\cos f(|x|),\sin f(|x|)x/|x|)$, and these are the fixed points of an
isometric action of $O(3)$ that leaves $E$ invariant (symmetric criticality).  Let $\zeta=U-\Phi$ (with values in $\mathbb R^4$),
$A_{ij}=\partial_i\Phi\wedge\partial_j\Phi$, $T_{ij}=\partial_i\Phi\wedge\partial_j\zeta+\partial_i\zeta\wedge\partial_j\Phi$, $C_{ij}=\partial_i\zeta\wedge\partial_j\zeta$.  Then $|\dd U|^2=|\dd\Phi|^2+2\,\dd\Phi\!:\!\dd\zeta+|\dd\zeta|^2$,
$2\mu^2(1-U_0)=2\mu^2(1-\Phi_0)-2\mu^2\zeta_0$, and
\[\sum_{i<j}|A_{ij}+T_{ij}+C_{ij}|^2\ \ge\ \sum_{i<j}|A_{ij}|^2+2\sum_{i<j}A_{ij}\cdot T_{ij}-\sqrt2\,|\Lambda^2\dd\Phi|\,|\dd\zeta|^2,\]
because $2A\cdot C\ge-2|A||C|$ and $\sum_{i<j}|C_{ij}|^2\le\frac12|\dd\zeta|^4$.  So
$E_\Omega(U)\ge E_\Omega(\Phi)+\ell(\zeta)+\int_\Omega(1-\sqrt2|\Lambda^2\dd\Phi|)|\dd\zeta|^2$ with the linear functional
$\ell(\zeta)=\int_\Omega2\,\dd\Phi\!:\!\dd\zeta+2\sum_{i<j}A_{ij}\cdot T_{ij}-2\mu^2\zeta_0$.  Integration by parts (all terms are integrable: $\zeta$ is bounded,
$\dd\zeta\in L^2$, $\zeta_0\in L^1$ and $|\zeta|^2\in L^1$ because $1-U_0$ and $1-\Phi_0$ are integrable, and the boundary terms at infinity vanish) gives
$\ell(\zeta)=\int_\Omega\mathcal L\cdot\zeta+\int_{\partial\Omega}\mathcal N\cdot\zeta\,\dd A$, where
$\mathcal L$ is the unconstrained gradient of the energy at $\Phi$.  By criticality $\mathcal L$ is normal to the sphere, $\mathcal L=\lambda\Phi$ with
$\lambda=\mathcal L\cdot\Phi=2|\dd\Phi|^2+4|\Lambda^2\dd\Phi|^2-2\mu^2\Phi_0$ (use $\Phi\cdot\partial_i\Phi=0$; the three parts of the energy are homogeneous of degree
$2$, $4$ and, in $\Phi_0$, $1$).  Since $|U|=|\Phi|=1$, $\Phi\cdot\zeta=-\frac12|\zeta|^2$.  Hence
\begin{multline}\label{eq:exp}
E_\Omega(U)\ \ge\ E_\Omega(\Phi)+\int_{\partial\Omega}\mathcal N\cdot\zeta\,\dd A\\
+\int_\Omega\Big[\big(1-\sqrt2|\Lambda^2\dd\Phi|\big)|\dd\zeta|^2+\big(\mu^2\Phi_0-|\dd\Phi|^2-2|\Lambda^2\dd\Phi|^2\big)|\zeta|^2\Big]\dd x .
\end{multline}
\emph{Step 2: the coefficients.}  By Lemma \ref{lem:rad}, $0<f\le f_0$ and $|f'|\le Mf$ on $[R,\infty)$.  So $|\dd\Phi|^2=f'^2+2\sin^2f/r^2\le f_0^2(M^2+2/R^2)$,
$|\Lambda^2\dd\Phi|^2=2f'^2\sin^2f/r^2+\sin^4f/r^4\le f_0^4(2M^2/R^2+1/R^4)$, $\Phi_0=\cos f\ge1-\frac12f_0^2$, and the integrand of \eqref{eq:exp} is at
least $(1-\eta)(|\dd\zeta|^2+\mu^2|\zeta|^2)$.  Dropping the component $\zeta_0$ and using the Dirichlet principle for the other three,
which lie in $H^1(\Omega)$ and have the boundary values $s\,(n-x/|x|)$,
\[\int_\Omega(|\dd\zeta|^2+\mu^2|\zeta|^2)\ \ge\ \mathcal Q:=s^2R\sum_\ell\lambda_\ell(\mu R)\,\|P_\ell(n-x/|x|)\|^2_{L^2(S^2)} .\]
Let $\chi=\chi(t)=1-\frac1{4\pi}\int_{S^2}n\cdot\frac x{|x|}$.  As $x/|x|$ is purely $\ell=1$, $\mathcal Q=s^2R\,[\sum_\ell\lambda_\ell c_\ell-4\pi\lambda_1+8\pi\lambda_1\chi]$, and by the
proof of Lemma \ref{lem:ext}
\begin{equation}\label{eq:Qd}\mathcal Q\ \ge\ 8\pi R\,\lambda_1(\mu R)\,s^2\chi-S(R)\,m^2 .\end{equation}
\emph{Step 3: the boundary term.}  With the outward normal $-x/|x|$ of $\Omega$, $\int_\Omega2\,\dd\Phi\!:\!\dd\zeta$ contributes $-2\,\partial_r\Phi\cdot\zeta$ to
$\mathcal N\cdot\zeta$.  For the Skyrme term, $\sum_{i<j}A_{ij}\cdot T_{ij}=\sum_j\Sigma_j\cdot\partial_j\zeta$ with
$\Sigma_j=\sum_{i\ne j}[\,|\partial_i\Phi|^2\partial_j\Phi-(\partial_i\Phi\cdot\partial_j\Phi)\,\partial_i\Phi\,]$, and in the radial direction $\Sigma_r=(2\sin^2f/r^2)\,\partial_r\Phi$, because the tangential
derivatives of $\Phi$ are orthogonal to $\partial_r\Phi$ and have squared length $\sin^2f/r^2$ each.  So $\mathcal N=-2(1+2s^2/R^2)\,\partial_r\Phi$ on $\partial\Omega$.
There $\zeta=(0,\,s\,(n-x/|x|))$ and $\partial_r\Phi=f'(R)\,(-\sin f_0,\cos f_0\,x/|x|)$, so
$\mathcal N\cdot\zeta=-2(1+2s^2/R^2)\,|f'(R)|\cos f_0\;s\,(1-n\cdot x/|x|)\le0$, and with $|f'(R)|\le Mf_0$, $f_0\cos f_0\le\sin f_0=s$, $RM=\lambda_1(\mu R)+R\delta$:
\[\int_{\partial\Omega}\mathcal N\cdot\zeta\,\dd A\ \ge\ -8\pi R\,s^2\chi\,\Big(1+\frac{2s^2}{R^2}\Big)\big(\lambda_1(\mu R)+R\,\delta\big).\]
\emph{Step 4.}  From \eqref{eq:exp}, \eqref{eq:Qd} and Step 3,
\[E_\Omega(U)-E_\Omega(\Phi)\ \ge\ -(1-\eta)\,S(R)\,m^2-8\pi R\,s^2\chi\,\Big[\Big(1+\frac{2s^2}{R^2}\Big)(\lambda_1+R\delta)-(1-\eta)\lambda_1\Big],\]
and the bracket is at most $\lambda_1(2s^2/R^2+\eta)+R\delta(1+2s^2/R^2)$.  Since $8\pi Rs^2=2(1+\mu R)\,S(R)$, the lemma follows from
\begin{equation}\label{eq:chi}\chi(t)\ \le\ 10\,m(t)^2\qquad(t\ge0).\end{equation}
With the position cosine $x$, the label cosine $y=(x\cosh t-\sinh t)/u$ and $u=\cosh t-x\sinh t$ one has
$n\cdot x/|x|=xy+(1-x^2)/u$, and an elementary integration gives $\chi=1-(t+\sinh t)/(\sinh t\,(\cosh t+1))<1$.  Next, $\chi\le\frac12t^2$, because
$1-n\cdot x/|x|=1-\cos(\alpha-\Theta)\le\frac12(\alpha-\Theta)^2$ and $0\le\alpha-\Theta\le t$ ($\partial_t\alpha=\sin\alpha$).  Finally
$x-y=\sinh t\,(1-x^2)/u\ge\sinh t\,e^{-t}(1-x^2)$, and the mean of $x-y$ over the sphere is $m$, so $m\ge\frac13(1-e^{-2t})$.  For $t\le\frac12$
this gives $m\ge\frac13t$ and $\chi\le\frac92m^2$; for $t\ge\frac12$, $m\ge m(\frac12)=0.3226\ldots$ and $\chi<1<10\,m^2$.
\end{proof}
\noindent In Lemma \ref{lem:cmp} nothing is assumed about the size of $U-\Phi$; the error terms are proportional to $m^2$ because the
expansion is made around an exact solution.

\emph{The last level.}  Let $(\mu,r_*)=(1,r_{105})$ or $(0.526,r_{100})$, $\tau_*=g(r_*)$, $s=\sin\tau_*$, $f_*=\pi-\tau_*$, and let $b_*=b(r_*)$ be the value of
the credit function of Theorem \ref{thm:block} resp.\ Theorem \ref{thm:two} at this node.  For a sphere of radius $R$ at the level $\tau_*$, $v=\frac{4\pi}3R^3$, put
\[\mathrm{Cal}(R)=E(H)-S_0(\tau_*,v)=\big[E(H)-E_*(\tau_*)\big]+\int_{v_*(\tau_*)}^{v}\bar\kappa(\tau_*,v')\,\dd v',\quad\ B_*(R)=\tfrac98\,b_*W(R/r_*) .\]
The bracket is the energy of $H$ outside the ball of radius $r_*$; $\mathrm{Cal}$ and $B_*$ increase with $R$ ($\bar\kappa>0$).  Spheres are
parametrised as in Section \ref{sec:coord}: $R(\varrho)=s/q(\varrho)$, which increases with $\varrho$; for $\varrho>r_Y$ the sphere lies above
$\varrho_\Gamma$, $\bar\kappa=\kappa(\varrho)$ and $\dd v=4\pi s^3\varphi_1/(\varrho\,q^4)\,\dd\varrho$ (because $q'=-\varphi_1/\varrho$).  By Lemma \ref{lem:ext}, $\mathrm{Cal}(r_*)\ge Y(r_*)$:
the Yukawa bound alone cannot settle the spheres near the hedgehog's own, and there Lemma \ref{lem:cmp} is used.
\begin{proposition}[far-field numbers; \certified]\label{prop:far}
For each of the two masses, with the numbers $\varrho_s\le\varrho_m<r_*<\varrho_b\le r_N$ of Table \ref{tab:far} $(r_N$ is the end of the profile models of
Theorem~\ref{P:thm:props}(6)$)$:
\begin{enumerate}
\item[\rm(F1)] $E(H)-E_*(\tau_*)\le\bar E$;
\item[\rm(F2)] $\mathrm{Cal}(R(\varrho_s))\le0$;
\item[\rm(F3)] $Y(R)-\mathrm{Cal}(R)\ge\max\{0,\,S(R)-B_*(R)\}$ for $R=R(\varrho)$, $\varrho_s\le\varrho\le\varrho_m$;
\item[\rm(F4)] with $R_m\le R(\varrho_m)$ and $R_b\ge R(\varrho_b)$ as in the table: the hypotheses of Lemmas \ref{lem:rad} and \ref{lem:cmp} hold for
$f_0=f_*$ and every $R\ge R_m$; the number $\varepsilon$ of Lemma \ref{lem:cmp} is at most $\bar\varepsilon$ for $R_m\le R\le R_b$; and
$B_*(R)\ge(1+\bar\varepsilon)\,S(R)$ for $R=R(\varrho)$, $\varrho_m\le\varrho\le\varrho_b$;
\item[\rm(F5)] $\mathrm{Cal}(R)\le4\pi s^2R\,(\mu R+1)$ for all $R\ge R(\varrho_b)$.
\end{enumerate}
\end{proposition}
\begin{table}[ht]\caption{The numbers of Proposition \ref{prop:far}, from the logs \texttt{FARFIELD\_A\_n105.log} and \texttt{FARFIELD\_B\_n100.log},
rounded in the safe direction.  $R_s\le R(\varrho_s)$, $R_m\le R(\varrho_m)$, $R_b\ge R(\varrho_b)$; $(x)_+=\max\{0,x\}$; $\delta_N$ bounds the
half-width of the band of Theorem~\ref{P:thm}(2) at $r_N$.}\label{tab:far}
\begin{center}\small\setlength{\tabcolsep}{3.5pt}\begin{tabular}{lll}\toprule
&$\mu=1$&$\mu=0.526$\\\midrule
last level $r_*$&$r_{105}=9.52831\ldots$&$r_{100}=7.42065\ldots$\\
$s=\sin\tau_*\ge$&$1.5100241\cdot10^{-5}$&$0.0034393636$\\
$f_*=\pi-\tau_*\le$&$1.5100242\cdot10^{-5}$&$0.0034393705$\\
$b_*/s^2$&$50.7493$&$33.8843$\\
$\varrho_s,\ \varrho_m,\ \varrho_b$&$8.8,\ 8.8,\ 9.9$&$5.42,\ 6.82,\ 8.22$\\
$R_s,\ R_m,\ R_b$&$3.89265,\ 3.89265,\ 14.9702$&$1.28535,\ 4.48933,\ 14.1450$\\
$r_N$, $\delta_N$&$10$, $2.1\cdot10^{-11}$&$16$, $2.8\cdot10^{-11}$\\
\midrule
(F1)\ \ $\bar E$&$2.90304\cdot10^{-7}\ (\le1273.17\,s^2)$&$0.00573424\ (\le484.752\,s^2)$\\
(F1)\ \ bound of $|e_N|$ in the tail lemma&$5.8\cdot10^{-20}$&$6.5\cdot10^{-19}$\\
(F2)\ \ lower sum over $[\varrho_s,r_*]$&$3.05557\cdot10^{-7}\ (\ge1340.06\,s^2)$&$0.00726002\ (\ge613.736\,s^2)$\\
(F3)\ \ smallest $[Y-\mathrm{Cal}-(S-B_*)_+]/Y$&(trivial: $\varrho_s=\varrho_m$)&$\ge0.162$\\
(F4)\ \ $\delta\le$,\ \ $\eta\le$&$2.32\cdot10^{-10}$,\ \ $5.36\cdot10^{-10}$&$7.60\cdot10^{-6}$,\ \ $3.86\cdot10^{-5}$\\
(F4)\ \ $M\le$,\ \ $\lambda_1(\mu R_b)\le$&$1.310$,\ \ $16.04$&$0.8151$,\ \ $8.559$\\
(F4)\ \ $\bar\varepsilon$&$4.01\cdot10^{-6}$&$0.0756$\\
(F4)\ \ smallest $B_*/((1+\bar\varepsilon)S)$&$\ge1.65$&$\ge1.20$\\
(F5)\ \ $\mathrm{Cal}(R(\varrho_b))\le$&$6.13951\cdot10^{-7}\ (\le2692.56\,s^2)$&$0.0151447\ (\le1280.28\,s^2)$\\
(F5)\ \ $4\pi s^2R(\mu R+1)$ at $R(\varrho_b)$, $\ge$&$6.85038\cdot10^{-7}\ (\ge3004.32\,s^2)$&$0.0177468\ (\ge1500.25\,s^2)$\\
(F5)\ \ $\Theta\le$&$0.23009$&$0.077513$\\
(F5)\ \ $r_Nf(r_N)\Theta\le$&$2.0563\cdot10^{-5}$&$1.9327\cdot10^{-5}$\\
(F5)\ \ $2\mu s(1-f(r_N)^2/6)\ge$&$3.0200\cdot10^{-5}$&$0.0036182$\\
\bottomrule
\end{tabular}\end{center}
\end{table}
\begin{proof}
Interval arithmetic with the profile models of Theorem~\ref{P:thm:props}(6), mode \texttt{farfield} of the program; all sums have $400$ cells per
interval.  (F1): the energy density of $H$ is $4\pi r^2[(1+2D_*)p^2+2D_*+D_*^2+2\mu^2(1+\cos g)]$; an upper
Riemann sum on $[r_*,r_N]$, and for $r>r_N$ Lemma~\ref{P:lem:tail}: the energy outside $r_N$ is $4\pi[r_N^2f(r_N)p(r_N)+e_N]$ with
the bound of $|e_N|$ in the table.  (F2): a lower Riemann sum of $4\pi s^3\int_{\varrho_s}^{r_*}\kappa\varphi_1/(\varrho q^4)\,\dd\varrho$ is at least $\bar E$, and
$\varrho_s>r_Y$.  (F3): on each cell of $[\varrho_s,\varrho_m]$, $\mathrm{Cal}$ is at most $\bar E$ minus the lower sum from the upper end of the cell to $r_*$, and $Y$, $S$,
$B_*$ are monotone in $R$; for $\mu=1$, where $\varrho_s=\varrho_m$, (F3) follows from (F2) and (F4).  (F4): $\delta$, $M$, $\eta$ decrease and $\lambda_1(\mu R)$, $1+\mu R$ increase with $R$, so the hypotheses are checked at $R_m$
and $\bar\varepsilon=20(1+\mu R_b)[\lambda_1(\mu R_b)(2s^2/R_m^2+\eta)+R_b\,\delta\,(1+2s^2/R_m^2)]$ with $\delta$, $\eta$ at $R_m$; the last inequality is verified on cells.
(F5): an upper Riemann sum gives $\mathrm{Cal}(R(\varrho_b))\le\bar E+4\pi s^3\int_{r_*}^{\varrho_b}\kappa\varphi_1/(\varrho q^4)\,\dd\varrho\le4\pi s^2R(\mu R+1)$ at $R=R(\varrho_b)$.
For larger spheres compare the derivatives with respect to the volume:
that of $\mathrm{Cal}$ is $\kappa(\varrho)$, that of $4\pi s^2R(\mu R+1)$ is $s^2(2\mu R+1)/R^2=2\mu s\,q(\varrho)+q(\varrho)^2$.  On $[\varrho_b,r_N]$ the inequality
$\kappa\le2\mu sq+q^2$ is verified on cells.  For $\varrho\ge r_N$, with $f_N=f(r_N)$ and $m^+=m_{\rm lin}(r_N)+\delta_N\ge p/f$ (Theorem~\ref{P:thm}(2)),
$\kappa-D_*\le(1+2D_*)p^2-2\mu^2(1-\cos f)\le f^2\Theta$ with $\Theta=(1+2f_N^2/r_N^2)(m^+)^2-\mu^2(1-\frac1{12}f_N^2)$, while
$2\mu s\,q\ge2\mu s\,f(1-\frac16f_N^2)/\varrho$; as $\varrho f(\varrho)$ decreases, it suffices that $r_Nf_N\Theta\le2\mu s(1-\frac16f_N^2)$.
\end{proof}

\part*{Part III. The hedgehog profile}
\addcontentsline{toc}{part}{Part III. The hedgehog profile}
\section{A rigorous enclosure of the profile and the energy of the massive hedgehog}\label{app:profile}
\emph{What this part does.}  It proves that the profile equation has a solution with the boundary values of the
hedgehog for $\mu=1$ and $\mu=0.526$, encloses this solution and its energy, and proves the sign conditions that the
calibration needs (facts (i)--(iv) of Section~\ref{sec:prof}).  The method is a rigorous numerical integration of the
equation for a whole interval of slopes at the centre, together with an analytic lemma that decides, from the values at
a finite radius $r_N$, whether a solution overshoots or turns back.  The text is taken from the technical version of this
work with small editorial changes.

\subsection{Statement}
With $g=\pi-f$ and $p=g'$ the profile equation is
\begin{equation}\label{P:eq:ode}
(r^2+2\sin^2g)\,g''+2rg'+\sin2g\,\Big(g'^2-1-\frac{\sin^2g}{r^2}\Big)+\mu^2r^2\sin g=0 ,
\end{equation}
and the energy of the hedgehog is $E=4\pi\int_0^\infty\big[r^2p^2+2\sin^2g\,p^2+2\sin^2g+\sin^4g/r^2+2\mu^2r^2(1+\cos g)\big]\dd r$.
For $a>0$ there is exactly one solution with $g(r)=ar+O(r^3)$ at the centre, and it depends continuously on $a$
(standard for this singular initial-value problem; used, not reproved here).

\begin{theorem}[\certified]\label{P:thm}
Let $(\mu,a_0,\rho,r_N)$ be one of the rows of Table~\ref{P:tab}.  There is $a_*\in[a_0-\rho,a_0+\rho]$ such that the solution
$g$ of \eqref{P:eq:ode} with $g\sim a_*r$ exists on $(0,\infty)$ and satisfies $0<g<\pi$, $g'>0$, $g\to\pi$.  Moreover, with $f=\pi-g$:
\begin{enumerate}
\item at each of the step ends between $r=\frac1{16}$ and $r_N$ the point $(g(r),g'(r))$ lies in the box listed in the data
file (largest widths in Table~\ref{P:tab});
\item for $r\ge r_N$: $\ \big|-f'/f-m_{\rm lin}(r)\big|<\delta(r)$ with $m_{\rm lin}=\mu\big[1-\frac1{\mu r+1}+\frac2{\mu r}\big]$ and
$\delta(r)\le\delta(r_N)\,f(r)^2/f(r_N)^2$, $\delta(r_N)$ as in the table; in particular $f(r)\le f(r_N)\,e^{-\mu(r-r_N)}$;
\item the energy lies in the interval of the table.
\end{enumerate}
\end{theorem}

\begin{table}[h]\centering\small
\begin{tabular}{lcc}\toprule
&$\mu=1$&$\mu=0.526$\\\midrule
$a_0$&\azeroone&\azerotwo\\
$\rho$&$\rhoone$&$\rhotwo$\\
$r_N$&\rNone&\rNtwo\\
$f(r_N)\in$&\fNone&\fNtwo\\
$u=p/f-m_{\rm lin}$ at $r_N$ for $a_0-\rho$&\uminusone&\uminustwo\\
$u$ at $r_N$ for $a_0+\rho$&\uplusone&\uplustwo\\
band half-width $\delta(r_N)$&\deltaone&\deltatwo\\
largest width of the $g$-boxes, $p$-boxes&\widthsone&\widthstwo\\
$E/12\pi^2\in$&\Eone&\Etwo\\
$r_Y$ (zero of $Y$) $\in$&\rYone&\rYtwo\\
$r_i$ (zero of $\partial_D^2h_K$ at $D_*$) $\in$&\rione&\ritwo\\
steps (centre $+$ mean-value integrator); time&\stepsone&\stepstwo\\\bottomrule
\end{tabular}
\caption{The certified runs ($50$ decimal digits, Taylor order $24$).  Super- and subscripts are the upper and lower
ends of an interval.  For comparison, floating point (shooting with \texttt{scipy}, energy integrated as a third unknown,
tail from Lemma~\ref{P:lem:tail}): $E/12\pi^2=1.41622346613$ for $\mu=1$ and $1.30766518607$ for $\mu=0.526$.}\label{P:tab}
\end{table}

\begin{theorem}[\certified]\label{P:thm:props}
Let $f$ be the solution of Theorem~\ref{P:thm} for one of the two masses, $p=-f'$, $q=\sin f/r$, $D_*=q^2$,
\begin{gather*}K=(1+2D_*)p^2-2D_*-D_*^2,\qquad\kappa=K-2\mu^2(1-\cos f),\\ Y=D_*^2-D_*-\kappa,\qquad h_K(D)=2\sqrt{(1+2D)(D^2+2D+K)} .\end{gather*}
Then on $(0,\infty)$:
\begin{enumerate}
\item[\rm(P1)] $q+p\cos f>0$; equivalently $q'<0$, so $q$ decreases strictly from $a_*$ to $0$;
\item[\rm(P2)] $p>q$;
\item[\rm(3)] $\kappa'<0$ and $\kappa>0$;
\item[\rm(4)] $Y'<0$ wherever $Y\ge0$; hence $\{Y\ge0\}=(0,r_Y]$, with $r_Y$ in the interval of Table~\ref{P:tab};
\item[\rm(5)] $\partial_D^2h_K(D_*)>0$ for $r<r_i$ and $<0$ for $r>r_i$, with $r_i$ in the interval of Table~\ref{P:tab};
\item[\rm(6)] on each step $[r_k,r_k+h_k]$ of the integrator between $\frac1{16}$ and $r_N$,
$g(r_k+t)\in\sum_{j\le12}G_jt^j+R\,t^{13}$ for $0\le t\le h_k$, and likewise $g'$, with the intervals $G_j$, $R$ of the data file.
\end{enumerate}
\end{theorem}
(P1), (P2), $\kappa>0$ and (4) are the hypotheses of Lemma~\ref{lem:Z}; (5) separates the levels at which a
squeeze of the hedgehog's own sphere costs energy $(r<r_i)$ from those at which it saves energy $(r>r_i)$, see
Figure~\ref{fig:jensen}; (6) is the input of the interval computations of Part~II (the models are read by
\texttt{flat/profile\_oracle.py} and exported to the verifier by \texttt{flat/siv/export\_models.py}).

\subsection{Method}
\emph{(a) Centre.}  Put $q=\sin g/r$, $e=g'-q$, $\gamma=1-\cos g$ and $w=2q/(1+2q^2)$, so that $p=q+e$.  A direct
computation shows that \eqref{P:eq:ode} is equivalent to
\[q'=\frac{e-p\gamma}r,\qquad(r^3e)'=r^2G-\frac{\mu^2}2\,r^4w,\qquad g'=p,\qquad G=\gamma\,(p-w)+w\,\big(\gamma\,(2qe+e^2)-e^2\big).\]
For a solution with $g\sim ar$ at the centre we have $q\to a$, $e\to0$, and
\[r^3e=\int_0^rs^2\Big(G-\frac{\mu^2}2\,s^2w\Big)\dd s,\qquad q=a+\int_0^r\frac{e-p\gamma}s\,\dd s,\qquad g=\int_0^rp\,\dd s .\]
Let $w_0=2a/(1+2a^2)$, $G_0=a^3(2a^2-1)/(2(1+2a^2))$, $e_2=(G_0-\frac{\mu^2}2w_0)/5$ and $q_2=(a^3/2-e_2)/2$.  Since
$|G|\le C(s^2+e^2)$, the first identity gives $e=O(r^2)$, and then $e/r^2\to e_2$ and $(q-a)/r^2\to-q_2$.  Now suppose that
$0\le e\le\bar e\,s^2$ and $a-\bar q\,s^2\le q\le a$ for $0<s\le r$, where $r\le r_1$, $\bar e=1.001\,e_2$ and $\bar q=1.001\,q_2$.  Then
$p$, $g/s$, $\gamma/s^2$ and $w$ lie in explicit intervals, so there are computable constants with
$G_l\le(G-\frac{\mu^2}2s^2w)/s^2\le G_h$ and $Q_l\le(e-p\gamma)/s^2\le Q_h$, and the integral identities give
$G_ls^2/5\le e\le G_hs^2/5$ and $Q_ls^2/2\le q-a\le Q_hs^2/2$.  The program (\texttt{centre} in \texttt{flat/cert\_massive.py})
checks in interval arithmetic, with the whole interval of slopes as $a$, that
\[G_h/5<\bar e,\qquad G_l>0,\qquad Q_h<0,\qquad-Q_l/2<\bar q\]
for $r_1=2^{-19}$ $(\mu=1)$ resp.\ $r_1=2^{-17}$ $(\mu=0.526)$.  So the supposed bounds improve themselves strictly, and by
continuity they hold on all of $(0,r_1]$.  They give $q>0$ and $e>0$ there (hence $p>q$), and a box for
$(q,r^3e,g)$ at $r_1$ of width $O(r_1^4)$.

The same inequalities give the existence of a solution with the slope $a$: the set of continuous triples $(q,e,g)$ on
$[0,r_1]$ that satisfy the bounds just derived (and the corresponding bounds for $g$) is convex and closed, the
right-hand sides of the three integral identities map it into itself, and this map is compact; by Schauder's theorem it
has a fixed point.  For a fixed point $(rq-\sin g)'=q+rq'-p\cos g=0$, so $q=\sin g/r$, and $g$ solves \eqref{P:eq:ode}
with $g\sim ar$.

From $r_1$ to $r_c=\frac1{16}$ the plain interval Taylor method is used: order $24$ in $r$ for $(q,r^3e,g)$ and the
energy inside the ball of radius $r$; steps $h\le r/32$; an a priori enclosure $B$ of the solution over the step from the
Picard operator ($Y_0+[0,h]\,F([r_0,r_0+h],B)\subset B$); Taylor coefficients by power-series arithmetic with interval
coefficients; the Lagrange remainder evaluated on $B$.  This is done for the slope interval and for its two end points
separately.  On every step $q>0$, $r^3e\ge0$ (hence $p>0$) and $0<g<\pi$ are checked on the a priori box.

\emph{(b) Mean-value integrator on $[r_c,r_N]$.}  The plain interval method is useless on this range: measured for
$\mu=1$, it widens an enclosure by $5\cdot10^9$ between $r=0.05$ and $r=3.4$ and by $e^{2.1}$ per unit radius beyond.
Instead the image of a box is kept as $\hat y_k+A_k[S_k]$ with a point $\hat y_k$, a point matrix $A_k$ and an interval
vector $[S_k]$.  For one step $\varphi$ of length $h$: $\varphi(y)\in\varphi(\hat y_k)+[J](y-\hat y_k)$, where $[J]$ encloses
the Jacobian of $\varphi$ on the hull of all tracked sets; $[J]$ is obtained from the variational equation by the Taylor
method (dual numbers on power series with interval coefficients, a priori boxes from the Picard operator, Lagrange
remainders on these boxes).  Then $\hat y_{k+1}$ is the midpoint of the enclosure of $\varphi(\hat y_k)$, $A_{k+1}$ the
midpoint of $[J]A_k$, and $[S_{k+1}]=(A_{k+1}^{-1}[J]A_k)[S_k]+A_{k+1}^{-1}(\varphi(\hat y_k)-\hat y_{k+1})$.  Three sets are
carried: the box of the slope interval and the boxes of its end points.  The energy integral over $(0,r]$ is advanced with
the Taylor expansion of the density on the hull.  On the a priori box of every step, $p>0$ and $0<g<\pi$ are checked.
Widths now grow as the true dynamics dictates (Table~\ref{P:tab}).

\emph{(c) Deciding the side of an end point at $r_N$.}
\begin{lemma}[band; \proved]\label{P:lem:band}
Let $r_1\ge1/\mu$ and let $f$ solve \eqref{P:eq:ode} near $r_1$ with $0<f(r_1)=:F$, $f'(r_1)<0$.  Put $m=-f'/f$, $u=m-m_{\rm lin}$,
\begin{gather*}\alpha=\frac{2(2+\mu^2r_1^2)}{r_1^4}+\frac43\,\frac{1+F^2/r_1^2}{r_1^2}+\frac2{r_1^4}+\frac{\mu^2}6,\qquad\beta=\frac4{r_1^3},\qquad
\gamma=\frac{\frac43F^2+2}{r_1^2},\\ c=\alpha+\tfrac\beta2+2\big(\gamma+\tfrac\beta2\big)m_{\rm lin}(r_1)^2,\end{gather*}
$\delta=F^2c/\mu$, and assume $4\delta<\mu$, $4(\gamma+\frac\beta2)F^2<1$.
{\rm(i)} If $u(r_1)\ge\delta$, then $f$ has a zero $r_2>r_1$ with $f'<0$ on $[r_1,r_2]$.
{\rm(ii)} If $u(r_1)\le-\delta$, then there is $r_2>r_1$ with $f'(r_2)>0$ and $f>0$ on $[r_1,r_2]$.
\end{lemma}
\begin{proof}
From \eqref{P:eq:ode}, $m'=m^2-N/(r^2+2\sin^2f)$ with $N=2rm+\frac{\sin2f}f\big(1+\frac{\sin^2f}{r^2}-m^2f^2\big)+\mu^2r^2\frac{\sin f}f$.
For the linearised equation $N_0=2rm+2+\mu^2r^2$, the denominator is $r^2$, and $m_{\rm lin}$ is a solution
(it is the logarithmic derivative of $e^{-x}(x+1)/x^2$, $x=\mu r$).  Hence
\[u'=\lambda u+u^2+\varepsilon,\qquad\lambda=2m_{\rm lin}-\tfrac2r=2\mu\big(1+\tfrac1{x(x+1)}\big)\ge2\mu,\qquad
\varepsilon=\frac{2\sin^2f\,N_0-(N-N_0)\,r^2}{r^2\,(r^2+2\sin^2f)} .\]
With $|\frac{\sin2f}f-2|\le\frac43f^2$, $|\frac{\sin f}f-1|\le\frac16f^2$, $\sin^2f\le f^2$ one finds, for $m\ge0$,
$|\varepsilon|\le f^2(\alpha+\beta m+\gamma m^2)\le f^2\big(\alpha+\frac\beta2+(\gamma+\frac\beta2)m^2\big)$, where $\alpha,\beta,\gamma$ are evaluated at the
current $r$ and $f$; they decrease in $r$ and increase in $f$, as does $m_{\rm lin}$ in $r$.

(i) As long as $u\ge\delta$: $m>0$, so $f$ decreases and the constants stay below their values at $r_1$; with
$m^2\le2m_{\rm lin}^2+2u^2$, $|\varepsilon|\le F^2c+2(\gamma+\frac\beta2)F^2u^2\le\frac12\lambda u+\frac12u^2$.  So
$u'\ge\frac12\lambda u+\frac12u^2>0$: $u$ stays above $\delta$ and blows up at a finite $r_2$.  Then $\int^{r_2}m=\infty$, i.e.\ $f(r_2)=0$,
with $f'=-mf<0$ before and $f'(r_2)\ne0$ by uniqueness.

(ii) While $0\le m\le m_{\rm lin}-\delta$: $f$ decreases, $|\varepsilon|\le F^2c$, and $u'\le-|u|(\lambda-|u|)+F^2c$.  The concave function
$|u|(\lambda-|u|)$ on $[\delta,m_{\rm lin}]$ is at least $\min\{\delta(2\mu-\delta),\,m_{\rm lin}(m_{\rm lin}-\frac2r)\}\ge\min\{\frac74F^2c,\frac{\mu^2}2\}>F^2c$
(as $m_{\rm lin}-\frac2r=\frac{\mu x}{x+1}\ge\frac\mu2$ and $F^2c=\mu\delta<\mu^2/4$).  So $u$ decreases at a rate bounded away from
zero until $m=0$; there $m'=-N/(r^2+2\sin^2f)<0$, so $m<0$, i.e.\ $f'>0$, immediately after.
\end{proof}

\emph{(d) The bracket.}
\begin{proposition}[\proved]\label{P:prop:bracket}
Let $A=[a^-,a^+]$ and $r_N\ge1/\mu$.  Suppose that for every $a\in A$ the solution satisfies $0<g<\pi$, $g'>0$ on $(0,r_N]$ and
$f(r_N)<\pi/2$, that the solution with slope $a^-$ satisfies the hypothesis of Lemma~\ref{P:lem:band}{\rm(ii)} at $r_N$ and the
solution with slope $a^+$ that of {\rm(i)} (or the other way round).  Then some $a_*\in A$ gives a solution with $f>0$,
$f'<0$ on $(0,\infty)$ and $f\to0$, and $|u(r)|<\delta(r)$ for all $r\ge r_N$.
\end{proposition}
\begin{proof}
Let $A^+$ be the set of $a\in A$ for which there is $r_2>r_N$ with $f(r_2)<0$ and $f'<0$ on $[r_N,r_2]$, and $A^-$ the set
for which there is $r_2>r_N$ with $f'(r_2)>0$ and $f>0$ on $[r_N,r_2]$.  Both are open in $A$ (continuous dependence on
compact intervals, strict inequalities) and they are disjoint.  By Lemma~\ref{P:lem:band} the end points lie in different
sets, so some $a_*$ lies in neither.  For $a_*$ let $R=\sup\{r\ge r_N:\ f>0,\ f'<0$ on $[r_N,r)\}$.  If $R<\infty$ then either
$f(R)=0$, and $f'(R)<0$ by uniqueness, so $a_*\in A^+$; or $f(R)>0=f'(R)$, and then by \eqref{P:eq:ode}
$f''(R)=[\sin2f\,(1+\sin^2f/R^2)+\mu^2R^2\sin f]/(R^2+2\sin^2f)>0$ because $0<f(R)<\pi/2$, so $a_*\in A^-$.  Hence $R=\infty$.
A positive decreasing solution has a limit $L<\pi/2$; if $L>0$ then by \eqref{P:eq:ode} $f''\ge c>0$ for large $r$ wherever
$|f'|\le1$, which is incompatible with $f'<0$ and $f$ bounded.  The bound on
$u$ is the contrapositive of Lemma~\ref{P:lem:band} applied at $r$.
\end{proof}

\emph{(e) Energy beyond $r_N$.}
\begin{lemma}[\proved]\label{P:lem:tail}
Let $f$ be as in Proposition~\ref{P:prop:bracket}, $F=f(r_N)$, $M=m_{\rm lin}(r_N)+\delta(r_N)$.  Then the energy in $r>r_N$ equals
$4\pi\,[\,r_N^2\,f(r_N)\,|f'(r_N)|+\varrho\,]$ with
\[|\varrho|\le F^4\Big[\big(c_3+2M^2+\tfrac23+\tfrac1{r_N^2}\big)\frac1{4\mu}+\frac{\mu^2}4\Big(\frac{r_N^2}{4\mu}+\frac{r_N}{8\mu^2}+\frac1{32\mu^3}\Big)\Big],\]
$c_3=2c_2+2M^2+\frac43+\frac2{r_N^2}$, $c_2=\frac{2M}{r_N}+\frac{2(M^2F^2+1+F^2/r_N^2)}{r_N^2}+\mu^2$.
\end{lemma}
\begin{proof}
By Proposition~\ref{P:prop:bracket}, $m_{\rm lin}-\delta<m<m_{\rm lin}+\delta\le M$ for $r\ge r_N$; since $m_{\rm lin}-\mu\ge1/r$ and
$\delta(r)\,r\le\delta(r_N)\,r_N<1$ as long as $f\le Fe^{-\mu(r-r_N)}$ (the program checks $\delta(r_N)r_N<1$), a continuity argument gives
$m>\mu$, so $f\le Fe^{-\mu(r-r_N)}$ and $|f'|\le Mf$ throughout.  Integrating by parts,
$\int_{r_N}^\infty r^2f'^2=r_N^2f|f'|\big|_{r_N}-\int f\,(r^2f''+2rf')$, and \eqref{P:eq:ode} gives
$r^2f''+2rf'=(2+\mu^2r^2)f+\varrho_3$ with $|\varrho_3|\le f^3[2c_2+2M^2+\frac43+\frac2{r^2}+\frac{\mu^2r^2}6]$ ($|f''|\le c_2f$, again from the
equation).  So the quadratic part $\int r^2f'^2+2f^2+\mu^2r^2f^2$ of the energy equals the boundary term up to $\int f\varrho_3$,
and the remaining terms of the density are bounded by $f^4[2M^2+\frac23+\frac1{r^2}+\frac{\mu^2r^2}{12}]$.  Integrate
$e^{-4\mu(r-r_N)}$ and $e^{-4\mu(r-r_N)}r^2$.
\end{proof}

\emph{(f) Properties on whole intervals (Theorem~\ref{P:thm:props}).}  On a step the solution is a Taylor polynomial of
degree $24$ with interval coefficients (valid for every point of the hull) plus a Lagrange remainder whose coefficient is
evaluated on the a priori box.  For a function $\Phi(r,g,p)$ the Taylor coefficients of $r\mapsto\Phi(r,g(r),p(r))$ follow
from those of $g,p$ by series arithmetic, and the same is true of the remainder coefficient; so
$\Phi(r_k+t)\in\sum_{j\le24}\Phi_jt^j+\Phi^{\rm rem}t^{25}$ on the step, and Horner's scheme with an interval $t$ gives ranges on
subintervals.  This is applied to $e=p-q$, to $\varphi_1=q+p\cos f$ $(=-rq')$, to $Y$ and $\psi=rY'=-2q(2D_*-1)\varphi_1+4(1+D_*)(p^2-D_*)$,
and to $H=2P''P-P'^2$, which has the sign of $\partial_D^2h_K$ at $D_*$ ($P(D)=(1+2D)(D^2+2D+K)$, $h_K=2\sqrt P$), together
with $H'=24P\,D_*'+[2(12D_*+10)(1+2D_*)-4P']K'$.  On every step the program requires $e>0$, $\varphi_1>0$, and
``$\psi<0$ or $Y<0$'' (bisecting the step if necessary), and it classifies the sign of $H$; a step on which a function
changes sign is accepted only if the function is positive at the left end, negative at the right end and its derivative
is negative throughout, and the zero is then located by bisection with point evaluations.  Near the centre the same is
done in the variables $(q,r^3e,g)$, where $e$ and $p^2-D_*=e(2q+e)$ involve no cancellation, and on the cone $(0,r_1]$ with
the bounds of the cone argument: there $Y'/r\in\coneYone$, $Y\in\coneYvalone$ for $\mu=1$ (at the centre $Y=4\mu^2$).
Beyond $r_N$: $m>m_{\rm lin}-\delta>1/r\ge\sin f/(fr)$ gives (P2); $\cos f>0$ gives (P1); $H\le2(12D_*+10)(1+2D_*)^2p^2-4<0$
because $P'\ge2$; and $Y=D_*(D_*-1)-\kappa<0$.  Finally (3): $\kappa'=-\frac4r(1+D_*)(p^2-D_*)$ (Lemma~\ref{lem:Z}(a); the program re-checks this identity, and $q'=-\varphi_1/r$ and the formula for $H'$, against the first Taylor
coefficients at every step: largest relative mismatch $\identone$), so $\kappa'<0$ by (P2), and $\kappa\to0$.

\subsection{Checks, and what is missing}
\emph{Checks} (none is part of the proof).  (1) An independent enclosure of the solution with slope $a_0+\rho$ of the
first run for $\mu=1$ ($\rho=10^{-11}$), by the plain interval method with a finer start ($r_1=2^{-20}$, steps $r/64$, $60$
digits), has width $5\cdot10^{-22}$ at $r=1$ and lies inside the box of that end point carried by the mean-value integrator
(width $2.5\cdot10^{-16}$), at its centre to within $10^{-3}$ of the half-width; the end point is $7.7\cdot10^{-12}$ away from the
centre of the main box, so the Jacobians are right to at least seven digits there.  (2) A floating-point integration
with the energy as a third unknown (\texttt{scipy}, DOP853, tolerance $3\cdot10^{-14}$) gives energies on $(0,r_N]$ inside the
certified intervals of the first runs ($\mu=1$, $r_N=7$: $1.4162230377644$; $\mu=0.526$, $r_N=13$: $1.3076650864864$).
(3) Negative control: a run for $\mu=1$ whose slope interval ($\rho=10^{-15}$ around an extrapolated slope) did not
contain $a_*$ ended with both end points on the same side of the band and was reported as not verified.
(4) The interval layer has its own self-tests (\texttt{cert\_profile2.selftest}).
(5) The polynomial models of consecutive steps intersect at all step ends, and at $200$ random radii they agree with a
floating-point integration to the accuracy of the latter (\texttt{flat/profile\_oracle.py}).  (6) The certified $r_i$ agree
with the floating-point values $1.608$ ($\mu=1$) and $1.716$ ($\mu=0.526$).  (7) The program
\texttt{flat/siv/export\_models.py}, applied to the stored results of the two runs, reproduces the enclosures in the data
files of the verifier bit for bit.  \REPLAYPROFILE

\emph{Missing.}  (i) A second pair of eyes on the lemmas and on the program.  (ii) The uniqueness and the continuous
dependence on $a$ of the regular solution at the centre are quoted, not proved (see the beginning of this section and
Section~\ref{sec:open}).  (iii) Uniqueness of the monotone solution; this is not needed for Theorem~\ref{thm:E1}, which
concerns the hedgehog built from the solution of Theorem~\ref{P:thm}.  (iv) Polynomial models on $(0,\frac1{16})$; there
only the sign conditions are certified.  (v) Other masses; $\mu=0$ needs a different tail lemma, because the profile then
decays like a power.


\noindent{\small\emph{Note on the references.}  The references are given for orientation.  The proofs of this paper do not
use any result from them beyond the definition of the model and its normalisation.  The descriptions of \cite{Ha} and
\cite{CDSS} in Section~\ref{sec:results} follow the abstracts of these papers.}

\end{document}